\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=29mm]{geometry}
\usepackage{enumitem,longtable,booktabs,array,xspace,needspace,tikz-cd}
\usepackage[hidelinks]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}
\hypersetup{pdftitle={Primer on Perfectoid Mathematics},
 pdfsubject={Perfectoid rings, arc descent, excision, and almost purity}}
\setlist{nosep,leftmargin=*}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{construction}[theorem]{Construction}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbf Z}
\newcommand{\F}{\mathbf F}
\newcommand{\Q}{\mathbf Q}

\newcommand{\Spaces}{\mathrm{Spaces}}
\newcommand{\Mod}{\operatorname{Mod}}
\newcommand{\CAlg}{\operatorname{CAlg}}
\newcommand{\DAlg}{\operatorname{DAlg}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Map}{\operatorname{Map}}
\newcommand{\fib}{\operatorname{fib}}
\newcommand{\cofib}{\operatorname{cofib}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Spf}{\operatorname{Spf}}
\newcommand{\Cont}{\operatorname{Cont}}
\newcommand{\Tot}{\operatorname{Tot}}
\newcommand{\colim}{\operatorname*{colim}}
\newcommand{\ilim}{\operatorname*{lim}}
\newcommand{\Perf}{\operatorname{Perf}}
\newcommand{\QC}{\operatorname{QC}}
\newcommand{\ModAdic}[2]{\Mod_{#1}^{\wedge #2}}
\newcommand{\ModComp}[1]{\ModAdic{#1}{p}}
\newcommand{\Sh}{\operatorname{Sh}}

\newcommand{\etale}{\'etale\xspace}

\newcommand{\pfd}{\mathrm{perfd}}
\newcommand{\pc}{p\text{-}\mathrm{comp}}
\newcommand{\ct}{\widehat\otimes}
\newcommand{\id}{\mathrm{id}}
\title{Primer on Perfectoid Mathematics}
\author{}
\date{}
\usepackage{mathrsfs}
\begin{document}
\maketitle

\noindent
These AI-generated notes (by Astra) develop perfectoid algebra and
almost perfectoid geometry, including arc descent, excision, almost
purity, and $0$-affineness of perfectoidizations.
They were produced while studying the background needed for the
Serre multiplicity proof. The note is purely expository. No originality
is claimed. The exposition draws on Bhatt's lecture notes
\cite{BhattLectureIV,Bhatt2025,Bhatt2022} and work of
Bhatt--Lurie \cite{BLPrismatization}, Bhatt--Mathew \cite{BMArc},
Bhatt--Morrow--Scholze \cite{BMS18,BMS19}, Bhatt--Scholze \cite{BS},
\v{C}esnavi\v{c}ius--Scholze \cite{CS}, and Mathew \cite{Mathew}.
For further background on almost algebra and perfectoid geometry,
we refer to Faltings \cite{Faltings}, Gabber--Ramero \cite{GabberRamero},
Kedlaya--Liu \cite{KedlayaLiu}, and Scholze \cite{ScholzePerfectoid}.
\setcounter{tocdepth}{1}
\tableofcontents
\clearpage

\section*{Conventions}
Fix a prime $p$. Categories are $(\infty,1)$-categories. Write $\Spaces$
for the category of spaces. For $X,Y\in\mathcal C$, the space of morphisms
from $X$ to $Y$ is denoted by $\Map_{\mathcal C}(X,Y)\in\Spaces$.
A module over a ring $A$ is an object of the stable category $\Mod_A$
of modules in spectra. For $M,N\in\Mod_A$, the mapping spectrum is
denoted by $\Hom_A(M,N)$.

Derived commutative rings are algebras for the derived $\mathrm{Sym}$
monad on $\Mod_{\Z}$; connective derived commutative rings are also
called animated rings. We write $\DAlg_H$ for derived commutative
$H$-algebras.

A ring $A$ is
\emph{discrete} if $\pi_iA=0$ for every $i\ne0$. For a discrete ring
$A$ and an ideal $J\subset A$, the notation $A/J$ denotes the discrete
quotient ring.
\paragraph{Complete modules.}
Write $\mathrm{Sp}^{\wedge}_p$ for the category of derived $p$-complete spectra.
For $A\in\CAlg(\mathrm{Sp})$ and a finitely generated ideal
$K\subset\pi_0A$, let $\ModAdic{A}{K}$ denote the symmetric monoidal
localization of $\Mod_A$ whose kernel is generated, as a localizing
subcategory, by the $A[1/f]$ for $f\in K$. Write
\[
 \Gamma_A:\Mod_A\rightleftarrows\ModAdic{A}{K}:\Lambda_A,
 \qquad \widehat M_K=\Lambda_A\Gamma_A M.
\]
Here $\Gamma_A$ is the localization and $\Lambda_A$ its fully faithful
right adjoint. The ideal of definition is $(p)$ unless it is specified
otherwise. The same localization on spectra at $(p)$ is written
$\Gamma:\mathrm{Sp}\to\mathrm{Sp}^{\wedge}_p$. For
$A\in\CAlg(\mathrm{Sp}^{\wedge}_p)$ one has
$\ModComp{A}\cong\Mod_A(\mathrm{Sp}^{\wedge}_p)$.
The notation $M\ct_A N$ always means the tensor product of complete
modules for the indicated ideal of definition. Its realization in
$\Mod_A$ is
\[
 \widehat{\Lambda_A M\otimes_A\Lambda_A N}_K.
\]
\paragraph{$K$-complete flatness.}
Let $A$ be a discrete ring with a finitely generated ideal of definition
$K=(f_1,\ldots,f_r)$. Put
\[
 E_K=\bigotimes_{i=1}^r\fib(A\to A[1/f_i])\in\Mod_A.
\]
An $A$-module is $K$-torsion if each element of each homotopy group
is annihilated by a power of $K$. The functor
$M\mapsto E_K\otimes_A\Lambda_A M$ identifies $\ModAdic{A}{K}$ with
the full subcategory of $K$-torsion $A$-modules; its inverse is the
restriction of the localization functor. Indeed,
$E_K\otimes_A A[1/f_i]=0$, the map $E_K\to A$ is an isomorphism
in $\ModAdic{A}{K}$, and $E_K\otimes_A N\cong N$
for every $K$-torsion $A$-module $N$.
The \emph{torsion $t$-structure} on $\ModAdic{A}{K}$ is transported
from the standard $t$-structure on these $K$-torsion modules.
An object $M\in\ModAdic{A}{K}$ is \emph{$K$-completely flat} if
\[
 M\ct_A-:\ModAdic{A}{K}\longrightarrow\ModAdic{A}{K}
\]
is $t$-exact for the torsion $t$-structure. It is
\emph{$K$-completely faithfully flat} if this functor is also conservative.

\section{Witt vectors and perfectoid rings}
\subsection{Witt vectors are left adjoint to tilting}
For a discrete ring $A$, define its tilt by
\[
 A^\flat=\ilim_{F}(A/p).
\]
The inverse limit is in discrete $\F_p$-algebras, so $A^\flat$ is
perfect. Here $W$ denotes the $p$-typical Witt functor.

\begin{proposition}[Witt vectors are left adjoint to tilting]\label[proposition]{prop:tiltingadjunction}
For a perfect discrete $\F_p$-algebra $B$ and an ordinary
$p$-adically complete ring $A$, there is a natural isomorphism
\[
 \Map_{\CAlg}(W(B),A)=\Map_{\CAlg_{\F_p}}(B,A^\flat).
\]
There is also an isomorphism of multiplicative monoids
\[
 A^\flat=\ilim_{x\mapsto x^p}A.
\]
Projection to the zeroth coordinate defines $b\mapsto b^\sharp$.
The counit of the adjunction is the Fontaine map
\[
 \theta_A:W(A^\flat)\longrightarrow A,
 \qquad \theta_A([b])=b^\sharp.
\]
\end{proposition}
\begin{proof}
For a compatible sequence $(\bar b_n)$ in $A/p$, choose lifts
$\widetilde b_n\in A$. The limits
$b_n=\lim_{j\to\infty}\widetilde b_{n+j}^{p^j}$ exist and satisfy
$b_{n+1}^p=b_n$. The binomial formula shows that changing a lift
modulo $p$ changes its $p^j$th power by a multiple of $p^{j+1}$.
The construction of $(b_n)$ is independent of the chosen lifts
$(\widetilde b_n)$. The sequence $(b_n)$ is the unique lift of
$(\bar b_n)$ to $\ilim_{x\mapsto x^p}A$.

The Witt addition and multiplication identities, applied modulo
each $p^m$, show that the formula
\[
 \theta_A:W(A^\flat)\longrightarrow A,\qquad
 \theta_A\!\left(\sum_{n\geq0}p^n[x_n]\right)
       =\sum_{n\geq0}p^n x_n^\sharp
 \qquad(x_n\in A^\flat)
\]
defines a ring map.
Every $w\in W(B)$ has a unique $p$-adically convergent Teichm\"uller
expansion $w=\sum_{n\geq0}p^n[c_n]$, with $c_n\in B$.
Its standard Witt coordinates are $(c_0,c_1^p,c_2^{p^2},\ldots)$.
Given a ring map $f:B\to A^\flat$, the associated ring map is
\[
 \theta_A\circ W(f):W(B)\longrightarrow A,\qquad
 \theta_A\bigl(W(f)(w)\bigr)
       =\sum_{n\geq0}p^n\bigl(f(c_n)\bigr)^\sharp.
\]
Conversely, a ring map $W(B)\to A$ carries the
compatible roots of each $[b]$ to compatible $p^n$th roots in $A$.
The two constructions are inverse.
\end{proof}

\subsection{Perfectoid rings and their Witt presentations}

\begin{definition}\label[definition]{def:perfectoid}
A $p$-adically complete discrete commutative ring $R$ is
\emph{perfectoid} if a unit multiple of $p$ is a $p$th power in $R$
and the Fontaine map
\[
 \theta_R:W(R^\flat)\longrightarrow R
\]
is surjective with principal kernel \cite[\S2.1.2]{CS}.
\end{definition}

\begin{lemma}[Quotients by distinguished Witt vectors are perfectoid]\label[lemma]{lem:witt}
Let $B$ be a perfect discrete $\F_p$-algebra, let $a\in B$ such
that $B$ is $a$-adically complete, and let $u\in W(B)^\times$.
Put $\xi=[a]+pu$ and $R=W(B)/(\xi)$, and let $\varpi\in R$
be the image of $[a^{1/p}]\in W(B)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{item:witt-regularity}\label{item:witt-torsion}
Multiplication by $\xi$ on $W(B)$ is injective, and
$R[p^\infty]=R[p]$.
\item\label{item:witt-completeness}\label{item:witt-tilt}\label{item:witt-perfectoidness}
The induced map $B\to R^\flat$ is an isomorphism identifying the
quotient map $W(B)\to R$ with $\theta_R$. The ring $R$ is perfectoid.
\item\label{item:witt-frobenius} Frobenius induces an isomorphism
\[
 R/(\varpi)\xrightarrow{\ x\mapsto x^p\ }R/p.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{(i).}
The ring $W(B)$ is $p$-torsionfree and every element has a unique
expansion $\sum_{n\geq0}p^n[b_n]$.
If $\xi x\in p^2W(B)$, write $x=[x_0]+py$. Reduction modulo $p$
gives $ax_0=0$, hence $[a][x_0]=0$. Dividing by $p$ and reducing
once more gives $a y_0+u_0x_0=0$, where $y_0,u_0\in B$ are the
reductions of $y,u$ modulo $p$. Multiplication by $x_0$ gives
$u_0x_0^2=0$. Since $u_0$ is a unit and Frobenius on $B$ is injective,
$x_0=0$. Thus
\begin{equation}\label{eq:witt-divisibility}
 \xi x\in p^2W(B)\quad\Longrightarrow\quad x\in pW(B).
\end{equation}
Iteration proves regularity of $\xi$.
If $p^2b=\xi x$ in $W(B)$, \eqref{eq:witt-divisibility} gives
$x=py$ for some $y\in W(B)$. Cancelling $p$ gives $pb=\xi y$.
Hence $R[p^2]=R[p]$, and induction gives $R[p^\infty]=R[p]$.

\smallskip\noindent\emph{(ii).}
By (i), the discrete $W(B)$-module $R$ is the cofiber of
multiplication by $\xi$ on $W(B)$. It is therefore $p$-complete
as a module; the bounded torsion in (i) makes it classically
$p$-adically complete.

Since $B$ is perfect and $a$-adically complete,
$B\cong\ilim_F B/(a)$.
The identification $R/p\cong B/(a)$ therefore gives
$B\cong R^\flat$.
Under this isomorphism, the adjunction of
\cref{prop:tiltingadjunction} identifies the quotient map
$W(B)\to R$ with $\theta_R$.
The identity $\varpi^p=-p\theta_R(u)$ exhibits $\varpi^p$ as a
unit multiple of $p$. Thus $R$ satisfies \cref{def:perfectoid}.

\smallskip\noindent\emph{(iii).}
The Frobenius map identifies with the isomorphism
\[
 R/(\varpi)\cong B/(a^{1/p})
   \xrightarrow{\ x\mapsto x^p\ }B/(a)\cong R/p.
\]

\end{proof}

\begin{lemma}[Generators of the Fontaine kernel]\label[lemma]{lem:fontaine-generator}
Let $R$ be a perfectoid ring, and let $\xi\in W(R^\flat)$ generate
$\ker\theta_R$. Write $\xi=[a]+pu$, with $a\in R^\flat$ and
$u\in W(R^\flat)$. Then $u$ is a unit and $R^\flat$ is
$a$-adically complete.
\end{lemma}
\begin{proof}
Reduction modulo $p$ identifies $R/p\cong R^\flat/(a)$.
Since $R^\flat$ is perfect,
\[
 R^\flat=\ilim_F R/p
   \cong\ilim_F R^\flat/(a)
   \cong\ilim_n R^\flat/(a^{p^n}).
\]
Thus $R^\flat$ is $a$-adically complete. In particular $a$ lies
in its Jacobson radical, so $\xi$ lies in the Jacobson radical
of $W(R^\flat)$.

Choose $\rho\in R$ and $\varepsilon\in R^\times$ with
$\rho^p=p\varepsilon$, and lift them to
$x,w\in W(R^\flat)$, respectively, with $w$ a unit. Write
\[
 x^p-pw=([c]+pz)\xi,
 \qquad c\in R^\flat,\quad z\in W(R^\flat).
\]
For a Witt vector $t$, let $\bar t$ denote its reduction modulo $p$.
The binomial formula gives $x^p\equiv[\bar x^p]\pmod{p^2}$.
Comparing the coefficients of $p$ in the Teichm\"uller expansions gives
\[
 -\bar w=a\bar z+c\bar u.
\]
Since $a$ lies in the Jacobson radical and $\bar w$ is a unit,
$c\bar u$ is a unit. Hence $u\in W(R^\flat)^\times$.
\end{proof}

\begin{lemma}[Preservation of Fontaine generators]\label[lemma]{lem:fontaine-basechange}
Let $f:R\to S$ be a map of perfectoid rings, and let
$\xi=[a]+pu\in W(R^\flat)$ generate $\ker\theta_R$.
Then $W(f^\flat)(\xi)$ generates $\ker\theta_S$, and $S^\flat$
is $f^\flat(a)$-adically complete.
\end{lemma}
\begin{proof}
Choose a generator $\eta=[b]+pv$ of $\ker\theta_S$.
By \cref{lem:fontaine-generator}, $u$ and $v$ are units and
$S^\flat$ is $b$-adically complete. Write
$W(f^\flat)(\xi)=([c]+pz)\eta$, with $c\in S^\flat$ and
$z\in W(S^\flat)$. Reduction modulo $p$ and comparison of the
coefficients of $p$ give
\[
 f^\flat(a)=cb,\qquad
 f^\flat(\bar u)=b\bar z+c\bar v.
\]
Here bars denote reduction modulo $p$. The left side of the second
equality is a unit, and $b$ lies in the Jacobson radical of $S^\flat$.
Hence $c$ and $[c]+pz$ are units. This proves the assertion about
$\ker\theta_S$; the equality $f^\flat(a)=cb$ gives completeness.
\end{proof}

\begin{lemma}[Tilting of perfectoid algebras]\label[lemma]{lem:witt-tilting}
Let $R$ be a perfectoid ring, and choose a generator
$\xi=[a]+pu\in W(R^\flat)$ of $\ker\theta_R$.
Tilting identifies perfectoid $R$-algebras with
$a$-adically complete perfect $R^\flat$-algebras; the inverse sends
$C$ to $W(C)/(\xi)$.
\end{lemma}
\begin{proof}
For a perfectoid $R$-algebra $S$, \cref{lem:fontaine-basechange}
shows that $S^\flat$ is $a$-adically complete and that
$W(S^\flat)/(\xi)\cong S$.
Conversely, \cref{lem:fontaine-generator,lem:witt} show that
$W(C)/(\xi)$ is a perfectoid $R$-algebra with tilt $C$ for every
$a$-adically complete perfect $R^\flat$-algebra $C$.
The adjunction of \cref{prop:tiltingadjunction} identifies these
constructions as inverse functors.
\end{proof}

\begin{lemma}[Untilting a pullback along a surjection]\label[lemma]{lem:untiltpullback}
Let $B_1\twoheadrightarrow B_{12}\leftarrow B_2$ be a diagram of
perfect $\F_p$-algebras. Choose $\xi=[a]+pu$ in
$W(B_1\times_{B_{12}}B_2)$ with $u$ a unit. If $B_1,B_2,B_{12}$
are complete for the images of $(a)$, then
$B_1\times_{B_{12}}B_2$ is $a$-adically complete and the canonical map
\[
 W(B_1\times_{B_{12}}B_2)/(\xi)\longrightarrow
 W(B_1)/(\xi)\times_{W(B_{12})/(\xi)}W(B_2)/(\xi)
\]
is an isomorphism. All four Witt quotients are perfectoid.
\end{lemma}
\begin{proof}
Surjectivity makes the pullback square of the given rings a derived pullback.
All four rings are perfect, so their $a$-power torsion is killed
by $a$. Thus ordinary and derived $a$-adic completeness agree
for them, and $a$-adic completeness passes to the pullback.
Witt vectors preserve the pullback and the surjection.
Multiplication by $\xi$ is injective on each Witt ring by
\cref{lem:witt}. Taking its cofiber gives the displayed pullback,
whose terms are perfectoid by the same lemma.
\end{proof}

\begin{corollary}[Pullbacks of perfectoid algebras over a perfectoid ring]\label[corollary]{cor:perfectoidbasepullback}
Let $R_1\twoheadrightarrow R_{12}\leftarrow R_2$ be a diagram of
perfectoid algebras over a perfectoid ring $P$. The pullback
$R_1\times_{R_{12}}R_2$ is perfectoid with tilt
$R_1^\flat\times_{R_{12}^\flat}R_2^\flat$.
\end{corollary}
\begin{proof}
Choose $\xi=[a]+pu$ generating $\ker\theta_P$.
The surjection $R_1/p\to R_{12}/p$ identifies with
$R_1^\flat/(a)\to R_{12}^\flat/(a)$. Successive lifting in
powers of $a$ and completeness give a surjection on tilts.
Apply \cref{lem:untiltpullback,lem:witt-tilting} with the image
of $\xi$.
\end{proof}

\begin{proposition}[Decomposition of a perfectoid ring by its $p$-torsion and its reduced special fiber]\label[proposition]{lem:perfectoid-decomposition}
For a perfectoid ring $R$, the following square is cartesian:
\begin{equation}\label{eq:perfectoid-decomposition}
 \begin{tikzcd}[column sep=large,row sep=large]
 R\arrow[r]\arrow[d]& R/R[p]\arrow[d]\\
 (R/p)_{\mathrm{red}}\arrow[r]&(R/(R[p]+pR))_{\mathrm{red}} .
 \end{tikzcd}
\end{equation}
The ring $R/R[p]$ is $p$-torsionfree and perfectoid. The two
rings in the bottom row are perfect $\F_p$-algebras.
\end{proposition}
\begin{proof}
Choose a generator $\xi=[a]+pu$ of $\ker\theta_R$ and set
$I=\ker(a:R^\flat\to R^\flat)$ and
$J=\sqrt{(a)}=(a^{1/p^n}\mid n\geq0)$. For $b\in I$ the element
$b a^{1/p^n}$ has zero $p^n$th power. Thus $IJ=0$, and
reducedness of $R^\flat$ gives $I\cap J=0$. Consequently
\[
 R^\flat\cong (R^\flat/I)\times_{R^\flat/(I+J)}(R^\flat/J).
\]
The ideals $I$ and $J$ are preserved by Frobenius and its inverse, so the
three quotients are perfect. Multiplication by $a$ identifies
$R^\flat/I$ with the closed ideal $aR^\flat$ with its $a$-adic topology.
The other quotients are killed by $a$.

Apply \cref{lem:untiltpullback}. The two untilts in the bottom
row are $R^\flat/J$ and $R^\flat/(I+J)$, since $\xi$ maps to $p$ times
a unit. Set $S=W(R^\flat/I)/(\xi)$. Multiplication by $a$ on
$R^\flat/I$ is injective because
$\ker(a^2:R^\flat\to R^\flat)=\ker(a:R^\flat\to R^\flat)$.
Thus $px=\xi y$ in $W(R^\flat/I)$ implies $y=pz$ by reduction modulo
$p$, and then $x=\xi z$ by cancellation. This proves that $S$ is
$p$-torsionfree. The map $R\to S$ is surjective. Its kernel embeds
in $R^\flat/J$ by the pullback, so the kernel is killed by $p$ and
equals $R[p]$. Finally $R/p\cong R^\flat/(a)$ and
$S/p\cong R^\flat/(I+(a))$ identify their reduced quotients with
$R^\flat/J$ and $R^\flat/(I+J)$, respectively.
\end{proof}

\begin{corollary}[Perfectoid rings are reduced]\label[corollary]{lem:perfectoidreduced}
Every perfectoid ring is reduced.
\end{corollary}
\begin{proof}
By \eqref{eq:perfectoid-decomposition} it suffices to treat a
$p$-torsionfree perfectoid ring $S$. Choose $\varpi$ as in
\cref{lem:witt}. If $x^p=0$, injectivity of $S/\varpi\to S/p$,
$z\mapsto z^p$, gives $x=\varpi y$. Since $\varpi^p$ is a unit
multiple of $p$, we have $y^p=0$. Iteration gives
$x\in\bigcap_n\varpi^nS=0$.
\end{proof}
\noindent See also \cite[Proposition 3.2 and Corollary 3.3]{BhattLectureIV}.

\subsection{Completed tensor products preserve perfectoid rings}

\begin{proposition}[Completed tensor products over a perfectoid ring are perfectoid]\label[proposition]{prop:tensor}
If $S$ and $T$ are perfectoid algebras over a perfectoid ring $R$, then
the pushout of $S\leftarrow R\to T$ in
$\CAlg(\mathrm{Sp}^{\wedge}_p)$ is discrete and perfectoid.
Its underlying $R$-module is $S\ct_R T\in\ModComp{R}$.
\end{proposition}
\begin{proof}
Choose a generator $\xi=[a]+pu\in W(R^\flat)$ of $\ker\theta_R$
and form
$U=S^\flat\otimes_{R^\flat}T^\flat$ in derived commutative rings.
The ring $U$ is discrete and perfect. Indeed,
Frobenius is invertible on $U$ and acts by zero
on $\pi_i$ for $i>0$ in every connective derived commutative
$\F_p$-algebra. To check the latter assertion, represent an
element by a map from $\operatorname{Sym}_{\F_p}(\F_p[i])$.
In the polynomial-degree decomposition
\[
 \operatorname{Sym}_{\F_p}(\F_p[i])
 =\bigoplus_{n\geq0}\operatorname{Sym}_{\F_p}^{n}(\F_p[i]),
\]
Frobenius takes the generator to the weight-$p$ summand
$\operatorname{Sym}_{\F_p}^{p}(\F_p[i])$ of
$\operatorname{Sym}_{\F_p}(\F_p[i])$. This summand satisfies
\[
 \operatorname{Sym}^p_{\F_p}(\F_p[i])
 \cong\bigl(\textstyle\bigwedge^p_{\F_p}(\F_p[i-1])\bigr)[p]
 \in(\Mod_{\F_p})_{\geq i+1}.
\]
Reduction modulo $p$ and uniqueness of the $p$-complete Witt lift give
\begin{equation}\label{eq:witttensor}
 W(S^\flat)\ct_{W(R^\flat)} W(T^\flat)\cong W(U).
\end{equation}
Set $C=\widehat U_{(a)}$.
Put $M_n=\operatorname{cofib}(a^n:U\to U)\in\Mod_U$. Its only
possibly nonzero homotopy groups are
\[
 \pi_0M_n=U/a^nU,\qquad \pi_1M_n=U[a].
\]
The transition from $n+1$ to $n$ induces the quotient map on
$\pi_0$ and multiplication by $a$, which is zero, on $\pi_1$.
Taking limits of the Postnikov fiber sequences gives
\[
 \ilim_n(\pi_1M_n)[1]\longrightarrow
 C=\ilim_n M_n\longrightarrow\ilim_n\pi_0M_n.
\]
The first term is zero because the transition maps are zero.
The last term is discrete because the transition maps are
surjective. Thus $C\cong\ilim_n U/a^nU$ is discrete.
Frobenius induces an isomorphism on $C$ because
it is invertible on $U$ and sends $(a^n)$ to $(a^{pn})$.
Since $C$ is $a$-adically complete, $W(C)$ is
$(p,[a])$-complete. The canonical map
\begin{equation}\label{eq:wittcompletion}
 \widehat{W(U)}_{(p,[a])}\longrightarrow W(C)
\end{equation}
reduces modulo $p$ to the isomorphism $\widehat U_{(a)}\cong C$.
Both sides are $p$-complete, so \eqref{eq:wittcompletion} is an
isomorphism. Completing \eqref{eq:witttensor} at $[a]$ therefore gives
\begin{equation}\label{eq:completedwitttensor}
 \widehat{W(S^\flat)\otimes_{W(R^\flat)}W(T^\flat)}_{(p,[a])}
       \cong W(C).
\end{equation}
Tensoring \eqref{eq:completedwitttensor} with
$R\cong W(R^\flat)/(\xi)$ over $W(R^\flat)$ gives
\[
 S\ct_R T\cong W(C)/(\xi).
\]
By \cref{lem:witt}, $W(C)/(\xi)$ is discrete and perfectoid.
\end{proof}

\begin{lemma}[$p$-completed localizations of perfectoid rings are perfectoid]\label[lemma]{lem:perfectoidlocalizations}
For a perfectoid ring $R$ and $f\in R$, the ring
$\widehat{R[1/f]}_p$ is discrete and perfectoid.
\end{lemma}
\begin{proof}
Choose a generator $\xi=[a]+pu$ of $\ker\theta_R$ and an
element $b\in R^\flat$ whose image in $R/p$ is $f\bmod p$.
The $p$-completion of $W(R^\flat)[1/[b]]$ is
$W(R^\flat[1/b])$.
Apply \eqref{eq:wittcompletion} to $U=R^\flat[1/b]$ and
tensor with $R\cong W(R^\flat)/(\xi)$ to obtain
\[
 \widehat{R[1/f]}_p
   \cong\widehat{R[1/b^\sharp]}_p
   \cong W\!\left(\widehat{R^\flat[1/b]}_{(a)}\right)/(\xi).
\]
The first isomorphism uses $f\equiv b^\sharp\pmod p$.
Lemma~\ref{lem:witt} makes the last ring perfectoid.
\end{proof}

\begin{lemma}[Products of perfectoid rings are perfectoid]\label[lemma]{lem:perfectoidproducts}
For every family $(R_i)_{i\in I}$ of perfectoid rings, the ring
$\prod_{i\in I}R_i$ is perfectoid.
\end{lemma}
\begin{proof}
Choose generators $\xi_i\in W(R_i^\flat)$ of $\ker\theta_{R_i}$.
Since Witt vectors
preserve products,
\[
 \prod_{i\in I}R_i\cong
 W\Bigl(\prod_{i\in I}R_i^\flat\Bigr)/\bigl((\xi_i)_{i\in I}\bigr).
\]
Lemma~\ref{lem:witt} shows that this product is perfectoid.
\end{proof}

\begin{lemma}[Completed filtered colimits of perfectoid rings are perfectoid]\label[lemma]{lem:perfectoidfilteredcolimits}
The colimit in $\CAlg(\mathrm{Sp}^{\wedge}_p)$ of a filtered diagram
of perfectoid rings is discrete and perfectoid.
\end{lemma}
\begin{proof}
Restricting to the cofinal undercategory of one index, we may regard
the diagram $(R_i)$ as a diagram of algebras over a fixed perfectoid
ring $R$. Choose a generator $\xi=[a]+pu\in W(R^\flat)$ of
$\ker\theta_R$ and put
\[
 C=\widehat{\colim_i R_i^\flat}_{(a)}.
\]
The filtered colimit of the tilts is perfect, and the completion
argument in \cref{prop:tensor} shows that $C$ is discrete and perfect.
The canonical map
\begin{equation}\label{eq:filteredwittcomparison}
 \widehat{\colim_i W(R_i^\flat)}_{(p,[a])}\longrightarrow W(C)
\end{equation}
is an isomorphism: both sides are $p$-complete, and reduction
modulo $p$ identifies this map with
$\widehat{\colim_i R_i^\flat}_{(a)}\cong C$.

Tensor \eqref{eq:filteredwittcomparison} with $R$ over $W(R^\flat)$.
The image of $(p,[a])$ in $R$ is $(p)$, and
\cref{lem:fontaine-basechange} identifies
$W(R_i^\flat)\otimes_{W(R^\flat)}R\cong R_i$.
Thus
\[
 \widehat{\colim_i R_i}_p\cong W(C)/(\xi).
\]
The last ring is discrete and perfectoid by \cref{lem:witt}.
\end{proof}

For a perfectoid ring $R$, write $R\langle x_1,\ldots,x_d\rangle$
for the $p$-completion of its ordinary polynomial algebra, and
$R\langle x_i^{1/p^\infty}\mid i\in I\rangle$ for the
$p$-completion of the ordinary algebra with generators $x_{i,n}$
and relations $x_{i,n+1}^p=x_{i,n}$. These completions are discrete.

\begin{corollary}[Adjoining compatible $p$-power roots of polynomial variables preserves perfectoidness]\label[corollary]{cor:perfectoidpolynomialroots}
For a perfectoid ring $R$ and a set $I$, the ring
$R\langle x_i^{1/p^\infty}\mid i\in I\rangle$ is perfectoid.
\end{corollary}
\begin{proof}
Choose a generator $\xi=[a]+pu\in W(R^\flat)$ of $\ker\theta_R$.
Applying \cref{lem:witt} to the $a$-completion of
$R^\flat[x_i^{1/p^\infty}\mid i\in I]$ shows that
$R\langle x_i^{1/p^\infty}\mid i\in I\rangle$ is perfectoid;
its tilt is the $a$-completion of that perfect algebra.
\end{proof}

\subsection{Perfect modules and finite \etale algebras}

For a commutative ring $A$, write $\Perf(A)\subset\Mod_A$ for the full subcategory of dualizable modules.

\begin{lemma}[Lifting a perfect module from reduction modulo $p$]\label[lemma]{lem:liftperfectmodp}
Let $P$ be a discrete $p$-adically complete ring and let
$M\in\Mod_P$ be derived $p$-complete. If
$M\otimes_{\Z_p}\F_p$ is perfect over $P\otimes_{\Z_p}\F_p$,
then $M$ is perfect over $P$.
\end{lemma}
\begin{proof}
Put $A=P\otimes_{\Z_p}\F_p$ and $N=M\otimes_{\Z_p}\F_p$. The
perfect $A$-module $N$ has Tor-amplitude in some interval $[r,s]$,
meaning $\pi_i(N\otimes_A T)=0$ for every discrete $A$-module $T$
and every $i\notin[r,s]$.
First $M$ is $r$-connective. Indeed,
$M\otimes_{\Z_p}\Z/p^n$ is $r$-connective for every $n$ by the
filtration with successive quotients $M\otimes_{\Z_p}\F_p$.
The transition maps are surjective on $\pi_r$ since their fibers
are $r$-connective. Taking the limit proves the assertion and
gives a surjection $\pi_rM\to\pi_r(M\otimes_{\Z_p}\F_p)$.

For $r<s$, lift finitely many generators of the latter module and
take the cofiber of the resulting map $P^{\oplus m}[r]\to M$.
Its reduction is perfect of Tor-amplitude in $[r+1,s]$, since tensoring
with any discrete $P/p$-module preserves surjectivity in degree
$r$. Iteration reduces to $r=s$. A perfect module of
Tor-amplitude $[r,r]$ over a connective ring is a shift of a
finite projective module. Lift its idempotent matrix from $P/p$
to $P$ by successive lifting modulo $p^n$. For the resulting finite
projective $P$-module $E$, lift the identification
$E/pE\cong\pi_r(M\otimes_{\Z_p}\F_p)$ to a map $E\to\pi_rM$
by projectivity. This gives $E[r]\to M$ whose reduction is an
isomorphism between shifts of finite projective modules. Its
$p$-complete cofiber has zero reduction modulo $p$, hence vanishes.
\end{proof}

Consequently $\Perf(P)$ identifies with the dualizable objects of
$\ModComp{P}$. A perfect $P$-module and its dual are $p$-complete.
Conversely, reduction modulo $p$ is symmetric monoidal, so the
complete realization of a dualizable object satisfies
\cref{lem:liftperfectmodp}.

For a discrete ring $A$, write $\operatorname{F\acute{E}t}(A)$ for
the category of finite \etale $A$-algebras.

\begin{lemma}[Reduction modulo an ideal of completeness preserves finite \etale algebras]\label[lemma]{lem:finiteetalereduction}
Let $A$ be a discrete $I$-adically complete ring. Reduction induces
an isomorphism of categories
\[
 \operatorname{F\acute{E}t}(A)\longrightarrow
 \operatorname{F\acute{E}t}(A/I).
\]
\end{lemma}
\begin{proof}
We first prove full faithfulness. For finite \etale $A$-algebras
$B,C$, formal \'etaleness lifts every $A/I$-algebra map
$B/IB\to C/IC$ uniquely through the quotients $C/I^nC$.
Since $C\cong\ilim_n C/I^nC$, these lifts give a unique
$A$-algebra map $B\to C$.

For essential surjectivity, start with a finite \etale
$A/I$-algebra $B_1$. Lifting an \etale polynomial presentation
across $A/I^{n+1}\to A/I^n$ and inverting its Jacobian
determinant gives compatible \etale algebras $B_n$ over $A/I^n$.
Each $B_n$ is finite: a finite type algebra whose reduction
modulo a nilpotent ideal is finite is finite.
Set $B=\ilim_nB_n$.

To prove that $B$ is finite projective over $A$, choose an
idempotent matrix $e_1\in M_r(A/I)$ presenting the underlying
module of $B_1$, and lift it compatibly to an idempotent
$e\in M_r(A)$. Projectivity lifts the identification
$e_1(A/I)^r\cong B_1$ to compatible module isomorphisms
$(e\bmod I^n)(A/I^n)^r\cong B_n$. Hence $B\cong eA^r$
as $A$-modules. Since $B/IB\cong B_1$ is \etale and $I$
lies in the Jacobson radical of $A$, the finite projective
$A$-algebra $B$ is \etale.
\end{proof}

\begin{proposition}[Tilting identifies finite \etale algebras over $R$ and $R^\flat$]\label[proposition]{prop:integraletaletilt}
Let $R$ be perfectoid. Tilting induces an isomorphism between the
categories of finite \etale $R$-algebras and finite \etale
$R^\flat$-algebras.
\end{proposition}
\begin{proof}
Choose a generator $\xi\in W(R^\flat)$ of $\ker\theta_R$, and put
$a=\xi\bmod p$. Lemma~\ref{lem:finiteetalereduction} gives
\[
 \operatorname{F\acute{E}t}(R^\flat)
 \cong\operatorname{F\acute{E}t}(R^\flat/(a))
 \cong\operatorname{F\acute{E}t}(R/p)
 \cong\operatorname{F\acute{E}t}(R).
\]
Write $\Phi$ for the composite. A finite \etale $R^\flat$-algebra
$C$ is perfect by relative Frobenius and is $a$-adically complete
by finite projectivity. Hence
\[
 \Phi(C)^\flat=\ilim_F\Phi(C)/p
 \cong\ilim_F C/(a)\cong C.
\]
The last isomorphism follows from $a$-adic completeness and
inverse Frobenius, as in \cref{lem:witt}. To see that $D=\Phi(C)$
is perfectoid, put $E=W(C)/(\xi)$. The Fontaine map of $D$ induces
an $R$-algebra map $f:E\to D$ whose reduction modulo $p$ is the
isomorphism $C/(a)\cong D/p$. Since $D$ is formally \etale over
$R$ and $E$ is $p$-adically complete, the inverse modulo $p$ lifts
uniquely to $g:D\to E$. Formal \'etaleness gives $fg=\id_D$.
The endomorphism $gf$ induces the identity on $E/p$, hence on
$E^\flat=\ilim_F E/p$. The ring $E$ is perfectoid by \cref{lem:witt},
so \cref{lem:witt-tilting} gives $gf=\id_E$. Thus $D\cong E$.
The identifications $\Phi(C)^\flat\cong C$ are natural in $C$,
so tilting is inverse to $\Phi$.
\end{proof}

\begin{proposition}[Comparison of quotients of a perfectoid ring and its tilt]\label[proposition]{prop:tiltquotient}
Let $R$ be a perfectoid ring, and let $\varpi\in R$ and
$\varpi^\flat\in R^\flat$ satisfy
$((\varpi^\flat)^\sharp)=(\varpi)$.
If $R$ is $\varpi$-adically complete and $\varpi^p$ divides $p$, then
$b\mapsto b^\sharp\bmod\varpi$ induces an isomorphism
\[
 R^\flat/(\varpi^\flat)\cong R/(\varpi).
\]
\end{proposition}
\begin{proof}
Choose a generator $\xi=[a]+pu$ of $\ker\theta_R$.
Since $p\in(\varpi)$, the isomorphism $R^\flat/(a)\cong R/p$
identifies $R/(\varpi)$ with $R^\flat/(a,\varpi^\flat)$.
We prove $a\in((\varpi^\flat)^p)$. The element $a$ belongs to the
Jacobson radical of $R^\flat$ by $a$-adic completeness.
The image of $\varpi^\flat$ in $R/p$ generates the same ideal as
$\varpi\bmod p$, which lies in the Jacobson radical by $\varpi$-adic
completeness of $R$. Thus $\varpi^\flat$ also belongs to the Jacobson
radical of $R^\flat$.

Since $((\varpi^\flat)^\sharp)^p$ divides $p$, surjectivity of
$\theta_R$ gives $g,h\in W(R^\flat)$ with
$p-[\varpi^\flat]^pg=\xi h$. For each maximal ideal
$\mathfrak m\subset R^\flat$, the field $R^\flat/\mathfrak m$ is perfect.
In $W(R^\flat/\mathfrak m)$ the equality becomes $p=puh$, so cancellation
of $p$ shows that the image of $h$ is a unit. Consequently
$h\bmod p$ is a unit in $R^\flat$. Reducing $p-[\varpi^\flat]^pg=\xi h$
modulo $p$ gives $-(\varpi^\flat)^p(g\bmod p)=a(h\bmod p)$, as claimed.
Hence
\[
 R^\flat/(a,\varpi^\flat)=R^\flat/(\varpi^\flat).
\]
\end{proof}

\section{Flatness and descent of perfectoid algebras}
\subsection{Detection and preservation of \texorpdfstring{$K$}{K}-complete flatness}

\begin{lemma}[Tensoring with discrete modules supported on the closed fiber]\label[lemma]{lem:torsionflatness}
Let $A$ be a discrete ring, let $K\subset A$ be finitely generated,
and let $M\in\Mod_A$. If $M\otimes_A A/K$ is discrete and flat
over $A/K$, then $M\otimes_A-$ is an exact functor on discrete
$K$-torsion $A$-modules.
\end{lemma}
\begin{proof}
A discrete $K$-torsion module is the filtered union of its
submodules annihilated by $K^n$. The filtration by powers of $K$
of each such submodule has $A/K$-modules as its successive
quotients. Tensoring these filtrations with $M$ proves discreteness;
tensoring a short exact sequence then proves exactness.
\end{proof}

\begin{lemma}[Detection of $K$-complete flatness on the closed fiber]\label[lemma]{lem:adicflatness}
Let $A$ be a discrete ring with a finitely generated ideal of
definition $K$, and let $M\in\ModAdic{A}{K}$. Then $M$ is
$K$-completely flat if and only if $\Lambda_A M\otimes_A A/K$
is discrete and flat over $A/K$.
\end{lemma}
\begin{proof}
Suppose the reduction is discrete and flat.
Lemma~\ref{lem:torsionflatness} gives exactness on discrete
$K$-torsion modules. Write $K=(f_1,\ldots,f_r)$ and put
\[
 Q_n=\bigotimes_{j=1}^r\cofib(f_j^n:A\to A).
\]
Each $Q_n$ is bounded and connective, and its homotopy groups
are $K$-torsion. Its finite Postnikov filtration shows that
$\Lambda_A M\otimes_A Q_n$ is connective. Since
$\Lambda_A M\cong\lim_n(\Lambda_A M\otimes_A Q_n)$ by derived
$K$-adic completeness, $\Lambda_A M$ belongs to $(\Mod_A)_{\geq-1}$.

For a connective $K$-torsion module $X$, tensoring the fiber of
$X\to\tau_{\leq n}X$ with $\Lambda_A M$ gives a module in
degrees $\geq n$. The tensor product of $\Lambda_A M$ with
$\tau_{\leq n}X$ is connective by its finite Postnikov filtration.
It follows that $\Lambda_A M\otimes_A X$ is connective.
A coconnective $K$-torsion module $X$ is the filtered colimit of
its bounded truncations $\tau_{\geq-n}X$. The same finite
filtrations show that $\Lambda_A M\otimes_A X$ is coconnective.
Conversely, restriction of this $t$-exactness to discrete
$A/K$-modules proves flatness of the reduction.
\end{proof}

\begin{lemma}[Detection of $K$-complete faithful flatness on the closed fiber]\label[lemma]{lem:adicfaithfulflatness}
Let $A$ be a discrete ring with a finitely generated ideal of
definition $K$, and let $M\in\ModAdic{A}{K}$. Then $M$ is
$K$-completely faithfully flat if and only if
$\Lambda_A M\otimes_A A/K$ is discrete and faithfully flat over $A/K$.
\end{lemma}
\begin{proof}
By \cref{lem:adicflatness}, it remains to detect conservativity.
Every nonzero discrete $K$-torsion module has a nonzero submodule
annihilated by $K$. Exactness and faithful flatness on $A/K$-modules
therefore detect nonzero discrete $K$-torsion modules, and
$t$-exactness detects nonzero homotopy groups. Conversely,
conservativity restricted to $A/K$-modules gives faithful flatness.
\end{proof}

\begin{lemma}[Preservation of $K$-complete flatness under completed base change]\label[lemma]{lem:adicflatbasechange}
Let $A\to A'$ be a map of discrete rings, with ideals of definition
$K\subset A$ and $KA'\subset A'$, where $K$ is finitely generated.
If $M\in\ModAdic{A}{K}$ is $K$-completely flat, then
$M\ct_A A'$ is $KA'$-completely flat.
\end{lemma}
\begin{proof}
Apply \cref{lem:adicflatness} to
\[
 (M\ct_A A')\otimes_{A'}A'/KA'
 \cong (\Lambda_A M\otimes_A A/K)\otimes_{A/K}A'/KA'.
\]
\end{proof}

\begin{corollary}[Preservation of $K$-complete faithful flatness under completed base change]\label[corollary]{lem:adicfaithfulbasechange}
Under the hypotheses of \cref{lem:adicflatbasechange}, if $M$ is
$K$-completely faithfully flat, then $M\ct_A A'$ is
$KA'$-completely faithfully flat.
\end{corollary}
\begin{proof}
Use the same reduction formula and \cref{lem:adicfaithfulflatness}.
\end{proof}

\begin{lemma}[Preservation of $K$-complete flatness under filtered colimits]\label[lemma]{lem:adicflatcolimit}
Let $A$ be a discrete ring with a finitely generated ideal of
definition $K$. A filtered colimit of $K$-completely flat objects
in $\ModAdic{A}{K}$ is $K$-completely flat.
\end{lemma}
\begin{proof}
Reduction modulo $K$ commutes with these colimits. Apply
\cref{lem:adicflatness} and preservation of ordinary flatness
under filtered colimits.
\end{proof}

\begin{lemma}[Preservation of $K$-complete faithful flatness under filtered colimits of algebras]\label[lemma]{lem:adicfaithfulcolimit}
Let $A$ be a discrete ring with a finitely generated ideal of
definition $K$. A filtered colimit of $K$-completely faithfully
flat commutative algebras in $\ModAdic{A}{K}$ is
$K$-completely faithfully flat.
\end{lemma}
\begin{proof}
Flatness follows from \cref{lem:adicflatcolimit}.
Over each residue field of $A/K$, the reductions form a filtered
diagram of nonzero unital algebras. Their colimit is nonzero.
Apply \cref{lem:adicfaithfulflatness}.
\end{proof}

\begin{lemma}[Discreteness of $p$-completely flat modules over rings with bounded $p$-power torsion]\label[lemma]{lem:flatdiscrete}
Let $A$ be a discrete ring with bounded $p$-power torsion. If
$M\in\ModComp{A}$ is $p$-completely flat, then $\Lambda_A M$
is discrete and
\[
 \Lambda_A M\cong\ilim_n(\Lambda_A M\otimes_A A/p^n).
\]
Every term on the right is discrete and flat over $A/p^n$.
\end{lemma}
\begin{proof}
The finite filtration of an $A/p^n$-module by powers of $p$ and
\cref{lem:adicflatness} prove the assertion about each term.
The fiber of
$\cofib(p^n:A\to A)\to A/p^n$ is $A[p^n][1]$.
In this inverse system, the transition on $A[p^n]$ is
multiplication by $p$. Bounded $p$-power torsion therefore makes
the fiber system pro-zero. Tensoring with $\Lambda_A M$ and taking
limits gives the displayed isomorphism. The transition maps between
its discrete terms are surjective, so the limit is discrete.
This is the completion argument of \cite[Lemma~4.7]{BMS19}.
\end{proof}

\begin{lemma}[Preservation of a regular element under $(p,d)$-completely flat base change]\label[lemma]{lem:flatregularity}
Let $A$ be a discrete $(p,d)$-complete ring, where $d\in A$ is
a nonzerodivisor and $A/d$ has bounded $p$-power torsion. If
$M\in\ModAdic{A}{(p,d)}$ is $(p,d)$-completely flat, then $\Lambda_A M$
is discrete and multiplication by $d$ on it is injective.
\end{lemma}
\begin{proof}
Since $A/d$ is the cofiber of multiplication by $d$ on $A$,
$\Lambda_A M\otimes_A A/d$ is $p$-complete. It is $p$-completely flat
by \cref{lem:adicflatbasechange}, hence discrete by
\cref{lem:flatdiscrete}. Tensor the short exact sequences
\[
 A/d\xrightarrow{\ d^{n-1}\ }A/d^n\longrightarrow A/d^{n-1}
 \qquad(n\geq2)
\]
with $\Lambda_A M$. Induction shows that every
$\Lambda_A M\otimes_A A/d^n$ is discrete and that their transition
maps are surjective. Their limit is $\Lambda_A M$, which is
therefore discrete. The cofiber sequence for multiplication by $d$
now proves injectivity.
\end{proof}

\begin{lemma}[Detection of a lower homotopy bound modulo an element of completeness]\label[lemma]{lem:completeconnectivity}
Let $A$ be a discrete ring, let $t\in A$, and let $M\in\Mod_A$
be $t$-complete. For every $r\in\Z$,
\[
 M\in(\Mod_A)_{\geq r}
 \quad\Longleftrightarrow\quad
 \cofib(t:M\to M)\in(\Mod_A)_{\geq r}.
\]
\end{lemma}
\begin{proof}
For the reverse implication, the successive fibers of
$\cofib(t^{n+1}:M\to M)\to\cofib(t^n:M\to M)$ are
$\cofib(t:M\to M)$. Induction gives the bound for every term
and surjectivity of the transition maps on $\pi_r$. Their
inverse limit is $M$ and has the same bound.
\end{proof}

\subsection{Effective faithfully flat descent of perfectoid algebras}

\begin{lemma}[Faithfully flat detection of discrete complete modules with bounded torsion]\label[lemma]{lem:discreteboundeddescent}
Let $A\to B$ be a $p$-completely faithfully flat map of discrete
$p$-complete rings, let $M\in\ModComp{A}$, and let $c\geq0$.
Then $\Lambda_A M$ is discrete with $p^c\Lambda_A M[p^\infty]=0$
if and only if $\Lambda_B(M\ct_A B)$ has these properties.
\end{lemma}
\begin{proof}
Put $N=\fib(\Lambda_A M\to(\Lambda_A M)[1/p])\in\Mod_A$.
The asserted properties of $\Lambda_A M$ are equivalent to
\[
 \pi_iN=0\ (i\ne-1,0),\qquad p^c\pi_0N=0,\qquad
 p:\pi_{-1}N\twoheadrightarrow\pi_{-1}N.
\]
For the converse implication, complete the Postnikov fiber sequence
$\pi_0N\to N\to(\pi_{-1}N)[-1]$ at $p$.
The first term is already complete and discrete. If $L$ is a
$p$-divisible $p$-torsion module, then
\[
 \widehat{L[-1]}_p\cong\ilim_n L[p^n]
\]
is discrete, since the transition maps are multiplication by $p$
and are surjective. This proves discreteness of $\Lambda_A M$;
then $\pi_0N=\Lambda_A M[p^\infty]$ gives its torsion bound.
Finally, $N\otimes_A B$ is the torsion realization of $M\ct_A B$.
Tensoring with $B$ is exact and conservative on $p$-torsion modules,
so it preserves and detects the three displayed conditions.
\end{proof}

\begin{lemma}[Faithfully flat descent for modules and complete modules]\label[lemma]{lem:completecechdescent}
Let $A\to B$ be a faithfully flat map of connective commutative
rings. With $B^q=B^{\otimes_A(q+1)}$, extension of scalars gives
\[
 \Mod_A\ \xrightarrow{\ \sim\ }\ \ilim_{[q]\in\Delta}\Mod_{B^q}.
\]
Let $A\to B$ instead be a map of connective $t$-complete commutative
algebras over a discrete ring $H$, where $t\in H$ is a nonzerodivisor.
If $A\otimes_H H/t\to B\otimes_H H/t$ is faithfully flat, then
\[
 \ModAdic{A}{(t)}\ \xrightarrow{\ \sim\ }\
 \ilim_{[q]\in\Delta}\ModAdic{B^{\ct_A(q+1)}}{(t)}
\]
for the $t$-adic topology. Both isomorphisms are symmetric monoidal.
\end{lemma}
\begin{proof}
For faithfully flat $A\to B$, the right adjoint takes the limit of
the underlying $A$-modules. First fix $d$ and a descent datum
$N^\bullet$ with each $N^q$ in degrees $\le d$. Flatness gives
\[
 B\otimes_A\Tot N^\bullet
 \ \cong\ \Tot(B\otimes_A N^\bullet).
\]
Indeed, tensoring commutes with finite partial totalizations. The
fiber from the $m$th partial totalization to the preceding one is
the $m$-fold loop of the normalized degree-$m$ term, hence is in
degrees $\le d-m$. Flatness preserves these bounds. Thus both sides
in each fixed degree are computed by a finite partial totalization.
After base change to $B$, multiplication $B\otimes_A B\to B$ splits
the cover. The augmented \v Cech diagram for the datum over $B$
therefore has an extra codegeneracy and its limit is $N^0$. This
proves the counit in degree zero, hence in every degree by scalar
extension. The same split diagram gives the adjunction unit for an
$A$-module in degrees $\le d$ after tensoring with $B$. Faithful
flatness detects this isomorphism.

For an arbitrary descent datum the truncations $\tau_{\le d}N^q$
again form descent data. In fact, every $N^q$ is extended from a
vertex along a flat map $B\to B^q$, so truncation commutes with
these extensions and is compatible with every map of simplices.
The descended modules form a Postnikov tower by the bounded-above
case. Tensoring with $B$ carries its limit to the limit of the
extended tower, since it is $t$-exact and module categories over
connective rings are left complete. This proves the first formula.

Put $A_n=A\otimes_H H/t^n$. Reduction gives a symmetric monoidal
isomorphism
\begin{equation}\label{eq:completemodtower}
 \ModAdic{A}{(t)}\ \xrightarrow{\ \sim\ }\ \ilim_n\Mod_{A_n}.
\end{equation}
To see effectivity, let $(M_n)$ be a compatible family and set
$M=\lim_n M_n$ in $\Mod_A$. The module $M$ is $t$-complete.
For $n\ge k$, the fiber of $H/t^n\otimes_H H/t^k\to H/t^k$ is
$(t^{n-k}H/t^n)[1]\cong(H/t^k)[1]$ as an $H/t^n$-module.
The transition from $n+1$ to $n$ is multiplication by $t$ under
this identification. Tensoring over $H/t^n$ with $M_n$ gives the
fiber of $M_n\otimes_H H/t^k\to M_k$. Its tower has zero limit
because every composite of $k$ transitions is null. The $H$-module
$H/t^k$ is dualizable, so $M\otimes_H H/t^k\cong M_k$. Conversely,
a $t$-complete module is the limit of its reductions.

Write $B_n=B\otimes_H H/t^n$. Each $A_n\to B_n$ is faithfully flat.
A discrete $\pi_0 A_n$-module has a finite filtration by powers of
$t$, and scalar extension on each quotient is computed along
$A_1\to B_1$. Exactness and faithfulness on discrete modules follow
by this filtration. Apply the first formula at every $n$ and commute
the two limits in \eqref{eq:completemodtower}. The \v Cech terms
modulo $t^n$ are $B_n^{\otimes_{A_n}(q+1)}$, as required.
\end{proof}

Taking commutative algebra objects in either formula gives
effective descent for commutative algebras. Taking endomorphisms of
the units gives the corresponding formula for the rings. Dualizable
modules satisfy the same descent since the duals, evaluations and
coevaluations are determined in the limit of symmetric monoidal
categories.

\begin{lemma}[Functorial trivialization of the Fontaine conormal module modulo $p$]\label[lemma]{lem:fontaine-conormal}
For a perfectoid ring $R$, put $I_R=\ker\theta_R\subset W(R^\flat)$.
There is a functorial isomorphism of discrete $R/p$-modules
\[
 I_R/(I_R^2+pI_R)\longrightarrow R/p,
 \qquad x=[\bar x]+p x_1\longmapsto\theta_R(x_1)\bmod p.
\]
Here $\bar x\in R^\flat$ is the reduction of $x$ modulo $p$.
\end{lemma}
\begin{proof}
Choose a generator $\xi=[a]+pu$ of $I_R$ and write
$t=[b]+pv\in W(R^\flat)$. Then
\[
 t\xi=[ab]+p\bigl([b]u+[a]v+puv\bigr).
\]
Under $R/p\cong R^\flat/(a)$, the proposed map sends
$t\xi$ to $b\bar u$. Since $\bar u$ is a unit, it induces
the stated isomorphism. Functoriality follows from the
functoriality of the Witt expansion and the Fontaine map.
\end{proof}

\begin{lemma}[Descent of Fontaine thickenings along a $p$-completely faithfully flat map]\label[lemma]{lem:fontaine-thickening-descent}
Let $A\to B$ be a $p$-completely faithfully flat map of discrete
$p$-complete rings, with $B$ and $B\ct_A B$ perfectoid. Put
\[
 B^q=B^{\ct_A(q+1)},\qquad
 I^q=\ker\bigl(W((B^q)^\flat)\xrightarrow{\theta}B^q\bigr).
\]
The modules $I^q/(I^q)^2$ descend to an invertible discrete
$A$-module $L$. For $m\geq1$, the rings
\[
 H_m=\ilim_{[q]\in\Delta}W((B^q)^\flat)/(I^q)^m
\]
are discrete and fit into short exact sequences of discrete
$\Z_p$-modules
\[
 0\longrightarrow L^{\otimes_A m}\longrightarrow H_{m+1}
   \longrightarrow H_m\longrightarrow0.
\]
There are canonical isomorphisms
\[
 H_1\cong A,\qquad
 W(A^\flat)\cong\ilim_m H_m,
\]
under which the projection to $H_1$ is $\theta_A$.
\end{lemma}
\begin{proof}
Every $B^q$ is perfectoid by \cref{prop:tensor}.
Lemma~\ref{lem:fontaine-basechange} makes the conormal modules
compatible with base change. Lemma~\ref{lem:completecechdescent}
identifies $H_1\cong A$ and descends the conormal modules to
$L\in\ModComp{A}$. Its realization $\Lambda_A L$ is discrete
by \cref{lem:discreteboundeddescent}, since the conormal module
over $B$ is free of rank one and $pB[p^\infty]=0$.
The functorial trivializations of \cref{lem:fontaine-conormal}
descend along the faithfully flat map $A/p\to B/p$ to give
$\Lambda_A L\otimes_A A/p\cong A/p$. Choose a lift of $1$
to $\Lambda_A L$. The resulting map $A\to\Lambda_A L$ is an
isomorphism: its cofiber is $p$-complete and vanishes on tensoring
with $A/p$, hence also with $\cofib(p:A\to A)$, whose homotopy
groups are $A/p$ and $A[p]$. Thus $L$ is represented by a free
rank-one $A$-module, also denoted by $L$.
Descent of
$(I^q)^m/(I^q)^{m+1}\cong(I^q/(I^q)^2)^{\otimes_{B^q}m}$
gives fiber sequences
\[
 L^{\otimes_A m}\longrightarrow H_{m+1}\longrightarrow H_m.
\]
Induction makes every $H_m$ discrete and every transition map
surjective. Hence $\ilim_m H_m$ is discrete. Completeness gives
\[
 \ilim_m H_m\cong\ilim_{[q]\in\Delta}W((B^q)^\flat).
\]
Since this limit is discrete, preservation of ordinary limits
by Witt vectors and tilting identifies it with $W(A^\flat)$.
The projection to $H_1\cong A$ is induced by the Fontaine maps.
\end{proof}

\begin{theorem}\label[theorem]{lem:perfectoidcechdescent}
Let $A\to B$ be a $p$-completely faithfully flat map of discrete
$p$-complete rings. If $B$ and $B\ct_A B$ are perfectoid,
then $A$ is perfectoid.
\end{theorem}
\begin{proof}
Use the rings $B^q,H_m$, the ideals $I^q$, and the invertible
$A$-module $L$ of \cref{lem:fontaine-thickening-descent}.
Choose a generator of the free rank-one $A$-module $L$ and lift
its image in $H_2$ through the surjection $W(A^\flat)\to H_2$
to an element $d\in\ker\theta_A$.
Its image $d_q$ generates $I^q/(I^q)^2$, hence $I^q$, because
$I^q$ lies in the Jacobson radical of $W((B^q)^\flat)$.

Multiplication by $d$ on
$W(A^\flat)\cong\ilim_{[q]\in\Delta}W((B^q)^\flat)$ is injective,
since multiplication by each $d_q$ is injective. Taking cofibers gives
\[
 W(A^\flat)/(d)
   \cong\ilim_{[q]\in\Delta}W((B^q)^\flat)/(d_q)
   \cong\ilim_{[q]\in\Delta}B^q\cong A.
\]
Write $d=[a]+pu$. The images of $u$ in all the Witt rings
$W((B^q)^\flat)$ are units, so $u$ is a unit.
Completeness of those Witt rings for $(d_q)$ makes $W(A^\flat)$
$d$-complete and $A^\flat$ $a$-adically complete.
Apply \cref{lem:witt}.
\end{proof}

\begin{corollary}[Effective $p$-completely faithfully flat descent of perfectoid algebras]\label[corollary]{lem:perfectoiddescent}
Let $S\to S'$ be a $p$-completely faithfully flat map of perfectoid
rings, and let $A$ be a $p$-complete $S$-algebra. Then
\[
 A\text{ is perfectoid}
 \quad\Longleftrightarrow\quad
 A\ct_S S'\text{ is perfectoid}.
\]
Writing $\mathrm{PerfAlg}_T\subseteq\CAlg_T$ for the full
subcategory of perfectoid $T$-algebras, completed extension
of scalars induces an isomorphism
\[
 \mathrm{PerfAlg}_S\longrightarrow
 \ilim_{[q]\in\Delta}\mathrm{PerfAlg}_{(S')^{\ct_S(q+1)}}.
\]
\end{corollary}
\begin{proof}
Put $B=A\ct_S S'$. If $A$ is perfectoid, $B$ is perfectoid by
\cref{prop:tensor}. Conversely, suppose $B$ is perfectoid.
By \cref{lem:witt,lem:discreteboundeddescent}, $A$ is discrete with
$pA[p^\infty]=0$. The map $A\to B$ is $p$-completely faithfully
flat by \cref{lem:adicfaithfulbasechange}. Its tensor square is
\[
 B\ct_A B\cong B\ct_{S'}(S'\ct_S S'),
\]
which is perfectoid by two applications of \cref{prop:tensor}.
Theorem~\ref{lem:perfectoidcechdescent} now gives perfectoidness of
$A$. The isomorphism of categories follows by restricting descent
for commutative algebras in \cref{lem:completecechdescent}
to the perfectoid algebras.
\end{proof}

\begin{corollary}[Perfectoidness is local for finite completed principal covers]\label[corollary]{cor:perfectoid-zariski}
Let $A$ be a discrete $p$-complete ring, and let
$f_1,\ldots,f_n\in A$ have images generating the unit ideal in $A/p$.
Then $A$ is perfectoid if and only if every
$\widehat{A[1/f_i]}_p$ is perfectoid.
\end{corollary}
\begin{proof}
The forward implication is \cref{lem:perfectoidlocalizations}.
For the converse, put $B=\prod_i\widehat{A[1/f_i]}_p$,
which is perfectoid by \cref{lem:perfectoidproducts}.
The map $A\to B$ is $p$-completely faithfully flat by
\cref{lem:adicfaithfulflatness}, since
\[
 B\otimes_A A/p\cong\prod_i(A/p)[1/f_i].
\]
Each $\widehat{A[1/(f_if_j)]}_p$ is a $p$-completed localization
of $\widehat{A[1/f_i]}_p$. Thus
\[
 B\ct_A B\cong\prod_{i,j}\widehat{A[1/(f_if_j)]}_p
\]
is perfectoid by \cref{lem:perfectoidlocalizations,lem:perfectoidproducts}.
Theorem~\ref{lem:perfectoidcechdescent} proves that $A$ is perfectoid.
\end{proof}

\begin{lemma}[Faithfully flat detection of $p$-complete flatness]\label[lemma]{lem:flatnessdescent}
Let $S\to S'$ be a $p$-completely faithfully flat map of discrete
$p$-complete rings. An object $M\in\ModComp{S}$ is
$p$-completely flat if and only if $M\ct_S S'$ is
$p$-completely flat over $S'$.
\end{lemma}
\begin{proof}
Use \cref{lem:adicflatness} and faithfully flat descent over
$S/p\to S'/p$ in
\[
 (M\ct_S S')\otimes_{S'}S'/p
 \cong(\Lambda_S M\otimes_S S/p)\otimes_{S/p}S'/p.
\]
\end{proof}

\begin{corollary}[Faithfully flat detection of $p$-complete faithful flatness]\label[corollary]{lem:faithfulflatnessdescent}
Under the hypotheses of \cref{lem:flatnessdescent}, $M$ is
$p$-completely faithfully flat if and only if $M\ct_S S'$ is
$p$-completely faithfully flat over $S'$.
\end{corollary}
\begin{proof}
Apply \cref{lem:adicfaithfulflatness} to the same reduction formula.
\end{proof}

\begin{lemma}[Faithfully flat detection of surjectivity of complete modules]\label[lemma]{lem:surjectivitydescent}
Let $S\to S'$ be a $p$-completely faithfully flat map of discrete
$p$-complete rings. A map $u:M\to N$ of discrete $p$-complete
$S$-modules is surjective if and only if
$\pi_0(u\ct_S S')$ is surjective.
\end{lemma}
\begin{proof}
Let $Q$ and $Q'$ be the ordinary cokernels of $u$ and
$\pi_0(u\ct_S S')$, respectively. For a $p$-complete module $M$, let $s$ be the shift on
$\prod_{n\ge0}M$ whose components are multiplication by $p$.
The fiber of $1-s$ is $\Hom_{\Z}(\Z[1/p],M)=0$.
Thus $1-s$ is also an isomorphism on
$\prod_{n\ge0}\pi_jM$ for each $j$, proving that the discrete
module $\pi_jM$ is $p$-complete. Apply this to the two cofibers
to see that $Q$ and $Q'$ are $p$-complete. Reduction gives
\[
 Q'/pQ'\cong(Q/pQ)\otimes_{S/p}S'/p.
\]
A discrete $p$-complete module $L$ with $L/pL=0$ vanishes:
successive $p$-divisions of any element define a map
$\Z[1/p]\to L$, which vanishes by $p$-completeness.
Faithful flatness of $S/p\to S'/p$ now gives $Q=0$ if and only if
$Q'=0$.
\end{proof}

\section{Prismatic cohomology}
\subsection{Relative prismatic cohomology}
\begin{definition}
A discrete $\delta$-ring is a discrete ring $H$ with an operation
$\delta$ satisfying $\delta(0)=\delta(1)=0$ and
\begin{align*}
 \delta(x+y)&=\delta(x)+\delta(y)
       -\sum_{i=1}^{p-1}\frac1p\binom pi x^iy^{p-i},\\
 \delta(xy)&=x^p\delta(y)+y^p\delta(x)+p\delta(x)\delta(y).
\end{align*}
Its Frobenius lift is $\varphi(x)=x^p+p\delta(x)$.
An element $d$ is distinguished if $\delta(d)$ is a unit.
For $d=[a]+pu\in W(B)$, one has $\delta(d)\bmod p=(u\bmod p)^p$,
so $d$ is distinguished exactly when $u$ is a unit.
The free $\delta$-$H$-algebra on $y$ has underlying ring
$H[y_0,y_1,\ldots]$, with $\delta(y_i)=y_{i+1}$.
A discrete $\delta$-ring is \emph{perfect} if $\varphi$ is an
isomorphism.
\end{definition}

\begin{definition}[The derived free-$\delta$ monad]
\label[definition]{def:deltamonad}
Equip $\Z_p$ with $\delta(a)=(a-a^p)/p$. On finite free discrete
$\Z_p$-modules the free-$\delta$ functor has underlying module
\[
 F_\delta(\Z_p^{\oplus S})
   =\Z_p[x_{s,j}\mid s\in S,\ j\geq0],
 \qquad \delta(x_{s,j})=x_{s,j+1}.
\]
Give $x_{s,j}$ weight $p^j$, and write $F_{\delta,\le d}$ for
the subfunctor spanned by monomials of weight at most $d$.
Let $\operatorname{Sym}^{\delta,\le d}$ be its
sifted-colimit-preserving polynomial extension of degree at
most $d$ to $\Mod_{\Z_p}$, and put
\[
 \operatorname{Sym}^{\delta}
       =\colim_d\operatorname{Sym}^{\delta,\le d}.
\]
Here degree at most $d$ means that every $(d+1)$-cube whose
two-dimensional faces are pushouts is carried to a cartesian
cube. The categorical extension theorem supplies these
extensions and extends substitution to a monad structure on
$\operatorname{Sym}^{\delta}$. Define
$\DAlg^\delta_{\Z_p}$ to be its category of algebras; their
underlying modules may be nonconnective.
\end{definition}

We use this categorical extension theorem and the following
formal properties without proof
\cite[Theorem~2.3.9 and Proposition~2.3.12]{Holeman}.
The inclusion of the variables $x_{s,0}$ induces a map of
monads $\operatorname{Sym}\to\operatorname{Sym}^{\delta}$.
The resulting forgetful functor
\[
 U:\DAlg^\delta_{\Z_p}\longrightarrow\DAlg_{\Z_p}
\]
preserves small limits and colimits and admits both a left
adjoint $F^\delta_{\Z_p}$ and a right adjoint $W$.
For $H\in\DAlg^\delta_{\Z_p}$, put
$\DAlg_H^\delta=(\DAlg^\delta_{\Z_p})_{H/}$; the relative
adjoints are denoted by $F_H^\delta$ and $W_H$.
The forgetful functors
\[
 \DAlg_H^\delta\longrightarrow\DAlg_H
                       \longrightarrow\CAlg_H
\]
preserve pushouts, whose underlying ring spectra are therefore
relative tensor products
\cite[Proposition~4.2.27]{Raksit}.

Fix a perfectoid ring $R$ and a generator $d$ of
$\ker(\theta_R:W(R^\flat)\to R)$, so $R=W(R^\flat)/(d)$.
Write $\DAlg_{W(R^\flat)}^{\delta,(p,d)\text{-}\mathrm{comp}}$
for derived $\delta$-$W(R^\flat)$-algebras whose underlying
modules are $(p,d)$-complete, and $U$ for the forgetful functor.

\begin{proposition}[The prismatic adjunction]
\label[proposition]{prop:transmutation}
Reduction modulo $d$ has a left adjoint
\[
 \Delta_{-/W(R^\flat)}:
 \DAlg_R^{\pc}\rightleftarrows
 \DAlg_{W(R^\flat)}^{\delta,(p,d)\text{-}\mathrm{comp}}:
 (D\longmapsto UD\otimes_{W(R^\flat)}R).
\]
Thus, for every $T\in\DAlg_R^{\pc}$ and complete derived
$\delta$-$W(R^\flat)$-algebra $D$,
\[
 \Map_{\DAlg_{W(R^\flat)}^\delta}
        (\Delta_{T/W(R^\flat)},D)
 \cong\Map_{\DAlg_R}
        (T,UD\otimes_{W(R^\flat)}R).
\]
The algebra $\Delta_{T/W(R^\flat)}$ is the relative prismatic
cohomology of $T$.
\end{proposition}
\begin{proof}
The $W(R^\flat)$-module
$R=\operatorname{cofib}(d:W(R^\flat)\to W(R^\flat))$ is dualizable.
The reduction functor therefore preserves limits; it is also
accessible. The adjoint functor theorem supplies its left adjoint.
\end{proof}

\subsection{Properties of prismatic cohomology}

\begin{proposition}[Prismatic cohomology preserves completed pushouts and filtered colimits]\label[proposition]{prop:prismaticcolimits}
Let $P$ be perfectoid, let $d$ generate $\ker\theta_P$, and let
$T_1\leftarrow T_0\to T_2$ be a diagram in $\DAlg_P^{\pc}$.
Then
\[
 \Delta_{T_1\ct_{T_0}T_2/W(P^\flat)}
 \cong\widehat{\Delta_{T_1/W(P^\flat)}
       \otimes_{\Delta_{T_0/W(P^\flat)}}
       \Delta_{T_2/W(P^\flat)}}_{(p,d)}.
\]
Relative prismatic cohomology also preserves completed filtered colimits.
\end{proposition}
\begin{proof}
The adjunction in \cref{prop:transmutation} makes $\Delta$ preserve
colimits in complete derived $\delta$-algebras. Their underlying
derived algebras have the same colimits because the forgetful
functor has the cofree Witt functor as a right adjoint.
\end{proof}

\begin{proposition}[Change of perfectoid coefficients in prismatic cohomology]\label[proposition]{prop:prismaticbasechange}
Let $P\to P'$ be a map of perfectoid rings, let $d$ generate
$\ker\theta_P$, and let $T\in\DAlg_P^{\pc}$. Then
\[
 \Delta_{(T\ct_PP')/W(P'^\flat)}
 \cong\widehat{\Delta_{T/W(P^\flat)}
       \otimes_{W(P^\flat)}W(P'^\flat)}_{(p,d)}.
\]
\end{proposition}
\begin{proof}
Maps from either side to
a complete derived $\delta$-$W(P'^\flat)$-algebra $D$ identify with
\[
 \Map_{\DAlg_P}(T,D\otimes_{W(P'^\flat)}P').
\]
Here $W(P'^\flat)\otimes_{W(P^\flat)}P\cong P'$ by the Witt
presentations in \cref{lem:fontaine-basechange}.
\end{proof}

\begin{lemma}[Prismatic cohomology recovers the Witt presentation of a perfectoid algebra]\label[lemma]{lem:perfectcoefficients}
Let $C$ be a perfect $R^\flat$-algebra complete at $(d\bmod p)$. For
$D\in\DAlg_{W(R^\flat)}^{\delta,(p,d)\text{-}\mathrm{comp}}$, reduction gives
\[
 \Map_{\DAlg_{W(R^\flat)}^\delta}(W(C),D)
       \cong\Map_{\DAlg_R}(W(C)/d,D\otimes_{W(R^\flat)} R).
\]
In particular $\Delta_{(W(C)/d)/W(R^\flat)}=W(C)$.
\end{lemma}
\begin{proof}
For every perfect discrete $\F_p$-algebra $E$, the $p$-completed
cotangent module of $W(E)$ over $\Z_p$ vanishes. Its reduction
modulo $p$ is the cotangent module of $E$ over $\F_p$, on which
Frobenius induces both an isomorphism and the zero map.
Consequently, for any $p$-complete derived commutative
$\Z_p$-algebra $B$, reduction induces an isomorphism
\[
 \Map_{\DAlg_{\Z_p}}(W(E),B)
   \xrightarrow{\ \sim\ }
 \Map_{\DAlg_{\Z_p}}(W(E),B\otimes_{\Z_p}\F_p).
\]
Indeed, for each square-zero extension
$B\otimes_{\Z_p}\Z/p^{n+1}\to B\otimes_{\Z_p}\Z/p^n$,
the obstruction and the space of lifts are computed by maps from
the cotangent module into $p$-complete modules. Taking the limit over $n$ gives the formula.

Suppose $B$ also has a derived $\delta$-structure. By
\cite[Theorem~2.4.4]{Holeman}, a derived $\delta$-map over a given
algebra map $f:W(E)\to B$ is a homotopy
$f\circ\varphi_{W(E)}\simeq\varphi_B\circ f$ lifting the specified
naturality homotopy for Frobenius modulo $p$. The displayed
isomorphism identifies the two path spaces with these endpoints.
Thus the space of lifts of the specified homotopy is contractible.
Applying this to $E=C$ and $E=R^\flat$, then taking the fibers of
restriction along $W(R^\flat)\to W(C)$ at the structure map to $D$,
identifies the spaces of $\delta$-maps and algebra maps over $W(R^\flat)$.

The transitivity sequence gives vanishing of the $p$-completed
cotangent module of $W(C)$ over $W(R^\flat)$. Square-zero lifting
through $D\otimes_{W(R^\flat)}W(R^\flat)/(d^n)$ and
$d$-completeness of $D$ now identify
\[
 \Map_{\DAlg_{W(R^\flat)}}(W(C),D)
 \cong \Map_{\DAlg_R}(W(C)/d,D\otimes_{W(R^\flat)}R).
\]
Here $W(C)\otimes_{W(R^\flat)}R$ is discrete and equal to $W(C)/d$
by \cref{lem:witt}. The assertion about prismatic cohomology follows
from \cref{prop:transmutation}.
\end{proof}

\begin{lemma}[Filtered colimits commute with totalizations of uniformly bounded-above cosimplicial modules]\label[lemma]{lem:boundedtotalization}
Let $\{M_\alpha^\bullet\}_\alpha$ be a filtered diagram of
cosimplicial objects of $\Mod_{\Z}$ with
$M_\alpha^q\in(\Mod_{\Z})_{\leq N}$ for one integer $N$
and all $\alpha,q$. Then
\[
 \colim_\alpha\Tot M_\alpha^\bullet
   \cong\Tot\bigl(\colim_\alpha M_\alpha^\bullet\bigr).
\]
\end{lemma}

\begin{lemma}[Polynomial transmutation is computed by the Witt translation action]\label[lemma]{lem:polynomialtransmutation}
Let $P$ be perfectoid and let $d$ generate $\ker\theta_P$.
The algebra $\Delta_{P\langle x\rangle/W(P^\flat)}$ is the
$(p,d)$-completion of the functions on the Witt translation action
$x\mapsto x+dz$. Equivalently,
\[
 \Delta_{P\langle x\rangle/W(P^\flat)}
 \cong\widehat{\Tot_{[q]\in\Delta}
       W(P^\flat)\{x,z_1,\ldots,z_q\}_\delta}_{(p,d)}.
\]
This identification respects polynomial substitution.
\end{lemma}
\begin{proof}
Let $H$ be a discrete $\delta$-$\Z_p$-algebra and let $e\in H$ be a
nonzerodivisor. Denote by $K_e^\bullet$ the cosimplicial
finite free $H$-module with
$K_e^q=Hx\oplus\bigoplus_{j=1}^qHz_j$ associated with the
additive action $x\mapsto x+ez$. Its coface maps insert an
initial translation, add two consecutive translation
parameters, or omit the last parameter; its codegeneracies
set a translation parameter to zero. Its normalized terms
are $H\xrightarrow{e}H$ in degrees $0$ and $1$. Hence
\[
 \Tot K_e^\bullet=\fib(e:H\to H)=(H/e)[-1].
\]
The polynomial Kan extension defining the free-$\delta$
functor gives
\begin{equation}\label{eq:polynomialdeltabar}
 \operatorname{Sym}^{\delta}_H((H/e)[-1])
 \cong\Tot_{[q]\in\Delta}
       H\{x,z_1,\ldots,z_q\}_{\delta}.
\end{equation}
For a bounded-weight piece of weight at most $r$, the normalized
cosimplicial terms vanish above degree $r$: a normalized monomial
contains a variable from each translation parameter. Its
totalization is therefore finite and computes the right Kan
extension on this finite projective presentation. Taking the
filtered colimit over $r$ gives \eqref{eq:polynomialdeltabar}.
The terms are discrete, so \cref{lem:boundedtotalization}
justifies this interchange of colimit and totalization.
The monad operations give the algebra structures in this formula.

Duality for $H/e$ identifies the left adjoint to reduction
on a polynomial algebra with the left side of
\eqref{eq:polynomialdeltabar}. In particular,
\[
 \Delta_{P\langle x\rangle/W(P^\flat)}
 \cong\widehat{\operatorname{Sym}^{\delta}_{W(P^\flat)}
                         (P[-1])}_{(p,d)}.
\]
The cosimplicial algebra on the right of
\eqref{eq:polynomialdeltabar} is the algebra of functions
on the action groupoid for multiplication by $e$ on the
additive Witt group. Indeed, a map from a free
$\delta$-algebra to the cofree Witt algebra is specified
by the images of its free generators; the coface
$x\mapsto x+ez$ becomes Witt addition and multiplication
by the image of $e$.
Multiplication of arrows with parameters $z,z'$ and
initial points $x,x'$ has parameter
$xz'+x'z+ezz'$, since
\[
 (x+ez)(x'+ez')-xx'=e(xz'+x'z+ezz').
\]
Thus the isomorphism \eqref{eq:polynomialdeltabar} respects the ring operations on
the quotient and, in particular, the substitution $x\mapsto x^p$.

\end{proof}

\paragraph{Smith ideal quotients.}
Equip $\operatorname{Fun}(\Delta^1,\mathrm{Sp})$ with the
pushout-product tensor product
\[
 (I\to A)\mathbin{\square}(J\to B)
 =\bigl((I\otimes B)\amalg_{I\otimes J}(A\otimes J)
                 \longrightarrow A\otimes B\bigr).
\]
An $E_\infty$ \emph{Smith ideal} is a commutative algebra object
for this tensor product, whose unit is $0\to\mathbb S$.
The symmetric monoidal isomorphism
\[
 (I\to A)\longmapsto(A\to\cofib(I\to A))
\]
to the arrow category with pointwise tensor product identifies
Smith ideals with morphisms of $E_\infty$-rings. Write
$A\to[A/I]$ for the quotient morphism. Equivalently, its
\v Cech nerve is the internal groupoid
\[
 G_n=\underbrace{A\times_{[A/I]}\cdots\times_{[A/I]}A}_{n+1},
 \qquad |G_\bullet|\cong[A/I].
\]
These correspondences also hold for sheaves of spectra.
If $I$ and $A$ are connective, the groupoid is connective,
and passage to underlying spaces preserves this realization.
For the pushout-product tensor product, see
\cite[\S\S1,4]{HoveySmith}.

\begin{lemma}[The Witt quotient by $p$ is the divided-power translation quotient]\label[lemma]{lem:witttranslationquotient}
Let $k$ be an animated $\F_p$-algebra. Work on the site of affine
formal schemes $\Spf T$ for animated $k$-algebras $T$, with the descendable topology.
Write $W$ for the sheaf of animated $W(k)$-algebras $T\mapsto W(T)$,
and $\mathbf G_a$ for the sheaf of animated $k$-algebras $T\mapsto T$.
Their underlying sheaves of spaces are represented by
$\Spf k[w_0,w_1,\ldots]$ and $\Spf k[x]$, respectively.
Let $\Gamma(z)$ be the extension to $k$ of the ordinary
divided-power polynomial algebra over $\F_p$, so
\[
 \Gamma(z)\cong\bigoplus_{n\geq0}kz^{[n]},\qquad
 z^{[i]}z^{[j]}=\binom{i+j}{i}z^{[i+j]},\qquad
 \Delta(z^{[n]})=\sum_{i+j=n}z^{[i]}\otimes z^{[j]}.
\]
Let $i:\mathbf G_a^\sharp\to\mathbf G_a$ be the Smith ideal
represented by
\[
 k[x]\longrightarrow\Gamma(z),\qquad x\longmapsto z^{[1]}.
\]
Its addition is defined by $\Delta$, and its $\mathbf G_a$-module action
is represented by
\[
 \Gamma(z)\longrightarrow k[x]\otimes_k\Gamma(z),\qquad
 z^{[n]}\longmapsto x^n\otimes z^{[n]}.
\]
There is an isomorphism of quotient sheaves of animated $k$-algebras
\[
 [W/pW]\cong[\mathbf G_a/\mathbf G_a^{\sharp}].
\]
On the left, the coefficient action is induced by Witt Frobenius:
$W(k)\xrightarrow{F}W(k)\to[W/pW]$ factors through $k$.
\end{lemma}
\begin{proof}
By base change, assume $k=\F_p$.

The Smith ideal identity $i(u)v=i(v)u$ follows from
\[
 (z^{[1]})^n\otimes z^{[n]}
   =n!\,z^{[n]}\otimes z^{[n]}
   =z^{[n]}\otimes(z^{[1]})^n.
\]
This common map defines the multiplication $uv$ on
$\mathbf G_a^\sharp$.
The translation groupoid has objects $\mathbf G_a$ and arrows
$\mathbf G_a\oplus\mathbf G_a^\sharp$, with source $(x,u)\mapsto x$
and target $(x,u)\mapsto x+i(u)$.
The arrow algebra has coordinatewise addition, unit $(1,0)$, and multiplication
\[
 (x,u)(y,v)=(xy,\,xv+yu+uv).
\]
Its identity arrows are $(x,0)$ and its composition is
$(x,u),(x+i(u),v)\mapsto(x,u+v)$.
These coordinate formulas define an internal groupoid in sheaves of animated rings;
the equality $i(u)v=i(v)u$ ensures that composition preserves multiplication.
Its realization in that category defines
$[\mathbf G_a/\mathbf G_a^\sharp]$ and its animated ring structure.
The same construction for the Smith ideal $p:W\to W$ defines $[W/pW]$.

Witt Frobenius $F:W\to W$ raises every coordinate to its $p$th
power. Its coordinate algebra is free over the source, with basis
the monomials whose exponents are less than $p$. The zeroth-coordinate
map $W\to\mathbf G_a$ has a polynomial coordinate algebra.
Both bases contain $1$, so both maps are descendable and hence
epimorphisms of sheaves. Their kernels are $W[F]$ and $V(W)$,
respectively.

We identify $W[F]$ with $\mathbf G_a^\sharp$.
For the length-$n$ Witt functor $W_n$, the coordinate Hopf algebra of
$W_n[F]$ is
\[
 A_n=k[w_0,\ldots,w_{n-1}]/(w_0^p,\ldots,w_{n-1}^p).
\]
Its linear dual $A_n^\vee$ is a discrete commutative Hopf algebra.
Let $e_i\in A_n^\vee$ extract the coefficient of $w_i$.
These functionals form a basis of its primitive elements.
Give $w_i$ degree $p^i$; Witt addition preserves this grading.
The primitive element $e_i^p$ has degree $p^{i+1}$,
so it is a scalar multiple of $e_{i+1}$
for $i<n-1$, and $e_{n-1}^p=0$. For $n\geq2$, the coefficient of
$t_1\cdots t_p$ in Witt coordinate $1$ of
$[t_1]+\cdots+[t_p]$ is $-(p-1)!=1$.
Thus $e_0^p=e_1$. Verschiebung $W_{n-1}[F]\to W_n[F]$ sends
$e_i$ to $e_{i+1}$ on the dual Hopf algebras, so
\[
 e_i^p=e_{i+1}\quad(0\leq i<n-1),\qquad e_{n-1}^p=0.
\]
The products $\prod_i e_i^{a_i}$ with $0\leq a_i<p$ form a
basis: their pairing with the coordinate monomials is triangular
for total degree, with diagonal entries $\prod_i a_i!$.
Consequently
\[
 A_n^\vee\cong k[t]/(t^{p^n}),\qquad t\longmapsto e_0,
 \qquad\Delta(t)=t\otimes1+1\otimes t.
\]
Dualizing and taking the inverse limit of the $W_n[F]$ gives
$\mathbf G_a^\sharp\cong W[F]$, with coordinate map
$w_i\mapsto z^{[p^i]}$. In particular, the maps to $\mathbf G_a$
agree.

Consider the Smith ideal
\[
 W[F]\oplus W\longrightarrow W,\qquad (a,b)\longmapsto a+V(b),
\]
where $c\in W$ acts by $c\cdot(a,b)=(ca,F(c)b)$.
Its induced multiplication is
$(a,b)(a',b')=(aa',pbb')$, since
$aV(b')=V(F(a)b')=0$ for $a\in W[F]$.
Projection to the two summands gives the following morphisms of Smith ideals,
using $FV=p$:
\[
 \begin{array}{ccccc}
 \mathbf G_a^\sharp&\xleftarrow{\ \mathrm{pr}_1\ }&W[F]\oplus W
     &\xrightarrow{\ \mathrm{pr}_2\ }&W\\
 {\scriptstyle i}\downarrow&&\downarrow&&\downarrow{\scriptstyle p}\\
 \mathbf G_a&\xleftarrow{\ w_0\ }&W&\xrightarrow{\ F\ }&W.
 \end{array}
\]
Both squares are pullbacks by the kernel identifications above,
and the bottom maps are epimorphisms of sheaves. Hence both morphisms
induce isomorphisms of quotient sheaves of animated rings.
The map to the quotient by $p$ is $W$-linear for the action induced
by $F$, giving the stated coefficient map.
\end{proof}

\begin{lemma}[Invariants of a divided-power coaction defined by a locally nilpotent endomorphism]\label[lemma]{lem:dividedpowerinvariants}
Let $k$ be an animated $\F_p$-algebra, let $M\in\Mod_k$ be
discrete, and let $\partial:M\to M$ be a locally nilpotent
$k$-linear endomorphism. The invariants for the coaction
\[
 M\longrightarrow M\otimes_k\Gamma(z),\qquad
 m\longmapsto\sum_{n\geq0}\partial^n(m)z^{[n]}
\]
are $\fib(\partial:M\to M)\in\Mod_k$.
\end{lemma}
\begin{proof}
The corresponding $\Gamma(z)$-comodule has the cofree resolution
\[
 0\longrightarrow M
 \xrightarrow{\ m\mapsto\sum_n\partial^n(m)z^{[n]}\ }
 M\otimes_k\Gamma(z)
 \xrightarrow{\partial_z-\partial}
 M\otimes_k\Gamma(z)\longrightarrow0,
 \qquad \partial_z(z^{[n]})=z^{[n-1]}.
\]
The convention is $\partial_z(1)=0$.
Conjugation by the finite Taylor sum reduces exactness
to the fact that $\partial_z$ is surjective with kernel
$M$. A cofree comodule has no higher invariants: its bar
diagram has the extra codegeneracy given by its counit.
Taking invariants of the displayed resolution therefore
gives $\fib(\partial:M\to M)$ in $\Mod_k$.
\end{proof}

\begin{lemma}[Functions on the divided-power translation quotient are the de Rham algebra]\label[lemma]{lem:dividedpowerfunctions}
For an animated $\F_p$-algebra $k$, the functions on
$[\mathbf G_a/\mathbf G_a^{\sharp}]$ identify naturally
with the de Rham $E_\infty$-$k$-algebra of $k[x]$.
Its underlying object of $\Mod_k$ is
\[
 \fib\bigl(k[x]\xrightarrow{\partial_x}k[x]\,dx\bigr).
\]
\end{lemma}
\begin{proof}
First take $k=\F_p$. The translation action is given by
\[
 f(x+z^{[1]})=\sum_{n\geq0}\partial_x^n(f)z^{[n]}.
\]
Apply \cref{lem:dividedpowerinvariants} to $M=k[x]$ and
$\partial=\partial_x$. Its cofree resolution
is multiplicative. Use the derivation
$\partial_z-\partial_x$ and the exterior product on one
symbol $dz$, with $dz\wedge dz=0$. The Taylor map is an
algebra map. Taking invariants gives the de Rham
$E_\infty$-$k$-algebra of $k[x]$.

Extension of scalars carries this cofree resolution of $\F_p[x]$
to a cofree resolution of $k[x]$ for every animated $k$, proving
the assertion.
\end{proof}
\noindent For \cref{lem:witttranslationquotient}, see also
\cite[\S2.6]{Bhatt2022}.

\begin{theorem}[Reduction of polynomial prismatic cohomology to the de Rham algebra]\label[theorem]{thm:polynomialderham}
Let $P$ be perfectoid, put $k=P\otimes_{\Z_p}\F_p$, and give $k$
the coefficient map
$W(P^\flat)\xrightarrow{\varphi}W(P^\flat)\xrightarrow{\theta_P}P\to k$.
The only possibly nonzero homotopy groups of $k$ are $\pi_0 k=P/p$
and $\pi_1 k=P[p]$. There is an isomorphism of $E_\infty$-$k$-algebras
\[
 \Delta_{P\langle x\rangle/W(P^\flat)}\otimes_{W(P^\flat)} k
 \ \cong\ \operatorname{dR}_{k[x]/k}
\]
natural for polynomial substitutions. Extension of scalars along
$k\to\pi_0k=P/p$ gives the same formula over the ordinary quotient.
\end{theorem}
\begin{proof}
Let $d$ generate $\ker\theta_P$. With the indicated coefficient
map, the underlying $W(P^\flat)$-module of $k$ is
\begin{equation}\label{eq:derivedtwistedmodp}
 \cofib\!\left(\varphi^{-1}(d):W(P^\flat)/p\longrightarrow W(P^\flat)/p\right).
\end{equation}
This is the cofiber presentation of $P\cong W(P^\flat)/(d)$,
twisted by $\varphi$ and tensored over $\Z_p$ with $\F_p$. Since $p$ is regular on $W(P^\flat)$, formula
\eqref{eq:derivedtwistedmodp} makes $k$ a perfect $W(P^\flat)$-module.
Thus tensoring with $k$ preserves the totalization in
\cref{lem:polynomialtransmutation}. It also removes the
$(p,d)$-completion, since $(p,\varphi^{-1}(d))$ defines the
same topology.

Let $h_0:W(P^\flat)\to W(P)$ be the $\delta$-map adjoint to
$\theta_P$. Its zeroth coordinate on $d$ is zero in $P$,
so $h_0(d)=V(v)$ for a unique $v\in W(P)$. The zeroth coordinate
of $v$ is $\theta_P(\delta(d))$, a unit. The $\delta$-map adjoint
to $\theta_P\varphi$ is $Fh_0$. It sends $d$ to $F V(v)=pv$.
Under $W(P)\to W(k)$ the image of $v$ is invertible: its zeroth
coordinate is a unit in $\pi_0k$. Rescaling the translation
parameter by this image identifies the action in
\cref{lem:polynomialtransmutation} over $k$ with $x\mapsto x+pz$.

The two maps of Smith ideals in \cref{lem:witttranslationquotient}
also identify the $P$-actions. On objects they carry $h_0(c)$,
for $c\in W(P^\flat)$, to $Fh_0(c)$ on the Witt side and to the
image of $\theta_P(c)$ in $k$ on the divided-power side.
Write $\bar v$ for the image of $v$ in $W(k)$. The arrow with
parameter $(0,\bar v)$ has boundary $V(\bar v)$ and maps to
the parameters $\bar v$ and $0$, respectively. Thus the
nullhomotopy for $d$ in the Witt quotient corresponds to the
one supplied by $\theta_P(d)=0$ on the divided-power side.
The quotient over $k$ is therefore $[\mathbf G_a/\mathbf G_a^\sharp]$
with its $P$-action through $P\to k$.
Its functions are $\operatorname{dR}_{k[x]/k}$ by
\cref{lem:dividedpowerfunctions}. These isomorphisms respect polynomial substitutions since the
maps of Smith ideals respect the ring operations and the $P$-actions.
\end{proof}
\noindent Compare \cite[Theorem 6.4 and Corollary 15.4]{BS}.

\begin{corollary}[Reduction of the prismatic map adjoining all $p$-power roots]\label[corollary]{thm:polynomialreduction}
Let $P$ be perfectoid. Put $k=P\otimes_{\Z_p}\F_p$ with the
$W(P^\flat)$-algebra structure of \cref{thm:polynomialderham}.
Tensoring the map
\[
 \Delta_{P\langle x\rangle/W(P^\flat)}
       \longrightarrow W(P\langle x^{1/p^\infty}\rangle^\flat)
\]
over $W(P^\flat)$ with $k$ gives the map of $E_\infty$-$k$-algebras
\[
 k[t]\oplus k[t][-1]
       \longrightarrow k[t^{1/p^\infty}]
\]
given by the augmentation of the split square-zero algebra and
the inclusion of polynomial rings.
\end{corollary}
\begin{proof}
By \cref{thm:polynomialderham}, the source is
$\operatorname{dR}_{k[x]/k}$. Over $\F_p$, the derivative maps
$x^m$ to $mx^{m-1}dx$. The summands with $p\nmid m$ cancel by
isomorphisms, leaving $\F_p[x^p]$ in degree $0$ and
$\F_p[x^p]x^{p-1}dx$ in degree $-1$. Extending this calculation
to $k$, the map of de Rham algebras sending
\[
 t\longmapsto x^p,\qquad \eta\longmapsto x^{p-1}dx
\]
therefore identifies the de Rham algebra with
$k[t]\oplus k[t]\eta$, where $|\eta|=-1$ and
$\eta^2=0$. The substitution $x\mapsto x^p$ sends
$t\mapsto t^p$ and $\eta\mapsto0$.

The ring $P\langle x^{1/p^\infty}\rangle$ is the
completed colimit of these polynomial substitutions.
The prismatic left adjoint preserves this colimit. Taking the
colimit of $t\mapsto t^p$, $\eta\mapsto0$ gives $k[t^{1/p^\infty}]$.
The map from $k[t]\oplus k[t]\eta$ is the augmentation followed
by the inclusion.
By \cref{lem:perfectcoefficients},
$\Delta_{P\langle x^{1/p^\infty}\rangle/W(P^\flat)}
=W(P\langle x^{1/p^\infty}\rangle^\flat)$.

\end{proof}

\begin{lemma}[Tensor-square nilpotence for a split square-zero algebra]\label[lemma]{lem:squarezeronilpotence}
Let $T$ be a connective commutative ring, and let $S$ be a
$T$-algebra whose underlying $T$-module admits a basis containing
the unit of $S$. For the split square-zero $T$-algebra
$\Omega=T\oplus T[-1]$ and the composite $\Omega\to T\to S$, one has
\[
 \Hom_\Omega\!\left(
       \fib(\Omega\to S)^{\otimes_\Omega 2},\Omega\right)
       \in(\Mod_T)_{\geq1}.
\]
Consequently the tensor square of $\fib(\Omega\to S)\to\Omega$ is null.
\end{lemma}
\begin{proof}
Choose a basis $\mathcal B$ containing the unit and put
$F=\fib(\Omega\to S)$. The splitting
$S\cong T\oplus\bigoplus_{\mathcal B\setminus\{1\}}T$ identifies
$F$ with $\bigoplus_{\mathcal B}T[-1]$ as an $\Omega$-module,
where $\Omega$ acts through its augmentation.

The two-sided bar construction for $T\otimes_\Omega T$ splits
by tensor length. Its term of length $n$ is
$(T[-1])^{\otimes_T n}[n]=T$; multiplication between two
augmentation-ideal factors is zero. Thus
\[
 T\otimes_\Omega T\cong\bigoplus_{n\geq0}T
       \qquad\text{in }\Mod_T.
\]
Projection onto $T[-1]$ gives a perfect pairing
$\Omega\otimes_T\Omega\to T[-1]$, and hence an isomorphism
$\Hom_T(\Omega,T)\cong\Omega[1]$ of $\Omega$-modules.
The restriction--coinduction adjunction therefore gives
\[
 \begin{aligned}
 \Hom_\Omega(T[-1]\otimes_\Omega T[-1],\Omega)
 &\cong
 \Hom_T\bigl((T\otimes_\Omega T)[-2],T\bigr)[-1]\\
 &\cong\prod_{n\geq0}T[1].
 \end{aligned}
\]
Taking products over $\mathcal B\times\mathcal B$ proves the
asserted bound and the vanishing of $\pi_0$.
\end{proof}

\begin{theorem}[Prismatic descent along polynomial root extensions]\label[theorem]{thm:prismaticroots}
Let $P$ be perfectoid, let $d$ generate $\ker\theta_P$, and set
\[
 Q=P\langle x_1,\ldots,x_r\rangle,\qquad
 Q_\infty=P\langle x_1^{1/p^\infty},\ldots,x_r^{1/p^\infty}\rangle
 \quad(r<\infty).
\]
The maps
\[
 \Delta_{Q/W(P^\flat)}
       \longrightarrow\Delta_{Q_\infty/W(P^\flat)}
\]
and
\[
 \widehat{\colim_\varphi\Delta_{Q/W(P^\flat)}}_{(p,d)}
       \longrightarrow
 \widehat{\colim_\varphi\Delta_{Q_\infty/W(P^\flat)}}_{(p,d)}
\]
are descendable. For $r=1$, their fiber maps have null second
and fourth tensor powers, respectively.

Let $R$ be a connective $p$-complete derived commutative
$Q$-algebra and put $R'=R\ct_QQ_\infty$. Then
\[
 \Delta_{R/W(P^\flat)}
 \cong\Tot_{[q]\in\Delta}
       \Delta_{(R')^{\ct_R(q+1)}/W(P^\flat)}.
\]
The same formula holds with completed Frobenius perfections
on both sides.
\end{theorem}
\begin{proof}
By \cref{prop:prismaticcolimits}, the several-variable map is a tensor product
of the one-variable maps. It suffices to treat $r=1$.

Let
\[
 F=\fib\bigl(\Delta_{P\langle x\rangle/W(P^\flat)}
       \to W(P\langle x^{1/p^\infty}\rangle^\flat)\bigr).
\]
We prove
\[
 \Hom_{\Delta_{P\langle x\rangle/W(P^\flat)}}\!
 \left(F\otimes_{\Delta_{P\langle x\rangle/W(P^\flat)}}F,
       \Delta_{P\langle x\rangle/W(P^\flat)}\right)
       \in(\Mod_{W(P^\flat)})_{\geq1}.
\]
This mapping object is $(p,d)$-complete. Put
$k=P\otimes_{\Z_p}\F_p$ with the coefficient map of
\cref{thm:polynomialderham}. Formula \eqref{eq:derivedtwistedmodp}
makes $k$ dualizable over $W(P^\flat)$, so tensoring the displayed
mapping object with $k$ gives the mapping object for
\[
 k[t]\oplus k[t][-1]\longrightarrow k[t^{1/p^\infty}]
\]
by \cref{thm:polynomialreduction}. Its target is free over the
connective algebra $k[t]$ on the basis
$t^q$ for $q\in\Z[1/p]\cap[0,1)$. The reduced mapping object is
therefore $1$-connective by \cref{lem:squarezeronilpotence}.

Apply \cref{lem:completeconnectivity} first to the reduction of
the displayed mapping object modulo $p$, with the element
$\varphi^{-1}(d)$, then to the mapping object itself, with $p$.
The ideals $(p,\varphi^{-1}(d))$ and $(p,d)$ define the same
topology. The mapping object therefore belongs to degrees at
least $1$, so the square of the fiber map is null.

For the Frobenius sequence, write $A_n\to B_n$ for its maps
of rings, with coefficients twisted by the $n$th Frobenius. Set
$A_\infty=\colim_n A_n$ and
$I_n=A_\infty\otimes_{A_n}\fib(A_n\to B_n)$.
The fiber at the colimit is $\colim_n I_n$. For $e=2,4$ put
\[
 E_n(e)=\Hom_{A_\infty}(I_n^{\otimes_{A_\infty}e},A_\infty).
\]
The $e$th tensor power of the fiber map defines a class in
$\pi_0\lim_n E_n(e)$, since the diagonal in the product of
$e$ filtered indexing categories is cofinal.
For $e=2$ its restriction to every $\pi_0 E_n(2)$ vanishes
by the preceding calculation. As
$\pi_0\lim_n\tau_{\le0}E_n(2)=\lim_n\pi_0 E_n(2)$,
this class lifts to $\pi_0\lim_n\tau_{\ge1}E_n(2)$.
The tensor pairing of two such lifts factors through
$\lim_n\tau_{\ge2}E_n(4)$. This limit is $1$-connective:
it is the fiber of $1-\mathrm{shift}$ on the product of
the $2$-connective terms. Thus the fourth tensor power is null.
Symmetric monoidal completion preserves its nullhomotopy.
This proves descendability also for the completed Frobenius
perfections. Compare \cite[Lemma 11.22]{BSWitt}.

Finally the pushout property identifies the prismatic
algebras of $(R')^{\ct_R(q+1)}$ with the completed
\v Cech terms of
$\Delta_{R/W(P^\flat)}\to\Delta_{R'/W(P^\flat)}$.
This map is a base change of the polynomial map, so
\eqref{eq:internaldescendablecech} gives the asserted totalization. Inverting Frobenius and completing
also preserve pushouts, so the same argument proves the
perfected formula.
\end{proof}

\begin{lemma}[$(p,d)$-complete faithful flatness of prismatic cohomology for a monic equation]\label[lemma]{lem:deltaequation}
Let $R$ be perfectoid, let $d$ generate $\ker\theta_R$, and let
$f\in R[x]$ be monic of positive degree. The prismatic algebra
\[
 \Delta_{\,\widehat{R[x^{1/p^\infty}]/(f(x))}_{(p)}\,/\,W(R^\flat)}
\]
is discrete and $(p,d)$-completely faithfully flat over $W(R^\flat)$.
Multiplication by $d$ on this algebra is injective. Its reduction
modulo $d$ contains the root of $f$ given by the image of $x$ under
the structure map from $\widehat{R[x^{1/p^\infty}]/(f(x))}_{(p)}$.
\end{lemma}
\begin{proof}
Write $T=\widehat{R[x^{1/p^\infty}]/(f(x))}_{(p)}$.
Choose a monic lift $\widetilde f\in W(R^\flat)[x]$ and set
$P=\widehat{W(R^\flat)[x^{1/p^\infty}]}_{(p,d)}$, with
$\delta(x^{1/p^n})=0$. By \cref{lem:perfectcoefficients}, a map
from $T$ to $D\otimes_{W(R^\flat)}R$ consists of a $\delta$-map $P\to D$
and a nullhomotopy of $\widetilde f$ modulo $d$. The latter datum
is an element $y\in D$ with a specified homotopy $dy\sim\widetilde f$.
Thus the adjunction computes
\[
 \Delta_{T/W(R^\flat)}=\widehat{
 P\{y\}\mathop{\otimes}_{W(R^\flat)\{z\}}W(R^\flat)}_{(p,d)},
 \qquad z\longmapsto dy-\widetilde f,\quad z\longmapsto0.
\]
The underlying derived algebra of this pushout is obtained
by imposing the equations
\[
 r_n=\delta^n(dy_0-\widetilde f)=0\qquad(n\geq0)
\]
in $P[y_0,y_1,\ldots]$.

The identities for $\delta$ give
$r_n=\varphi^n(d)y_n+H_n(x,y_0,\ldots,y_{n-1})$.
Modulo $(p,d)$, the first relation is $-\overline f(x)$, and
each subsequent relation is a degree-$p$ polynomial in the
next variable $y_n$:
\[
 \overline r_0=-\overline f,
 \qquad
 \overline r_{n+1}
   =\overline{\varphi^n(\delta d)}y_n^p+v_ny_n+w_n,
\]
where
\[
 v_n,w_n\in
 \bigl(W(R^\flat)/(p,d)\bigr)
       [x^{1/p^\infty},y_0,\ldots,y_{n-1}].
\]
The coefficient of $y_n^p$ is a unit: $\delta d$ is a unit
modulo $(p,d)$, and $\varphi$ preserves $(p,d)$ modulo $p$.
The term $\delta(H_n)$ is linear in $y_n$ modulo $p$, as follows
by substituting $\varphi(y_{n-1})=y_{n-1}^p+py_n$.

For every discrete ring $k$,
\[
 k[x^{1/p^\infty}]
 =\bigoplus_{q\in\Z[1/p]\cap[0,1)}k[x]x^q.
\]
Taking $k=W(R^\flat)/(p,d)$, the quotient by $\overline f$
is therefore free over $k$ with basis
$x^{q+i}$ for $q\in\Z[1/p]\cap[0,1)$ and $0\leq i<\deg f$.
Dividing each subsequent equation by its invertible leading coefficient
makes it monic of degree $p$ in its new variable.
Every finite initial sequence is regular, and its
quotient is faithfully flat over $W(R^\flat)/(p,d)$. Filtered colimits give
\[
 \Delta_{T/W(R^\flat)}\otimes_{W(R^\flat)} W(R^\flat)/(p,d)
       \quad\text{discrete and faithfully flat over }W(R^\flat)/(p,d).
\]
Apply \cref{lem:adicfaithfulflatness,lem:flatregularity}.
\end{proof}

\subsection{The prismatic proof for monic polynomial root quotients}
\label{sec:monicrootcalculation}
For a discrete ring $D$, a universal perfectoid $D$-algebra is an
initial object among perfectoid rings equipped with a map from $D$.
When it exists, write it as $(\widehat D_p)_{\pfd}$.
For every perfectoid ring $P$, its defining map induces an
isomorphism of discrete spaces
\[
 \Map_{\CAlg}\bigl((\widehat D_p)_{\pfd},P\bigr)
       \xrightarrow{\ \sim\ }\Map_{\CAlg}(D,P).
\]
Maps into $P$ extend uniquely across ordinary $p$-adic completion.
The same notation applies to a connective input because maps to a
discrete ring factor uniquely through its zeroth homotopy group.

\begin{lemma}[Connective reduction of perfected prismatic cohomology gives the universal perfectoid algebra]\label[lemma]{lem:connectiveperfectdelta}
Let $P$ be perfectoid, let $d$ generate $\ker\theta_P$, and let
$A\in\DAlg_P^{\pc}$ be connective. If
\[
 \widehat{\colim_\varphi\Delta_{A/W(P^\flat)}}_{(p,d)}
       \otimes_{W(P^\flat)}P
\]
is connective, it is discrete and perfectoid and is the universal
perfectoid $A$-algebra.
\end{lemma}
\begin{proof}
Frobenius becomes invertible on the colimit and remains invertible
on its completion, since $(p,\varphi(d))=(p,d^p)$.
The quotients of the completed Frobenius colimit by $d^n$ have
finite filtrations with successive terms its reduction modulo $d$.
They are connective, and their transition maps are surjective
on $\pi_0$. Completeness therefore makes
$\widehat{\colim_\varphi\Delta_{A/W(P^\flat)}}_{(p,d)}$ connective.
Its reduction modulo $p$ is a connective derived commutative
$\F_p$-algebra with invertible Frobenius. Frobenius acts by zero
on $\pi_i$ for $i>0$, by \cref{prop:tensor}, so this reduction
has only $\pi_0$, which is perfect. Completeness at $p$ makes
the completed Frobenius colimit discrete and $p$-torsionfree;
\cref{prop:tiltingadjunction} identifies it with the Witt ring
of this perfect ring. The image of $d$ is distinguished, so \cref{lem:witt}
proves that its reduction modulo $d$ is discrete and perfectoid.

For every perfectoid $P$-algebra $T$, tilting, Frobenius perfection, and
\cref{prop:transmutation} give
\[
 \begin{aligned}
 &\Map_{\mathrm{PerfAlg}_P}\!\left(
   \widehat{\colim_\varphi\Delta_{A/W(P^\flat)}}_{(p,d)}
          \otimes_{W(P^\flat)}P,T\right)\\
 &\qquad\cong\Map_{\DAlg_{W(P^\flat)}^\delta}
       (\Delta_{A/W(P^\flat)},W(T^\flat))\\
 &\qquad\cong\Map_{\DAlg_P}(A,T).
 \end{aligned}
\]
\end{proof}

\begin{proposition}[{$p$-complete faithful flatness of the universal perfectoid algebra for a monic quotient of $R[x^{1/p^\infty}]$}]\label[proposition]{lem:deltaperfect}
Let $R$ be perfectoid and let $f\in R[x]$ be monic of positive degree.
The $p$-completion of $R[x^{1/p^\infty}]/(f(x))$ admits a universal
discrete perfectoid algebra, and the map
\[
 R\longrightarrow
   \left(\widehat{R[x^{1/p^\infty}]/(f(x))}_{(p)}\right)_{\pfd}
\]
is $p$-completely faithfully flat.
\end{proposition}
\begin{proof}
For the prismatic calculation put
$T_f=\widehat{R[x^{1/p^\infty}]/(f(x))}_{(p)}$.
Choose a generator $d$ of $\ker\theta_R$ and define
\[
 \Delta^{\mathrm{perf}}_{T_f/W(R^\flat)}=\widehat{\colim
       (\Delta_{T_f/W(R^\flat)}\xrightarrow{\varphi}\Delta_{T_f/W(R^\flat)}
           \xrightarrow{\varphi}\cdots)}_{(p,d)}.
\]
By \cref{lem:deltaequation}, $\Delta_{T_f/W(R^\flat)}$ is $(p,d)$-completely faithfully
flat over $W(R^\flat)$. The $W(R^\flat)$-structure on the $n$th term is twisted by $\varphi_{W(R^\flat)}^n$.
This is an automorphism, and
$(p,\varphi_{W(R^\flat)}^n(d))=(p,d^{p^n})$ has the same adic topology as
$(p,d)$. Each term is therefore $(p,d)$-completely faithfully flat over $W(R^\flat)$.
By \cref{lem:adicfaithfulcolimit}, the completed filtered colimit is
$(p,d)$-completely faithfully flat. Its base change
\[
 \Delta^{\mathrm{perf}}_{T_f/W(R^\flat)}\otimes_{W(R^\flat)}R
\]
is $p$-completely faithfully flat by \cref{lem:adicfaithfulbasechange}
and discrete by \cref{lem:flatdiscrete}.
Lemma~\ref{lem:connectiveperfectdelta} identifies this base change
with the universal perfectoid algebra of $T_f$.
\end{proof}

\section{Andr\'e's extension and universal perfectoid algebras}
\label{sec:universalperfectoidalgebras}
\subsection{Splitting monic polynomials over a faithfully flat perfectoid extension}
\begin{corollary}[Andr\'e's flatness lemma]\label[corollary]{thm:andre}
For every perfectoid ring $R$ there is a perfectoid $R$-algebra $R'$ such
that $R\to R'$ is $p$-completely faithfully flat and
every monic polynomial of positive degree in $R'[x]$ has a root in $R'$.
In particular every element of $R'$ admits compatible $p^n$th roots for all $n\geq0$.
\end{corollary}
\begin{proof}
For each monic polynomial $f\in R[x]$ of positive degree, put
$T_f=\widehat{R[x^{1/p^\infty}]/(f(x))}_{(p)}$ and take the
universal perfectoid algebra $(T_f)_{\pfd}$ of
\cref{lem:deltaperfect}. Form their completed tensor products over
finite sets of polynomials and then their filtered colimit in
$\ModComp{R}$. By \cref{prop:tensor,lem:perfectoidfilteredcolimits,lem:adicfaithfulbasechange,lem:adicfaithfulcolimit}, the result
is a $p$-completely faithfully flat perfectoid $R$-algebra in which
every monic polynomial over $R$ has a root.

Repeat at successor stages; at a limit stage take the $p$-completed
filtered colimit. \Cref{lem:perfectoidfilteredcolimits} and reduction modulo the ordinary
$R/p$ preserve perfectoidness and $p$-complete faithful flatness.
At the first uncountable ordinal $\omega_1$, the colimit is already
$p$-complete: $\omega_1$-filtered colimits commute with the countable
limit computing completion. Every finite set of coefficients occurs
at an earlier stage, and its monic polynomial acquires a root at the
next stage. Successive roots of $x^p-c$ give the last assertion.
\end{proof}

\begin{remark}
A discrete ring is \emph{absolutely integrally closed} if every monic
polynomial of positive degree over it has a root. Successive division
by linear factors shows that every monic polynomial over such a ring
splits.
\end{remark}

\subsection{Universal perfectoid quotients and flatness of their principal kernels}
\begin{proposition}[Existence and base change of universal perfectoid quotients]\label[proposition]{prop:quotients}
For a perfectoid ring $R$ and an ordinary ideal $J\subset R$, put
$\widehat{R/J}_p=\lim_n R/(J+p^nR)$. The universal perfectoid algebra
$(\widehat{R/J}_p)_{\pfd}$ exists, and
$R\to(\widehat{R/J}_p)_{\pfd}$ is surjective.
Its kernel is denoted
\[
 J_{\mathrm{perfd}}(R)=\ker\bigl(R\to(\widehat{R/J}_p)_{\pfd}\bigr).
\]
For every map $R\to R'$ of perfectoid rings,
\[
 (\widehat{R/J}_p)_{\pfd}\ct_R R'\cong(\widehat{R'/JR'}_p)_{\pfd}.
\]
The quotient $(\widehat{R/J}_p)_{\pfd}$ depends only on $\sqrt J$.
\end{proposition}
\begin{proof}
After extending scalars along the map in \cref{thm:andre}, choose $g_0=g$ and $g_{n+1}^p=g_n$ for every $g\in J$. The two maps
\[
 R\langle z_g^{1/p^\infty}\mid g\in J\rangle
       \rightrightarrows R,
 \qquad z_g^{1/p^n}\longmapsto g_n\quad\text{or}\quad0,
\]
have a completed tensor product that is discrete and perfectoid by
\cref{prop:tensor}. Its ordinary degree-zero description is the
$p$-completion of the quotient by all $g_n$. Every map from $R/J$
to a perfectoid ring kills these roots by \cref{lem:perfectoidreduced}.
This proves the universal property and surjectivity over that extension.
The universal property supplies the identifications on its completed
\v Cech diagram. Corollary~\ref{lem:perfectoiddescent} descends
the algebra, and \cref{lem:surjectivitydescent} detects surjectivity.
Base change is immediate. Since perfectoid rings are reduced,
$(\widehat{R/J}_p)_{\pfd}$ depends only on $\sqrt J$.
\end{proof}

\begin{lemma}[Generation of a perfectoid ideal from generators of the original ideal]\label[lemma]{lem:perfectoididealgenerators}
Let $R$ be perfectoid, let $J\subset R$ be an ideal, and let
$\mathcal G$ be a set of generators of $J$. Then
\[
 J_{\mathrm{perfd}}(R)=\overline{\sum_{g\in\mathcal G}(g)_{\pfd}(R)}^{\,p}.
\]
For a discrete $R$-module $M$ killed elementwise by powers of $p$,
$J_{\mathrm{perfd}}(R)M=0$ if and only if $(g)_{\pfd}(R)M=0$ for every
$g\in\mathcal G$.
\end{lemma}
\begin{proof}
The perfectoid quotient killing all $g\in\mathcal G$ is the
completed tensor product of their quotients, taken as a filtered
colimit over finite subsets. Its ordinary kernel is the indicated
closed sum. For an element of a module killed by $p^n$,
the action of a $p$-adic closure is tested modulo $p^n$.
\end{proof}

\begin{lemma}[Flatness of $\ker(R\to(\widehat{R/c}_p)_{\pfd})$]\label[lemma]{lem:principalideal}
Let $R$ be perfectoid and $c\in R$. The ideal
$(c)_{\pfd}(R)=\ker(R\to(\widehat{R/c}_p)_{\pfd})$
is a discrete, $p$-completely flat object of $\ModComp{R}$.
If $c_0=c$ and $c_{n+1}^p=c_n$ in $R$, then
\begin{align*}
 (c)_{\pfd}(R)&=\widehat{(c_n\mid n\geq0)}_{(p)},\\
 (c_n\mid n\geq0)&=
 \colim\left(R\xrightarrow{c_1^{p-1}}R
                \xrightarrow{c_2^{p-1}}R\longrightarrow\cdots\right).
\end{align*}
The $n$th copy maps to $R$ by multiplication by $c_n$.
\end{lemma}
\begin{proof}
Suppose first that $c_0=c$ and $c_{n+1}^p=c_n$ in $R$. Put
$A=R[x^{1/p^\infty}]$ and $x_n=x^{1/p^n}$. The kernel of the
augmentation $A\to R$, $x_n\mapsto0$, is the union of the ideals
$x_nA$. Each $x_n$ is a nonzerodivisor in $A$. Consequently this
kernel is the colimit of copies of $A$ with transitions given by
multiplication by $x_{n+1}^{p-1}$.

Tensor the fiber sequence $(x_n\mid n\ge0)\to A\to R$ over $A$
with $R$ via $x_n\mapsto c_n$ and take $p$-completions. Its last
term is the completed tensor product of the two copies of $R$ over
$R\langle x^{1/p^\infty}\rangle$. The proof of \cref{prop:quotients}
identifies this tensor product with the discrete perfectoid quotient
$(\widehat{R/c}_p)_{\pfd}$. The first term is therefore $(c)_{\pfd}(R)$,
and the fiber sequence identifies it with the $p$-completion of
the displayed colimit of copies of $R$.

The map from that colimit to $R$ has image $(c_n\mid n\ge0)$.
If $a c_n=0$, then $(a c_{n+1})^p=0$, so $a c_{n+1}=0$ by
\cref{lem:perfectoidreduced}. Thus $a c_{n+1}^{p-1}=0$, proving
injectivity. The completion of the colimit is $p$-completely flat
by \cref{lem:adicflatcolimit}.
For general $c$, choose a $p$-completely faithfully flat map
$R\to R'$ as in \cref{thm:andre}. By \cref{prop:quotients},
$(c)_{\pfd}(R)\ct_R R'\cong(c)_{\pfd}(R')$. Descend
$p$-complete flatness by \cref{lem:flatnessdescent}.
\end{proof}

\subsection{Universal perfectoid algebras of integral algebras}
\begin{lemma}[The universal perfectoid algebra of a monic algebra with a linear factor]\label[lemma]{lem:monicfactorization}
Let $R$ be perfectoid, let $b\in R$, and let $q\in R[x]$ be monic.
Suppose $R[x]/q$ admits a universal perfectoid algebra.
Then $R[x]/((x-b)q)$ admits a universal perfectoid algebra, and
\begin{equation}\label{eq:factor}
 (R[x]/((x-b)q))_{\pfd}\cong
 (R[x]/q)_{\pfd}\times_{(\widehat{R/q(b)}_p)_{\pfd}}R.
\end{equation}
\end{lemma}
\begin{proof}
Put $A=R[x]/((x-b)q)$, $s=x-b$ and $t=q(x)$. For a perfectoid
$A$-algebra $T$, write $T_s=(\widehat{T/sT}_p)_{\pfd}$ and
$I_s=\fib(T\to T_s)$, and use the same notation for $t$.
We first show that $I_s\ct_T I_t=0$. This can be checked after
the $p$-completely faithfully flat map $T\to T'$ of
\cref{thm:andre}, by \cref{prop:quotients,lem:completecechdescent}.
Choose compatible $p^n$th roots $s_n,t_n$ of $s,t$ in $T'$.
By \cref{lem:principalideal}, $(I_s\ct_T I_t)\ct_T T'$ is the
$p$-completion of the colimit of copies of $T'$ with transition maps
given by multiplication by $(s_{n+1}t_{n+1})^{p-1}$, using the
cofinal diagonal in $\mathbf N^2$. These maps vanish because
$(s_nt_n)^{p^n}=st=0$ and $T'$ is reduced.

The total fiber of the square from $T$ to $T_s,T_t$ and
$T_s\ct_T T_t$ is $I_s\ct_T I_t$, so the square is cartesian.
Take its limit over the perfectoid $A$-algebras $T$. The functor
$T\mapsto T_s$ is left adjoint to the inclusion of perfectoid
$A/s$-algebras and hence is initial for limits. The same holds
for $t$ and for the simultaneous quotient $T_s\ct_T T_t$.
The resulting limit of the perfectoid $A$-algebras is the
pullback in \eqref{eq:factor}: the three quotient algebras of $A$ are
$A/(s)\cong R$, $A/(t)\cong R[x]/q$, and
$A/(s,t)\cong R/q(b)$, each of which has an initial perfectoid algebra.
The map $R\to(\widehat{R/q(b)}_p)_{\pfd}$ is surjective, so this
pullback is perfectoid by \cref{cor:perfectoidbasepullback}.
It inherits the map from $A$ and is therefore initial among
perfectoid $A$-algebras. Indeed, its limit projections give maps
to every such algebra. The projection to the limit object itself
is the identity by the universal property of the limit.
Naturality then forces every map from that object to a perfectoid
$A$-algebra to be the corresponding projection; all these mapping
spaces are discrete.
\end{proof}

\begin{proposition}[Existence of universal perfectoid algebras for integral algebras]\label[proposition]{prop:integral}
Let $R$ be perfectoid and $S$ a discrete integral $R$-algebra.
There is an initial perfectoid $S$-algebra
$(\widehat S_p)_{\pfd}$. The functor $S\mapsto(\widehat S_p)_{\pfd}$
takes filtered colimits of integral $R$-algebras to $p$-completed
filtered colimits and commutes with base change to perfectoid $R$-algebras.
\end{proposition}
\noindent Bhatt--Scholze \cite[Theorem~10.11]{BS}.

\begin{proof}
Choose $R\to R'$ by \cref{thm:andre}. Over $R'$, every monic
polynomial splits. Induction on its degree using \eqref{eq:factor}
constructs the universal perfectoid algebra of every monic algebra
$R'[x]/f$. A finitely generated integral $R'$-algebra is a quotient
of a tensor product of finitely many such algebras. These tensor
products are discrete since the factors are finite free. Take the
completed tensor product of the universal perfectoid algebras and
then its perfectoid quotient by the relations, using
\cref{prop:tensor,prop:quotients}. Completed filtered colimits of
these perfectoid rings give the universal algebra for every integral
$R'$-algebra by \cref{lem:perfectoidfilteredcolimits}.

If $B$ is the initial perfectoid algebra of an integral
$R'$-algebra $D$, then $B\ct_{R'}P$ is the initial perfectoid
algebra of $D\otimes_{R'}^{\mathrm{ord}}P$ for every perfectoid
$R'$-algebra $P$, by \cref{prop:tensor} and the universal mapping
properties of the two tensor products.
Apply this to $D=S\otimes_R^{\mathrm{ord}}R'$ on the \v Cech nerve of
$R\to R'$. Effective descent of perfectoid algebras
(\cref{lem:perfectoiddescent}) descends $B$ to $R$. The representing
property follows by faithfully flat descent on each perfectoid test.
It gives the asserted compatibility with base change and filtered
colimits over $R$.
\end{proof}

For a
diagram $D\leftarrow E\to F$ of ordinary integral $R$-algebras,
their initial perfectoid algebras satisfy
\begin{equation}\label{eq:integralperfectoidpushout}
 (\widehat{D\otimes_E^{\mathrm{ord}} F}_p)_{\pfd}
 \ \cong\ (\widehat D_p)_{\pfd}
     \ct_{(\widehat E_p)_{\pfd}}(\widehat F_p)_{\pfd}.
\end{equation}
Indeed, maps from either side to a perfectoid $R$-algebra are pairs
of maps from $D$ and $F$ whose restrictions to $E$ agree.

\section{Descendability and abstract excision}\label{sec:abstractexcision}

\subsection{Descendability}

Let $\mathcal D\in\CAlg(\operatorname{Pr}^{L}_{\mathrm{st}})$.
Write
\[
 \Mod(\mathcal D)=\Mod_{\mathcal D}
       (\operatorname{Pr}^{L}_{\mathrm{st}}),\qquad
 2\QC(\mathcal D)=\Mod(\mathcal D).
\]
Thus $2\QC(\mathcal D)$ is the category of presentable stable
$\mathcal D$-linear categories and colimit-preserving
$\mathcal D$-linear functors. For
$B\in\CAlg(\mathcal D)$ and $\mathcal C\in\Mod(\mathcal D)$,
write $\Mod_B(\mathcal C)$ for the category of $B$-module
objects in $\mathcal C$. All the general results in this
section are used without proof.

\begin{definition}[Descendability and absolute limits]
\label[definition]{def:abstractdescendability}
An algebra $B\in\CAlg(\mathcal D)$ is \emph{descendable} if
$\mathbf1$ belongs to the thick tensor ideal generated by $B$.
This ideal is the smallest stable full subcategory of
$\mathcal D$ containing $B$ and closed under retracts and
tensor products with arbitrary objects of $\mathcal D$.
An augmented diagram in $\mathcal D$ is an \emph{absolute
limit diagram for exact functors} if every exact functor
from $\mathcal D$ to an idempotent-complete stable category
carries it to a limit diagram.
\end{definition}

\begin{theorem}[Criteria for descendability]
\label[theorem]{thm:abstractdescendability}
For $B\in\CAlg(\mathcal D)$, put
\[
 v:I=\fib(\mathbf1\longrightarrow B)\longrightarrow\mathbf1,
 \qquad B^{[q]}=B^{\otimes(q+1)}\quad(q\geq0).
\]
The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $B$ is descendable.
\item For some integer $n\geq1$, the morphism
$v^{\otimes n}:I^{\otimes n}\to\mathbf1$ is null.
\item The canonical coaugmentation
\[
 \mathbf1\longrightarrow
 \{\operatorname{Tot}_{\leq n}(B^{[\bullet]})\}_{n\geq0}
\]
is an isomorphism of pro-objects, where the source is
the constant pro-object.
\item The augmented \v Cech diagram
$\mathbf1\to B^{[\bullet]}$ is an absolute limit diagram
for exact functors.
\end{enumerate}
These criteria are preserved by colimit-preserving symmetric
monoidal functors. Descendable algebra maps compose; if a
composite $A\to B\to C$ in $\CAlg(\mathcal D)$ is
descendable, then $A\to B$ is descendable. Here a map
out of $A$ is tested in $\Mod_A(\mathcal D)$.
See \cite[\S3, especially Proposition~3.20]{Mathew}.
\end{theorem}

\begin{proposition}[Tensor exponents and completion]
\label[proposition]{prop:abstracttensorpowers}
With $v$ as above, suppose that $M'\to M\to M''$ is a
fiber sequence in a stable $\mathcal D$-linear category,
and let $a,b\geq0$ be integers.
If $v^{\otimes a}\otimes M'$ and
$v^{\otimes b}\otimes M''$ are null, then
$v^{\otimes(a+b)}\otimes M$ is null.

Let $A\to B$ be a map of $K$-complete commutative rings,
where $K\subset\pi_0 A$ is a finitely generated ideal
and $B$ is complete for its extension. For
$I=\fib(A\to B)\in\Mod_A$, completion induces
\[
 \Hom_{\ModAdic{A}{K}}
      (\widehat{I^{\otimes_A n}}_K,A)
 \cong\Hom_A(I^{\otimes_A n},A).
\]
Consequently ordinary and completed tensor powers of the
fiber map have the same nullity criterion.
\end{proposition}

\begin{theorem}[Descent for modules and categories of modules]
\label[theorem]{thm:abstractcategoricaldescent}
Suppose that $B\in\CAlg(\mathcal D)$ is descendable, and
put $B^{[q]}=B^{\otimes(q+1)}$.
For every $\mathcal C\in\Mod(\mathcal D)$, extension of
scalars gives an isomorphism
\begin{equation}\label{eq:internaldescendablecech}
 \mathcal C\xrightarrow{\ \sim\ }
 \lim_{[q]\in\Delta}\Mod_{B^{[q]}}(\mathcal C).
\end{equation}
Extension of scalars also gives descent for categories
of linear categories:
\begin{equation}\label{eq:abstract2qccech}
 2\QC(\mathcal D)\xrightarrow{\ \sim\ }
 \lim_{[q]\in\Delta}
       2\QC\bigl(\Mod_{B^{[q]}}(\mathcal D)\bigr).
\end{equation}
The transition functors in both limits are extension
of scalars.

The corresponding colimit with restriction of scalars is
\begin{equation}\label{eq:abstractrestrictioncolimit}
 \operatorname*{colim}_{[q]\in\Delta^{\mathrm{op}}}
       \Mod_{B^{[q]}}(\mathcal D)
 \xrightarrow{\ \sim\ }\mathcal D
 \qquad\text{in }\Mod(\mathcal D).
\end{equation}
Here every transition functor and every map to
$\mathcal D$ forgets the corresponding algebra action.
For an arbitrary $B$, the colimit identity
\eqref{eq:abstractrestrictioncolimit} is equivalent to
\eqref{eq:internaldescendablecech} for every
$\mathcal C\in\Mod(\mathcal D)$.

For $\mathcal E\in\CAlg(\Mod(\mathcal D))$, let
$X_{\mathcal E}$ denote its object
in
\[
 \CAlg\bigl(\Mod(\mathcal D)\bigr)^{\mathrm{op}}.
\]
There is also the affine \v Cech colimit
\begin{equation}\label{eq:abstractaffinecechcolimit}
 \operatorname*{colim}_{[q]\in\Delta^{\mathrm{op}}}
 X_{\Mod_{B^{[q]}}(\mathcal D)}
 \xrightarrow{\ \sim\ }X_{\mathcal D}.
\end{equation}
This last colimit is preserved by every base change
in the displayed category of coefficient affines.
These are the relative forms of the categorical descent
statements in \cite[\S3.7]{Mathew}.
\end{theorem}

\begin{remark}\label[remark]{cor:abstractdescendabilitymodules}
When $\mathcal D=\Mod_R$ for $R\in\CAlg(\mathrm{Sp})$, each of
the following conversely implies descendability: descent
\eqref{eq:internaldescendablecech} for every presentable stable
$R$-linear category, descent \eqref{eq:abstract2qccech} for
categories of modules, the restriction colimit
\eqref{eq:abstractrestrictioncolimit}, or the universally preserved
affine colimit \eqref{eq:abstractaffinecechcolimit}.
Thus in this case these conditions and the absolute limit and
tensor-ideal criteria are equivalent
\cite[Corollary~3.42 and Propositions~3.43, 3.45]{Mathew}.
\end{remark}

\subsection{Finite excision}

\begin{theorem}[Abstract Zariski excision]\label[theorem]{thm:abstractzariski}
Let $\mathcal D\in\CAlg(\operatorname{Pr}^L_{\mathrm{st}})$
and let $A,B\in\CAlg(\mathcal D)$ be idempotent.
The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The functor $(A\times B)\otimes-:\mathcal D\to\mathcal D$
is conservative.
\item The tensor unit $\mathbf1$ belongs to the thick tensor ideal
of $\mathcal D$ generated by $A\times B$.
\item The canonical square
\begin{equation}\label{eq:abstractunitsquare}
 \begin{tikzcd}[column sep=large,row sep=large]
 \mathbf1\arrow[r]\arrow[d]&A\arrow[d]\\
 B\arrow[r]&A\otimes B
 \end{tikzcd}
\end{equation}
is cartesian in $\CAlg(\mathcal D)$.
\item Extension of scalars gives $2\QC$ descent, that is, an isomorphism of categories
\begin{equation}\label{eq:abstractlincat}
 \Mod(\mathcal D)\ \xrightarrow{\ \sim\ }\
 \Mod(\Mod_A(\mathcal D))
 \mathop{\times}_{\Mod(\Mod_{A\otimes B}(\mathcal D))}
 \Mod(\Mod_B(\mathcal D)).
\end{equation}
\item For every $\mathcal C\in\Mod(\mathcal D)$, extension of
scalars induces an isomorphism in $\operatorname{Pr}^L_{\mathrm{st}}$
\begin{equation}\label{eq:abstractcoefficients}
 \mathcal C\ \xrightarrow{\ \sim\ }\
 \Mod_A(\mathcal C)\times_{\Mod_{A\otimes B}(\mathcal C)}
 \Mod_B(\mathcal C).
\end{equation}
\item In
$\CAlg(\Mod(\mathcal D))^{\mathrm{op}}$, the canonical map
\[
 X_{\Mod_A(\mathcal D)}
 \amalg_{X_{\Mod_{A\otimes B}(\mathcal D)}}
 X_{\Mod_B(\mathcal D)}
 \longrightarrow X_{\mathcal D}
\]
is an isomorphism. This colimit identity remains true after
every base change in that category.
\end{enumerate}
In condition \textup{(iii)}, the underlying square is an absolute
limit diagram for exact functors. All six conditions remain
true after any colimit-preserving symmetric monoidal change
of coefficient category.
\end{theorem}

\begin{theorem}[Abstract Nisnevich excision]\label[theorem]{thm:abstractnisnevich}
Let $\mathcal D\in\CAlg(\operatorname{Pr}^L_{\mathrm{st}})$
and let $A,B\in\CAlg(\mathcal D)$.
Assume that $A$ is idempotent. Write $\mu:B\otimes B\to B$ for
multiplication, and suppose the map
\[
 \fib(\mathbf1\to A)\otimes(B\otimes B)
 \xrightarrow{\ \mathrm{id}\otimes\mu\ }
 \fib(\mathbf1\to A)\otimes B
\]
is an isomorphism.
Then conditions \textup{(i)--(vi)} of \cref{thm:abstractzariski}
are equivalent. For idempotent $A$, the cartesian square
\eqref{eq:abstractunitsquare} already implies \eqref{eq:abstractcoefficients}
for every $B\in\CAlg(\mathcal D)$ and every $\mathcal C\in\Mod(\mathcal D)$.
\end{theorem}
\begin{corollary}[Finite families of idempotent algebras]
\label[corollary]{cor:abstractfiniteidempotents}
Let $n\geq1$ and let $A_1,\ldots,A_n$ be idempotent commutative
algebras in $\mathcal D$. Then
conservativity of $(\prod_i A_i)\otimes-$ is equivalent to membership
of $\mathbf1$ in the thick tensor ideal generated by $\prod_i A_i$.
Under these conditions the finite-family form of
\cref{thm:abstractzariski} gives, for every
$\mathcal C\in\Mod(\mathcal D)$,
\[
 \mathbf1\ \cong\
 \ilim_{\varnothing\ne L\subseteq\{1,\ldots,n\}}\ \bigotimes_{i\in L}A_i,
 \qquad
 \mathcal C\ \cong\
 \ilim_{\varnothing\ne L\subseteq\{1,\ldots,n\}}
       \Mod_{\bigotimes_{i\in L}A_i}(\mathcal C).
\]

The first limit is absolute for exact functors. The analogous
limit of $2\QC$ categories and the corresponding affine
colimit hold, universally after change of coefficient category.
\end{corollary}

\paragraph{The quotient by modules over an idempotent algebra.}
Let $\mathcal C\in\Mod(\mathcal D)$. For an idempotent
$A\in\CAlg(\mathcal D)$ put $I=\fib(\mathbf1\to A)$.
For $M\in\mathcal C$, the fiber sequence
$I\otimes M\to M\to A\otimes M$ identifies $\ker(A\otimes-)$
with the full subcategory on which $I\otimes M\to M$ is an
isomorphism. Tensoring with $I$ realizes the quotient
$\mathcal C/\Mod_A(\mathcal C)$ as this kernel. For
$\mathcal C=\mathcal D$, its tensor product is inherited from
$\mathcal D$ and its tensor unit is $I$.
For any $B\in\CAlg(\mathcal D)$, extension of scalars induces
\begin{equation}\label{eq:almostunitcriterion}
 \ker(\mathcal D\to\Mod_A(\mathcal D))
 \longrightarrow
 \ker(\Mod_B(\mathcal D)\to\Mod_{A\otimes B}(\mathcal D)).
\end{equation}
This functor is an isomorphism precisely when
$I\to B\otimes I$ is an isomorphism, or equivalently when
\eqref{eq:abstractunitsquare} is cartesian.
\section{Arc topology}\label{sec:arctopology}\label{sec:perfectoidarcexcision}
\subsection{Arc covers}

\begin{definition}[Arc covers]\label[definition]{def:arctopology}
A map $A\to B$ of ordinary commutative rings is an \emph{arc-cover}
if every map $A\to V$ to a valuation ring of rank at most one fits
in a commutative square
\[
 \begin{tikzcd}
 A\arrow[r]\arrow[d]&B\arrow[d]\\
 V\arrow[r]&W,
 \end{tikzcd}
\]
where $V\to W$ is a faithfully flat extension of valuation rings
of rank at most one. Fields are included. The arc topology on
ordinary affine schemes is generated by these maps; a finite
family is covering when its disjoint union is covering.
A \emph{$v$-cover} satisfies the same condition without the rank
bound. For connective commutative rings the condition is imposed
on $\pi_0A\to\pi_0B$.
\end{definition}

For ordinary affine schemes, arc covers are precisely universal
spectral submersions \cite[Proposition~2.19]{BMArc}. The following
idempotent formulation is a consequence.

\begin{proposition}[Universal descent of idempotents]
\label[proposition]{thm:arc-universal-descent}
A map $A\to B$ of ordinary rings is an arc-cover if and only if,
for every ordinary $A$-algebra $C$, the map
\begin{equation}\label{eq:arc-idempotent-definition}
 \operatorname{Idem}(C)\longrightarrow
 \operatorname{Eq}_{\Spaces}\!\left(
 \operatorname{Idem}(C\otimes_A^{\mathrm{ord}}B)
 \rightrightarrows
 \operatorname{Idem}(C\otimes_A^{\mathrm{ord}}B
                          \otimes_A^{\mathrm{ord}}B)\right)
\end{equation}
is an isomorphism. Here
$\operatorname{Idem}(C)=\{e\in C:e^2=e\}$ is a discrete space.
Equivalently, for every ordinary $A$-algebra $C$, the map on
prime spectra induced by $C\to C\otimes_A^{\mathrm{ord}}B$ is a
spectral submersion: it is surjective, and a subset of its target
is open whenever its inverse image is quasi-compact open.
\end{proposition}
\begin{proof}
Idempotents correspond to open-and-closed subsets. A compatible
idempotent on a cover specifies such a subset saturated over the
target. A spectral submersion descends it and its complement,
proving the equalizer condition. Conversely the universal
equalizer condition forces surjectivity, by base change to
residue fields. Over a rank-one valuation ring, failure of the
valuation lifting condition means that no specialization in the
source lifts the generic-to-closed specialization. The generic
fiber is then a quasi-compact open stable under specialization,
hence open and closed. Its nonconstant idempotent is saturated
but cannot descend to the connected valuation spectrum. This
contradiction proves the lifting condition; the field case is
surjectivity.
\end{proof}

\begin{corollary}[Integral surjections are arc covers]
\label[corollary]{lem:idempotentintegralcovers}
For an integral map $A\to B$, the map is an arc-cover if and only
if every prime ideal of $A$ is the contraction of a prime ideal
of $B$. In particular, if
$I_1\cdots I_n\subset\sqrt0$, then $A\to\prod_i A/I_i$ is an
arc-cover.
\end{corollary}
\begin{proof}
Every base change of an integral surjection on spectra is a closed
surjection, hence a spectral submersion. Conversely, residue-field
tests detect surjectivity. For the last assertion, every prime
contains at least one $I_i$.
\end{proof}

For a discrete $\F_p$-algebra $D$, write
$D^{\mathrm{perf}}=\colim(D\xrightarrow{x\mapsto x^p}D\to\cdots)$.
By \cref{prop:tensor}, tensor products of perfect discrete
$\F_p$-algebras over a perfect ring are discrete and perfect.
For maps of perfect rings, the valuation rings in the definition
of a cover may also be taken perfect: adjoining their unique
$p$-power roots preserves their ranks and faithfully flat extensions.

We will use one elementary identity for valuation rings. If $V$ is
a valuation ring and $\mathfrak r\subset V$ is prime, then
$\mathfrak rV_{\mathfrak r}=\mathfrak r$ inside its fraction field.
Indeed, for $x\in\mathfrak r$ and $s\notin\mathfrak r$, the
valuation property gives $x/s\in V$, and primality gives
$x/s\in\mathfrak r$. Consequently
\begin{equation}\label{eq:valuationexcisionordinary}
 V\cong V_{\mathfrak r}\times_{\kappa(\mathfrak r)}V/\mathfrak r.
\end{equation}

\subsection{Perfect rings and elementary descent}

\begin{theorem}[The perfected plane is the affinization of the perfected blowup]\label[theorem]{thm:perfectedplaneaffinization}
Let $k=\F_p$. The morphism
\[
 \pi:(\operatorname{Bl}_0\mathbb A^2_k)^{\mathrm{perf}}
           \longrightarrow(\mathbb A^2_k)^{\mathrm{perf}}
\]
is the affinization morphism. Its fiber over the origin is
$(\mathbf P^1_k)^{\mathrm{perf}}$. In the chart coordinates $y=xt$
and $x=ys$, the isomorphism
$\mathcal O_{(\mathbb A^2_k)^{\mathrm{perf}}}\xrightarrow{\sim}
\pi_*\mathcal O_{(\operatorname{Bl}_0\mathbb A^2_k)^{\mathrm{perf}}}$
is expressed on global sections by the pullback square of $E_\infty$-rings
\begin{equation}\label{eq:planerings}
 \begin{tikzcd}[column sep=huge,row sep=large]
 k[x,y]^{\mathrm{perf}}\arrow[r,"y\mapsto xt"]\arrow[d,"x\mapsto ys"']&
 k[x,t]^{\mathrm{perf}}\arrow[d,"\text{invert }t"]\\
 k[y,s]^{\mathrm{perf}}\arrow[r,"{y\mapsto xt,\ s\mapsto t^{-1}}"']&
 k[x,t^{\pm1}]^{\mathrm{perf}} .
 \end{tikzcd}
\end{equation}
\end{theorem}
\begin{proof}
The Rees algebra $k[x,y][xz,yz]\subset k[x,y,z]$ has presentation
$k[x,y,u,v]/(xv-yu)$ by $u\mapsto xz$ and $v\mapsto yz$.
Thus the blowup is the incidence scheme $xv=yu$ in
$\mathbb A^2_k\times\mathbf P^1_k$. Setting $x=y=0$ gives
$\mathbf P^1_k$, and perfection commutes with this fiber product.
The opens $u\ne0$ and $v\ne0$ of the perfected blowup give the square
\begin{equation}\label{eq:planegeometry}
 \begin{tikzcd}[column sep=small,row sep=large]
 \Spf(k[x,t^{\pm1}]^{\mathrm{perf}})\arrow[r,hook]\arrow[d,hook]&
 \Spf(k[x,t]^{\mathrm{perf}})\arrow[d,hook,"u\ne0"]&\\
 \Spf(k[y,s]^{\mathrm{perf}})\arrow[r,hook,"v\ne0"']&
 (\operatorname{Bl}_0\mathbb A^2_k)^{\mathrm{perf}}\arrow[r,"\pi"]&
 (\mathbb A^2_k)^{\mathrm{perf}} .
 \end{tikzcd}
\end{equation}
Here $t=v/u$ and $s=u/v$. By Zariski descent, the global sections
of the perfected blowup form the pullback of the two chart rings
over $k[x,t^{\pm1}]^{\mathrm{perf}}$. Since the target of $\pi$
is affine, it suffices to identify the map from $k[x,y]^{\mathrm{perf}}$
to this pullback.

The overlap has basis $x^rt^q$ for $r\in\Z[1/p]_{\geq0}$
and $q\in\Z[1/p]$. The first chart contains the basis monomials
with $q\geq0$, and the second those with $q\leq r$.
The difference of the two restriction maps is therefore surjective.
Its kernel has basis the common monomials
$x^rt^q=x^{r-q}y^q$ for $0\leq q\leq r$. These are precisely
the images of the monomial basis of $k[x,y]^{\mathrm{perf}}$
under pullback along $\pi$.
\end{proof}

\begin{corollary}[Pullback of the chart rings over a perfect ring]\label[corollary]{lem:divisibilitydescent}
Let $D$ be a perfect $\F_p$-algebra and $a,b\in D$. The square
\begin{equation}\label{eq:divisibilitycover}
 \begin{tikzcd}[column sep=large,row sep=large]
 D\arrow[r]\arrow[d]&
 (D[t]/(at-b))^{\mathrm{perf}}\arrow[d]\\
 (D[s]/(bs-a))^{\mathrm{perf}}\arrow[r,"s\mapsto t^{-1}"']&
 (D[t^{\pm1}]/(at-b))^{\mathrm{perf}}
 \end{tikzcd}
\end{equation}
is cartesian in $E_\infty$-rings. The product of the two chart
algebras is descendable over $D$.
\end{corollary}
\begin{proof}
Tensor \eqref{eq:planerings} along $\F_p[x,y]^{\mathrm{perf}}\to D$,
$x\mapsto a$, $y\mapsto b$. Tensoring preserves the pullback of modules,
and \cref{prop:tensor} identifies the resulting rings with those
in \eqref{eq:divisibilitycover}. The two chart rings and the ring of
their intersection are modules over the product of the chart rings.
Their pullback $D$ therefore belongs to the thick tensor ideal generated
by that product.
\end{proof}

\begin{lemma}[Reduction to perfect valuation rings of rank at most one]\label[lemma]{lem:affinevaluationtest}
Let $A$ be a perfect $\F_p$-algebra and let $\mathcal P$ be a
property of perfect $A$-algebras preserved under extension of
scalars. Assume that $\mathcal P$ holds for the zero ring and
satisfies the following conditions.
\begin{enumerate}[label=(\roman*)]
\item If $\mathcal P$ holds for a filtered colimit, it holds at some stage.
\item For $a,b\in D$, it suffices to check $\mathcal P(D)$ on
the two rings $(D[t]/(at-b))^{\mathrm{perf}}$ and
$(D[s]/(bs-a))^{\mathrm{perf}}$.
\item For a perfect valuation $A$-algebra $V$ and a prime
$\mathfrak r\subset V$, it suffices to check $\mathcal P(V)$ on
$V_{\mathfrak r}$ and $V/\mathfrak r$.
\end{enumerate}
If $\mathcal P$ holds for all perfect valuation $A$-algebras of
rank at most one, it holds for every perfect $A$-algebra.
\end{lemma}
\begin{proof}
Suppose $\mathcal P(D)$ fails. By (ii), for each $a,b\in D$ we
can make $a$ divide $b$ or $b$ divide $a$ while preserving this
failure. Well-order the pairs, perform the extensions successively,
and use (i) at limit ordinals. Repeat for the new rings and take
the colimit after countably many rounds. In the resulting nonzero
perfect ring $V$, principal ideals are comparable. If $ab=0$ and
$a=bc$, then $a^2=0$, hence $a=0$. Interchanging $a,b$ proves
that $V$ is a domain, hence a valuation ring.

Well-order the primes of $V$. Start with $[0,\mathfrak m_V]$.
Retain an interval $[\mathfrak p,\mathfrak q]$ on which
$\mathcal P((V/\mathfrak p)_{\mathfrak q/\mathfrak p})$ fails.
When an interior prime $\mathfrak r$ is considered, (iii) permits
us to retain one of $[\mathfrak p,\mathfrak r]$ and
$[\mathfrak r,\mathfrak q]$. At a limit ordinal the corresponding
ring is the filtered colimit, with endpoints
$\bigcup_\alpha\mathfrak p_\alpha$ and
$\bigcap_\alpha\mathfrak q_\alpha$. By (i) the failure persists.
The final interval has no interior prime, which gives a
counterexample of rank at most one.
\end{proof}

For family~\textup{(ii)} of \cref{lem:affinevaluationtest}, the
product of the chart rings is descendable by \cref{lem:divisibilitydescent}.
For family~\textup{(iii)}, \eqref{eq:valuationexcisionordinary}
gives the ordinary pullback
\begin{equation}\label{eq:valuationcut}
 \begin{tikzcd}[column sep=large,row sep=large]
 V\arrow[r]\arrow[d]&V_{\mathfrak r}\arrow[d]\\
 V/\mathfrak r\arrow[r]&\kappa(\mathfrak r).
 \end{tikzcd}
\end{equation}
The map $V_{\mathfrak r}\to\kappa(\mathfrak r)$ is surjective,
so this is also a pullback of $E_\infty$-rings. Its other three
terms are modules over $V_{\mathfrak r}\times V/\mathfrak r$;
hence $V$ belongs to the thick tensor ideal generated by this
product, which proves its descendability.

\begin{lemma}[Testing a map of functors on valuation rings]\label[lemma]{lem:valuationfunctors}
Let $F,G$ be functors from perfect $A$-algebras to $\Spaces$, where
$A$ is a perfect $\F_p$-algebra. Suppose $F$ and $G$ preserve filtered colimits,
send the zero ring to a point, and satisfy \v Cech descent for the two
families in \cref{lem:affinevaluationtest}(ii),(iii).
Let $F\to G$ have $n$-truncated fibers for a fixed $n$.
If $F(V)\to G(V)$ is an isomorphism for every perfect valuation
$A$-algebra $V$ of rank at most one, then $F\to G$ is an isomorphism.
\end{lemma}
\begin{proof}
First suppose the fibers are empty or contractible. For a perfect
$A$-algebra $D$ and $y\in G(D)$, apply \cref{lem:affinevaluationtest}
over $D$ to the existence of a lift of $y$. The fibers preserve
filtered colimits. A lift on each member of a covering family gives a
lift on every member of its \v Cech nerve. The corresponding fibers
are contractible, so their limit is contractible by descent.
The valuation hypothesis now gives a lift over $D$.
For $n\geq0$, apply induction to the diagonal
$F\to F\times_G F$, whose fibers are $(n-1)$-truncated.
Consequently the fibers of $F\to G$ are empty or contractible,
and the first case applies.
\end{proof}

\begin{proposition}[Arc descent from faithfully flat descent and elementary covers]\label[proposition]{prop:finitaryarcdescent}
Let $U$ be a perfect $\F_p$-algebra and let
$F$ be a sheaf of spaces on perfect affine $U$-schemes for the
faithfully flat topology. Suppose that $F$ preserves filtered colimits
of perfect $U$-algebras, takes values in $\Spaces_{\le n}$ for some
integer $n\ge0$, and satisfies \v Cech descent for the families in
\cref{lem:affinevaluationtest}(ii),(iii) and their base changes.
Then $F$ is an arc-sheaf.
\end{proposition}
\begin{proof}
For an arc-cover $A\to B$ of perfect $U$-algebras, apply
\cref{lem:valuationfunctors} to
\[
 F(D)\longrightarrow
 \ilim_{[q]\in\Delta}F\bigl(D\otimes_A B^{\otimes_A(q+1)}\bigr),
 \qquad D\text{ a perfect }A\text{-algebra}.
\]
Both sides satisfy descent for the elementary families. The right side
preserves filtered colimits because totalizations of $n$-truncated spaces
are determined through cosimplicial degree $n+1$.
For a perfect valuation $A$-algebra $D$ of rank at most one, the arc-cover
provides $B\to W$ over a faithfully flat extension $D\to W$ of perfect
valuation rings. The map $W\to W\otimes_A B$ has a retraction.
The comparison is therefore an isomorphism over $W$ and over every
\v Cech term of $W/D$. Faithfully flat descent proves the comparison
over $D$, and \cref{lem:valuationfunctors} proves it for every $D$.
\end{proof}

The same criterion applies to presheaves of categories whose spaces of
objects and arrows satisfy its hypotheses.

For a connective commutative ring $L$, let $\Perf(L)\subset\Mod_L$
be the full subcategory of dualizable modules.
For integers $r\le s$, write $\Perf^{[r,s]}(L)$ for its full
subcategory consisting of modules $M$ such that
\[
 \pi_i(M\otimes_L N)=0
 \quad\text{for every discrete }L\text{-module }N
 \text{ and every }i\notin[r,s].
\]

\begin{proposition}[Arc descent for perfect modules after base change from a perfect ring]\label[proposition]{prop:perfectringarcperf}
Let $U\to V$ be an arc-cover or a $v$-cover of perfect $\F_p$-algebras. For every
connective commutative $U$-algebra $L$ whose underlying $U$-module
is perfect, extension of scalars induces a symmetric monoidal isomorphism
\[
 \Perf(L)\ \longrightarrow\
 \ilim_{[q]\in\Delta}\Perf\bigl(L\otimes_U V^{\otimes_U(q+1)}\bigr).
\]
\end{proposition}
\begin{proof}
Fix integers $r\le s$. Apply the categorical form of
\cref{prop:finitaryarcdescent} to
\[
 D\longmapsto\Perf^{[r,s]}(L\otimes_U D),
 \qquad D\text{ a perfect }U\text{-algebra}.
\]
The stacks on connective $L$-algebras classifying perfect modules with
Tor-amplitude in $[r,s]$, and arrows between these modules, are geometric
and locally of finite presentation by Antieau--Gepner \cite[Theorems~5.2 and~5.6]{AG}.
Their functors of points therefore preserve filtered colimits.

Choose $d$ such that the $U$-module $L$ has Tor-amplitude in $[0,d]$.
For $M,N\in\Perf^{[r,s]}(L\otimes_U D)$,
\[
 \pi_i\Hom_{L\otimes_U D}(M,N)=0\qquad(i>d+s-r).
\]
Indeed, $M^\vee\otimes_{L\otimes_U D}N$ has Tor-amplitude in
$[r-s,s-r]$, and $\pi_i(L\otimes_U D)=0$ for $i>d$.
Thus the spaces of objects and arrows are $(d+s-r+1)$-truncated.

Let $D\to E$ be a base change, among perfect $U$-algebras, of the map
to the product of either family in \cref{lem:affinevaluationtest}(ii),(iii).
This map is descendable, so \eqref{eq:internaldescendablecech} gives
\[
 \Mod_{L\otimes_U D}\cong
 \ilim_{[q]\in\Delta}\Mod_{L\otimes_U E^{\otimes_D(q+1)}}.
\]
Taking dualizable objects gives descent for perfect modules. Testing
Tor-amplitude over residue fields restricts this isomorphism to
$\Perf^{[r,s]}$, since $\Spf E\to\Spf D$ is surjective.
Faithfully flat descent follows in the same way from
\cref{lem:completecechdescent}. The criterion gives
\begin{equation}\label{eq:perfectarcbasechangeamplitude}
 \Perf^{[r,s]}(L\otimes_U D)
 \ \cong\
 \ilim_{[q]\in\Delta}
 \Perf^{[r,s]}\!\left(
      L\otimes_U D\otimes_U V^{\otimes_U(q+1)}\right).
\end{equation}
Every perfect module in a descent datum has the Tor-amplitude bound of
its degree-zero term. Taking the union over $[r,s]$ proves the assertion.
\end{proof}

A map $A\to B$ of connective $p$-complete rings is a
\emph{$p$-complete arc-cover} if
\[
 \pi_0A\longrightarrow\pi_0B\times(\pi_0A)[1/p]
\]
is an arc-cover in the sense of \cref{def:arctopology}.
Equivalently, every map $A\to V$ to a $p$-complete valuation
ring of rank at most one extends to a commutative square
\[
 \begin{tikzcd}
 A\arrow[r]\arrow[d]&B\arrow[d]\\
 V\arrow[r]&W
 \end{tikzcd}
\]
in which $V\to W$ is a faithfully flat extension of
$p$-complete valuation rings of rank at most one.
Fields are included among the valuation rings.
To prove the equivalence, use \cref{thm:arc-universal-descent}.
A valuation test in which $p$ is a unit lifts through
$(\pi_0A)[1/p]$. In every other test, $p=0$ or completion at
$p$ is a faithfully flat extension of valuation rings of rank
one \cite[Proposition~6.2]{BMArc}. Thus these tests may be
completed before applying the displayed lifting condition.
Conversely, for a $p$-complete valuation test, a lift to the
product must factor through $\pi_0B$, since $p$ remains a
nonunit in a faithfully flat valuation extension; completing
that extension gives the required $p$-complete lift.
The lifting condition is preserved by composition and completed
base change, by the universal property of the
completed tensor product.

\subsection{Perfectoid valuation rings and tilting}

\begin{lemma}[A Frobenius criterion for perfectoidness of $p$-torsionfree rings]\label[lemma]{lem:absolutefrobeniuscriterion}
Let $A$ be a discrete $p$-adically complete, $p$-torsionfree ring.
Suppose $\varpi\in A$ and $u\in A^\times$ satisfy
\[
 \varpi^p=pu,\qquad
 A/(\varpi)\xrightarrow{\ x\mapsto x^p\ }A/p
       \text{ is an isomorphism}.
\]
Then $A$ is perfectoid.
\end{lemma}
\begin{proof}
We prove that $\theta_A$ is surjective with principal kernel.
Frobenius on $A/p$ is surjective, so choose $b\in A^\flat$ with
$\tau=b^\sharp\equiv\varpi\pmod p$. The element $\tau$ is a unit
multiple of $\varpi$. Put $\tau_n=(b^{1/p^n})^\sharp$ for $n\geq0$.
Quotienting the assumed Frobenius isomorphism by the image of
$\tau_{n+1}$ gives
\[
 A/(\tau_{n+1})\xrightarrow[\ x\mapsto x^p\ ]{\sim}
 A/(\tau_n)\qquad(n\geq0).
\]
The map $A^\flat\to A/(\tau)$ is surjective.
For $(x_n)\in\ilim_{x\mapsto x^p}A$ with $x_0\in\tau A$,
these isomorphisms give $x_n\in\tau_nA$ for every $n$.
Since each $\tau_n$ is a nonzerodivisor, the quotients
$x_n/\tau_n$ form a compatible sequence. Thus $x\mapsto x^\sharp$
induces the first isomorphism below; Frobenius on both sides gives
the second:
\[
 A^\flat/(b)\xrightarrow{\ \sim\ }A/(\tau),\qquad
 A^\flat/(b^p)\xrightarrow{\ \sim\ }A/p.
\]
Surjectivity of $A^\flat\to A/p$ and successive $p$-adic lifting
make $\theta_A$ surjective. Choose $w\in W(A^\flat)$ with
$\theta_A(w)=\tau^p/p$. This lift is a unit: its reduction in
$A^\flat=\ilim_F A/p$ has a unit in every coordinate.
Set $\xi=[b^p]-pw\in\ker\theta_A$.

For $x=[c]+px_1\in\ker\theta_A$, one has $c^\sharp\in pA$.
The isomorphism $A^\flat/(b^p)\cong A/p$ gives
$c=b^pd$ for some $d\in A^\flat$.
Then $x-\xi[d]$ is divisible by $p$ in $W(A^\flat)$, and its
quotient belongs to $\ker\theta_A$ because $A$ is $p$-torsionfree.
Iteration gives
\[
 x=\xi\sum_{n\geq0}p^n[d_n],\qquad
 \ker\theta_A=(\xi).
\]
This proves that $A$ is perfectoid.
\end{proof}
\noindent Compare \cite[Lemma 3.10(ii)]{BMS18}.

\begin{corollary}[A Frobenius criterion for complete rank-one valuation rings]\label[corollary]{lem:valuationfrobeniuscriterion}
Let $V$ be a $p$-adically complete rank-one valuation ring of
mixed characteristic. Suppose Frobenius on $V/p$ is surjective
and there is $\varpi\in V$ with $(\varpi^p)=(p)$.
Then $V$ is perfectoid.
\end{corollary}
\begin{proof}
Valuations give $x^p\in pV$ if and only if $x\in\varpi V$.
Thus $V/(\varpi)\xrightarrow{x\mapsto x^p}V/p$ is an
isomorphism. Apply \cref{lem:absolutefrobeniuscriterion}.
\end{proof}

\begin{lemma}[Perfectoid extensions of complete rank-one valuation rings]\label[lemma]{lem:perfectoidvaluationextension}
Every $p$-complete valuation ring of rank at most one
admits a faithfully flat extension to a $p$-complete
perfectoid valuation ring of rank at most one.
\end{lemma}
\begin{proof}
In characteristic $p$, take the perfection. In mixed characteristic,
let $L$ be an algebraic closure of $\operatorname{Frac}(V)$.
A maximal local subring $D\subset L$ dominating $V$ exists by
Zorn's lemma and is a valuation ring. Indeed, for $x\in L^\times$
at least one of $\mathfrak m_DD[x]$, $\mathfrak m_DD[x^{-1}]$
is proper. If both contain $1$, the two polynomial identities give
monic equations for $x^{-1}$ and $x$ with all nonleading coefficients
in $\mathfrak m_D$ (divide by the unit constant $1-c_0$ in each
identity). Then $D[x,x^{-1}]$ is finite over $D$, yet both $x$ and
$x^{-1}$ are nilpotent modulo $\mathfrak m_D$, contradicting
Nakayama's lemma. Localizing the indicated proper extension at a
maximal ideal over $\mathfrak m_D$ and using maximality of $D$ gives
$x\in D$ or $x^{-1}\in D$.
The value group of $D$ embeds into the divisible hull of that of
$V$: two terms of least value in a polynomial relation over
$\operatorname{Frac}(V)$ have equal value. Hence $D$ has rank one.
Completing its fraction field for this valuation yields a complete
rank-one valuation ring $\widehat D_p$ with the same value group;
a Cauchy sequence with nonzero limit has eventually constant value.
The local injection $V\to\widehat D_p$ is faithfully flat
(torsionfree modules over a valuation ring are flat, since its
finitely generated ideals are principal).
Frobenius on $\widehat D_p/p$ is surjective, and $\widehat D_p$
contains a $p$th root of $p$.
Corollary~\ref{lem:valuationfrobeniuscriterion} makes it perfectoid.
\end{proof}

\begin{lemma}[Passing an arc-cover to a universal perfectoid algebra]\label[lemma]{lem:perfectoidizationarccovers}
Let $R$ be perfectoid and let $S$ be a discrete $R$-algebra whose
$p$-completion admits a universal perfectoid algebra
$(\widehat S_p)_{\pfd}$. If $R\to S$ is an arc-cover, then
\[
 R\longrightarrow(\widehat S_p)_{\pfd}
 \quad\text{is a $p$-complete arc-cover}.
\]
In particular, this applies when $S$ is integral over $R$ and
every prime ideal of $R$ is the contraction of a prime ideal of $S$.
\end{lemma}
\begin{proof}
Given a map $R\to V$ to a $p$-complete valuation ring of rank at
most one, the arc-cover gives $S\to W$ over a faithfully flat
valuation extension $V\to W$. Completion does nothing if $p=0$
in $W$. Otherwise $p$ is a nonzero nonunit in a rank-one valuation
ring, and completion gives a local injection of the same rank,
hence a faithfully flat valuation extension. Apply
\cref{lem:perfectoidvaluationextension} to make this extension
perfectoid. The map from $S$ then factors through
$(\widehat S_p)_{\pfd}$ by its universal property. The last
assertion uses \cref{lem:idempotentintegralcovers,prop:integral}.
\end{proof}

\begin{lemma}[Tilting preserves complete rank-one valuation tests]\label[lemma]{lem:valuationuntilting}
Let $P$ be perfectoid, write
$\ker\theta_P=(\xi)$ with $\xi=[a]+pu$ and
$u\in W(P^\flat)^\times$, and let $V$ be an
$a$-adically complete perfect valuation $P^\flat$-algebra
of rank at most one. Then $W(V)/(\xi)$ is a
$p$-complete perfectoid valuation ring of rank at most
one, with tilt $V$. Local injective maps between these
valuation rings correspond under tilting.
\end{lemma}
\begin{proof}
Perfectoidness and the identification of the tilt follow
from \cref{lem:witt}. We check the valuation assertion.
If $a=0$ in $V$, the quotient is $V$.
Otherwise $V$ is a domain and reduction modulo $p$
shows that $W(V)/(\xi)$ is $p$-torsionfree: from
$px=\xi y$ one obtains $a(y\bmod p)=0$, hence
$y=pz$ and $x=\xi z$.

Every nonzero element of $W(V)/(\xi)$ is $p^n$ times
an element nonzero modulo $p$, for some $n\geq0$.
Write $\theta:W(V)\to W(V)/(\xi)$ for the quotient
map and $b^\sharp=\theta([b])$ for $b\in V$.
An element of the latter kind has the form
$b^\sharp+pt$ with $b\in V$ and $v(b)<v(a)$.
Since
\[
 p=-a^\sharp\theta(u)^{-1}
   =b^\sharp\bigl(-(a/b)^\sharp\theta(u)^{-1}\bigr),
\]
and the expression in parentheses is topologically
nilpotent, $b^\sharp+pt$ is $b^\sharp$ times a unit.
Consequently every nonzero element of $W(V)/(\xi)$
is $c^\sharp$ times a unit for some $0\ne c\in V$.
Here $c^\sharp\ne0$: choose $N$ with $a^N/c\in V$
and use $(a^N)^\sharp=(-p\theta(u))^N\ne0$.
Products of nonzero elements are therefore nonzero,
and divisibility is determined by divisibility in $V$.
This proves that the quotient is a rank-one valuation
ring. The same factorization shows that untilting
carries local injections to local injections.

Conversely, the multiplicative inverse-limit formula
shows that the tilt of a perfectoid valuation ring is
a valuation ring and that tilting preserves local
injections: both divisibility and being a unit can be
checked on the zeroth coordinate. These local
injections are precisely the faithfully flat maps
between the valuation rings in the statement.
\end{proof}

\begin{lemma}[Covers by products of valuation rings]\label[lemma]{lem:valuationproductcover}
Every connective $p$-complete ring $H$ admits a $p$-complete
arc-cover by a product of $p$-complete perfectoid valuation rings
of rank at most one.
\end{lemma}
\begin{proof}
To construct a set of factors, fix an algebraic
closure of $\kappa(\mathfrak q)$ for each prime
$\mathfrak q\subset\pi_0H$. Use the $p$-adic completions of all
valuation subrings of these fields that contain the image of $\pi_0H$,
have rank at most one, and contain $p$ in their maximal ideal.
These completions are perfectoid by the proof of
\cref{lem:perfectoidvaluationextension}. Given $H\to V$ with $V$ a
$p$-complete valuation ring of rank at most one, extend its valuation to
an algebraic closure of $\operatorname{Frac}(V)$. For
$\mathfrak q=\ker(\pi_0H\to V)$, restriction to an embedded algebraic
closure of $\kappa(\mathfrak q)$ gives one of the chosen subrings.
After $p$-adic completion, projection onto this factor gives the
required lift over a faithfully flat extension of $V$.
\end{proof}

\begin{lemma}[Tilting a $p$-complete arc-cover and adjoining the open where $a$ is invertible]\label[lemma]{lem:tiltedcover}
Let $P\to Q$ be a $p$-complete arc-cover of perfectoid rings,
let $\xi$ generate $\ker\theta_P$, and put $a=\xi\bmod p$.
The following map is an arc-cover of perfect rings.
\begin{equation}\label{eq:tiltedarcwithopen}
 P^\flat\longrightarrow Q^\flat\times P^\flat[1/a].
\end{equation}
\end{lemma}
\begin{proof}
Consider a map
$P^\flat\to V$ to a perfect valuation ring of rank
at most one. If $a$ is a unit, it factors through
$P^\flat[1/a]$. If $a=0$, or if $a$ is a nonzero
nonunit and we replace $V$ by its faithfully flat
$a$-adic completion, which remains perfect,
\cref{lem:valuationuntilting}
gives a $p$-complete valuation ring $W(V)/(\xi)$
over $P$. The covering hypothesis gives a lift from
$Q$ after a faithfully flat valuation extension.
Lemma~\ref{lem:perfectoidvaluationextension} makes
the extension perfectoid. Tilting it, and using
\cref{lem:valuationuntilting}, gives the required
lift from $Q^\flat$.
\end{proof}

\subsection{\texorpdfstring{$p$}{p}-complete arc descent}

\begin{theorem}[$p$-complete arc descent for perfect modules on perfectoid rings]\label[theorem]{thm:perfectoidarcperf}
Let $P\to Q$ be a $p$-complete arc-cover of perfectoid rings.
Extension of scalars induces a symmetric monoidal isomorphism
\[
 \Perf(P)\ \longrightarrow\
 \ilim_{[q]\in\Delta}\Perf\bigl(Q^{\ct_P(q+1)}\bigr).
\]
\end{theorem}
\begin{proof}
Choose $\xi=[a]+pu$ generating $\ker\theta_P$ and put
$K=P\otimes_{\Z_p}\F_p$. For every perfectoid $P$-algebra $T$,
the Witt presentation gives a natural isomorphism
\begin{equation}\label{eq:perfarcspecialfiber}
 T\otimes_{\Z_p}\F_p
 \ \cong\ T^\flat\otimes_{\F_p[t]}\F_p
 \qquad(t\mapsto a\text{ in }T^\flat,\quad t\mapsto0\text{ in }\F_p).
\end{equation}
Indeed, $T=W(T^\flat)\otimes_{\Z_p[t]}\Z_p$ for $t\mapsto\xi$
and $t\mapsto0$, since $\xi$ is regular. Reducing this pushout
modulo $p$ gives \eqref{eq:perfarcspecialfiber}.
In particular, $K$ is perfect over $P^\flat$, with underlying
module $\cofib(a:P^\flat\to P^\flat)$.

Apply \cref{prop:perfectringarcperf} to the arc-cover
\eqref{eq:tiltedarcwithopen} with coefficient algebra $K$.
Tensoring its \v Cech rings with $K$ kills every factor containing
$P^\flat[1/a]$. On the remaining factor, the derived quotient
by $a$ is unchanged by $a$-adic completion.
By \cref{prop:tensor} this completion in degree $q$ is
$(Q^{\ct_P(q+1)})^\flat$. Thus \eqref{eq:perfarcspecialfiber}
identifies the resulting descent isomorphism with
\begin{equation}\label{eq:perfarcmodp}
 \Perf(K)\ \cong\
 \ilim_{[q]\in\Delta}\Perf\bigl(Q^{\ct_P(q+1)}\otimes_{\Z_p}\F_p\bigr).
\end{equation}

Let $M^\bullet$ be a descent datum of perfect modules and set
$M=\ilim_{\Delta}M^q$ in $\Mod_P$ by restriction of scalars.
Each $M^q$ is $p$-complete, so $M$ is $p$-complete. Tensoring
over $\Z_p$ with the perfect module $\F_p$ commutes with this
limit. Let $N\in\Perf(K)$ correspond to the reduced datum under
\eqref{eq:perfarcmodp}. Taking mapping spectra from the unit to
$N$ in that isomorphism gives
$N\cong\ilim_\Delta(M^q\otimes_{\Z_p}\F_p)
\cong M\otimes_{\Z_p}\F_p$ as $K$-modules.
Lemma~\ref{lem:liftperfectmodp} makes $M$ perfect over $P$.
The maps $M\otimes_P Q^{\ct_P(q+1)}\to M^q$ are isomorphisms
modulo $p$ by \eqref{eq:perfarcmodp}, hence are isomorphisms
between $p$-complete modules. Conversely, for a perfect
$P$-module $N$, its map to the limit of its scalar extensions
is an isomorphism by the same reduction modulo $p$. Thus taking
the limit is inverse to extension of scalars.
\end{proof}

\begin{corollary}[Descent of the structure sheaf on perfectoid rings]\label[corollary]{prop:arcfunctions}
For a $p$-complete arc-cover $P\to Q$ of perfectoid rings,
\[
 P\ \cong\ \ilim_{[q]\in\Delta}Q^{\ct_P(q+1)}
 \qquad\text{in }\CAlg(\mathrm{Sp}^{\wedge}_p).
\]
\end{corollary}
\begin{proof}
Take endomorphism spectra of the tensor units in
\cref{thm:perfectoidarcperf}.
\end{proof}

\begin{proposition}[Arc-covers detected by universal structure-sheaf descent]\label[proposition]{prop:arcuniversalcech}
Let \(R\to S\) be a map of perfectoid rings. For a perfectoid
\(R\)-algebra \(T\), set \(S_T=T\ct_RS\). The following are equivalent:
\begin{enumerate}
\item \(R\to S\) is a \(p\)-complete arc-cover.
\item For every perfectoid \(R\)-algebra \(T\), the canonical map
\[
 HT\longrightarrow\lim_{[n]\in\Delta}
       H\!\left(S_T^{\ct_T(n+1)}\right)
\]
is an isomorphism in \(\mathrm{Sp}^{\wedge}_p\).
\item For every perfectoid \(R\)-algebra \(T\), the canonical map
\[
 T\longrightarrow
 \operatorname{Eq}_{\mathrm{CRing}}\left(S_T\rightrightarrows S_T\ct_TS_T\right)
\]
is an isomorphism of ordinary rings.
\end{enumerate}
Here \(HA\in\mathrm{Sp}^{\wedge}_p\) is the Eilenberg--Mac Lane spectrum of a
perfectoid ring \(A\); its only possibly nonzero homotopy group is
\(\pi_0(HA)=A\). The category \(\mathrm{CRing}\) consists of ordinary
commutative rings. Each completed tensor power is the coproduct of the
indicated copies in perfectoid \(T\)-algebras.
\end{proposition}
\begin{proof}
The structure presheaf with values in spectra satisfies descent for
\(p\)-complete arc-covers by \cref{prop:arcfunctions}.
Apply this to every base change to obtain \(1\Rightarrow2\).
The functor \(\Omega^\infty:\mathrm{Sp}^{\wedge}_p\to\Spaces\) preserves limits.
Since every \v Cech term has a discrete underlying space, it gives
\(2\Rightarrow3\).

The universal ordinary equalizer condition in~3 is preserved by
composition. To verify this for \(A\to B\to C\), an element of
\(C\) whose images agree in \(C\ct_AC\) first descends to \(B\)
by using \(C\ct_BC\). Its two images in \(B\ct_AB\) agree because
\(B\ct_AB\to C\ct_AC\) is a composite of two injective base
changes of \(B\to C\). Now descend to \(A\), and repeat after
any perfectoid base change.

Assume~3. To check the valuation lifting property, start with a map
\(R\to V\) to a \(p\)-complete valuation ring of rank at most one.
Take a faithfully flat extension making \(V\) perfectoid, by
\cref{lem:perfectoidvaluationextension}. Form \(C=V\ct_RS\), and choose the
\(p\)-complete arc-cover
\[
 C\longrightarrow P=\prod_iW_i
\]
by \(p\)-complete perfectoid valuation rings of rank at most one
constructed in \cref{lem:valuationproductcover}. The already proved implication
\(1\Rightarrow3\), and the composition argument, give
\[
 V\cong\operatorname{Eq}_{\mathrm{CRing}}(P\rightrightarrows P\ct_VP).
 \tag{*}
\]

If \(V\) is a field, \((*)\) implies \(P\ne0\), and any factor
provides an injective local map \(V\to W_i\).
Suppose \(V\) has rank one and \(p\ne0\) in \(V\).
An injective nonlocal map \(V\to W_i\) would factor through
\(\operatorname{Frac}(V)\), making \(p\) invertible in the nonzero
\(p\)-complete ring \(W_i\). Hence an injective map is local.
If no factor were injective, every factor would kill the maximal
ideal of \(V\), and therefore \(p\). This contradicts the
injectivity \(V\to P\) in \((*)\).

It remains to treat a rank-one \(V\) of characteristic \(p\).
Put \(K=\operatorname{Frac}(V)\) and \(k=V/\mathfrak m_V\). If no
\(V\to W_i\) is injective and local, each factors through \(K\)
or \(k\). Thus \(V\to P\) factors through the perfectoid algebra
\(E=K\times k\). The multiplication
\[
 E\ct_VE=E\otimes_V^{\mathrm{ord}}E\longrightarrow E
\]
is an isomorphism, since \(K\otimes_V^{\mathrm{ord}}k=0\).
Consequently \(E\to P\) has equal composites into \(P\ct_VP\).
Equation \((*)\) yields a \(V\)-algebra map \(E\to V\).
Since \(V\) is a domain, this would factor through \(K\) or \(k\);
neither admits a \(V\)-algebra map to the nonfield valuation ring
\(V\). This contradiction proves that some \(V\to W_i\) is
injective and local in every case, hence faithfully flat.
The composite \(S\to C\to W_i\) is the required lift.
This proves \(3\Rightarrow1\).
\end{proof}

Thus the full \v Cech limit in \(\mathrm{Sp}^{\wedge}_p\) is the descent assertion,
and its universal ordinary equalizer consequence already detects
the covers.

\subsection{Descent for perfectoid ideals}

\begin{corollary}[Arc descent for the ideal of a perfectoid quotient]\label[corollary]{cor:arcperfectoidideal}
Let $P\to Q$ be a $p$-complete arc-cover of perfectoid rings,
$J\subset P$ an ideal, and $Q^q=Q^{\ct_P(q+1)}$. For a perfectoid
$P$-algebra $D$, write $I_D=(JD)_{\pfd}(D)$. Then
\[
 I_P\ \cong\ \ilim_{[q]\in\Delta} I_{Q^q},
 \qquad
 \Hom_P(I_P,I_P)\ \cong\
 \ilim_{[q]\in\Delta}\Hom_{Q^q}(I_{Q^q},I_{Q^q}).
\]
\end{corollary}
\begin{proof}
The perfectoid quotient commutes with base change, so that
$I_D\cong I_P\ct_P D$. Apply \cref{prop:arcfunctions} to $P\to Q$
and to its base change along $P\to(\widehat{P/J}_p)_{\pfd}$.
Taking fibers gives the first formula. Applying $\Hom_P(I_P,-)$ and
using extension of scalars gives the second.
\end{proof}

\section{Excision and almost purity}\label{sec:almostpurity}

\subsection{Almost coefficients}

For a $p$-complete commutative algebra $A$, use
\[
 \QC(\Spf A)=\ModComp A
            =\Mod_A(\mathrm{Sp}^{\wedge}_p).
\]
Tensor products and colimits in this category are $p$-complete.
For perfectoid $R$-algebras $B$ and $C$, the relative module-category
formula gives
\begin{equation}\label{eq:completeaffinekunneth}
 \QC(\Spf B)\otimes_{\QC(\Spf R)}\QC(\Spf C)
 \cong\QC\bigl(\Spf(B\ct_R C)\bigr).
\end{equation}
The tensor product on the left is formed in presentable stable
categories. The ring $B\ct_R C$ is perfectoid by \cref{prop:tensor}.

\begin{definition}[Almost coefficients]
\label[definition]{def:almost}
For a perfectoid ring $R$ and an ordinary ideal $J\subset R$, put
\[
 J_{\mathrm{perfd}}(R)=
 \fib\bigl(R\longrightarrow(\widehat{R/J}_p)_{\pfd}\bigr).
\]
Define
\[
 (\ModComp R)^{a_J}
 =\ker\bigl(\ModComp R\longrightarrow
                 \ModComp{(\widehat{R/J}_p)_{\pfd}}\bigr),
\]
where the arrow is extension of scalars. The tensor product is
inherited from $\ModComp R$, and its unit is
$J_{\mathrm{perfd}}(R)$. Almost localization is
\[
 M^{a_J}=J_{\mathrm{perfd}}(R)\ct_R M.
\]
\end{definition}

By \cref{prop:quotients},
\[
 (\widehat{R/J}_p)_{\pfd}\ct_R(\widehat{R/J}_p)_{\pfd}
                \cong(\widehat{R/J}_p)_{\pfd}.
\]
The complementary tensor ideal is therefore the quotient
\[
 (\ModComp R)^{a_J}
 \cong\ModComp R/\ModComp{(\widehat{R/J}_p)_{\pfd}}
\]
of presentable stable categories. In particular, it depends
only on $\sqrt J$.

\begin{remark}[Almost coefficients at $\sqrt{pR}$]
\label[remark]{rem:completealmostsqrtp}
For $J=\sqrt{pR}$, the perfectoid quotient is the perfect
$\mathbf F_p$-algebra $R/\sqrt{pR}$, and
$J_{\mathrm{perfd}}(R)=\sqrt{pR}$. For $M\in\ModComp R$ the
fibre sequence
\[
 \sqrt{pR}\otimes_R M\longrightarrow M
       \longrightarrow(R/\sqrt{pR})\otimes_R M
\]
has $p$-complete second and third terms. Thus
$\sqrt{pR}\otimes_R M$ is already $p$-complete and agrees with
$M^{a_J}$. For $R=\mathcal O_{\mathbf C_p}$ and
$\mathfrak m=\sqrt{pR}$, the unit $\mathfrak m$ of this almost
category is nonzero. The almost image of $R/p$ is represented
by $\mathfrak m/p\mathfrak m\ne0$, concentrated in degree zero.
\end{remark}

\subsection{The affine site}

All affine objects below belong to
\[
 \mathscr A
 =\CAlg\bigl(\Mod_{\mathrm{Sp}^{\wedge}_p}
               (\operatorname{Pr}^{L}_{\mathrm{st}})\bigr)^{\mathrm{op}}.
\]
Write $X_{\mathcal D}$ for the object specified by the
$\mathrm{Sp}^{\wedge}_p$-linear symmetric monoidal category
$\mathcal D$, and put $\QC(X_{\mathcal D})=\mathcal D$. Thus
\[
 \Map(X_{\mathcal E},X_{\mathcal D})
 =\operatorname{Fun}^{L,\otimes}_{\mathrm{Sp}^{\wedge}_p}
          (\mathcal D,\mathcal E)^{\simeq}
 \quad\text{in }\Spaces.
\]
For $A\in\CAlg(\mathrm{Sp}^{\wedge}_p)$ and a perfectoid ring
$R$ with an ordinary ideal $J\subset R$, define
\[
 \Spf A=X_{\ModComp A},\qquad
 (\Spf R)^{a_J}=X_{(\ModComp R)^{a_J}}.
\]
The latter is called a \emph{full almost affine chart}; its case
$J=(1)$ is the full perfectoid formal affine $\Spf R$.

For $X=X_{\mathcal D}$ and
$s\in\pi_0\Hom_{\mathcal D}(\mathbf1,\mathbf1)$, define its
\emph{principal open} by
\[
 X[1/s]=X_{\Mod_{\mathbf1[1/s]}(\mathcal D)}.
\]
Here $\mathbf1[1/s]$ is formed in $\CAlg(\mathcal D)$.
A map $X_{\mathcal E}\to X$ factors through this object precisely
when it makes $s$ invertible on $\mathbf1_{\mathcal E}$; the space
of factorizations is then contractible. Consequently principal
opens are monomorphisms, commute with base change, and satisfy
$X[1/s]\times_X X[1/t]\cong X[1/(st)]$.

\begin{definition}[Affine tests and their Zariski topology]
\label[definition]{def:perfectoidaffinesite}
Fix universes containing the rings and diagrams in use. Let
$\mathscr A_{\mathrm{perf}}\subset\mathscr A$ be the full
subcategory generated by the full almost affine charts under
finite fibre products and principal localizations. Give it the
topology generated by finite families
\[
 \{X[1/s_i]\longrightarrow X\}_{i=1}^m
\]
for which extension of scalars
$\QC(X)\to\prod_i\QC(X[1/s_i])$ is conservative.
The empty family covers the zero coefficient category.
\end{definition}

\begin{proposition}[Descent on the affine site]
\label[proposition]{lem:affinesitesubcanonical}
The displayed covering families are stable under base change.
This topology is subcanonical, and $\QC$ satisfies descent for
it with values in
$\CAlg(\Mod_{\mathrm{Sp}^{\wedge}_p}
                (\operatorname{Pr}^{L}_{\mathrm{st}}))$.
\end{proposition}

These are the finite scalar-localization consequences of the
abstract descent and excision statements. We identify an affine
test with its representable sheaf of $\Spaces$. In particular,
for perfectoid rings $R$ and $B$,
\[
 \Map(\Spf B,\Spf R)
 \cong\Map_{\CAlg(\mathrm{Sp}^{\wedge}_p)}(R,B)
 \cong\operatorname{Hom}_{\mathrm{CRing}}(R,B).
\]
The last space is discrete because $R$ and $B$ have only their
degree-zero homotopy groups.

\begin{definition}[Perfectoid formal schemes]
\label[definition]{def:perfectoidformalschemes}
Let
$\mathscr T=\operatorname{Shv}_{\mathrm{Zar}}
 (\mathscr A_{\mathrm{perf}},\Spaces)$.
A subobject $W\hookrightarrow X$ in $\mathscr T$ is
\emph{Zariski open} if its pullback along every affine test
$U\to X$ is a union of subobjects obtained by finite successive
principal localizations of $U$.
A \emph{perfectoid formal scheme}, respectively an \emph{almost
perfectoid formal scheme}, is a sheaf in $\mathscr T$ admitting
an open cover by finite successive principal localizations of
$\Spf R$, respectively of $(\Spf R)^{a_J}$.
A cover here means that the coproduct of its members maps
effectively epimorphically to the sheaf; there is no finiteness
condition on an atlas. Morphisms are maps of sheaves of $\Spaces$.
\end{definition}

For $X\in\mathscr T$, define
\[
 \QC(X)=\lim_{(U\to X)\in
                   (\mathscr A_{\mathrm{perf}}/X)^{\mathrm{op}}}
                       \QC(U).
\]
Coefficient descent identifies this definition on an affine test
with its specified category, and on a formal scheme it computes
$\QC(X)$ from any open atlas. In particular,
\[
 \QC((\Spf R)^{a_J})=(\ModComp R)^{a_J}.
\]
For $f\in R$ one has
\[
 (\Spf R)[1/f]\cong\Spf\bigl(\widehat{R[1/f]}_p\bigr).
\]
The ring on the right is perfectoid by
\cref{lem:perfectoidlocalizations}.

\begin{proposition}[Base change for almost affine charts]
\label[proposition]{def:almostgeometry}
Let $R\to B$ be a map of perfectoid rings and let $J\subset R$
be an ordinary ideal. Then
\[
 (\Spf B)^{a_{JB}}\cong
             (\Spf R)^{a_J}\times_{\Spf R}\Spf B.
\]
The associated commutative algebra is
\[
 B^{a_J}=J_{\mathrm{perfd}}(R)\ct_RB
        \in\CAlg\bigl(\QC((\Spf R)^{a_J})\bigr),
\]
and extension of scalars induces a symmetric monoidal isomorphism
\[
 \QC((\Spf B)^{a_{JB}})\cong
        \Mod_{B^{a_J}}\bigl(\QC((\Spf R)^{a_J})\bigr).
\]
\end{proposition}
\begin{proof}
By \cref{prop:quotients},
\[
 B\ct_R(\widehat{R/J}_p)_{\pfd}
                 \cong(\widehat{B/JB}_p)_{\pfd}.
\]
Thus extension of scalars to $B$ commutes with the almost quotient. The universal
properties of relative module categories and of this quotient
give the assertions.
\end{proof}

\subsection{The \texorpdfstring{$t$}{t}-structure on almost coefficients}

\begin{lemma}[The torsion $t$-structure on almost coefficients]
\label[lemma]{lem:almostheart}
For a perfectoid ring $R$ and an ideal $J\subset R$, put
\[
 E_{(p)}=\fib(R\to R[1/p]),\qquad
 \Mod_R^{p\text{-}\mathrm{tors}}
       =\{M\in\Mod_R:M[1/p]=0\}.
\]
The torsion incarnation of complete modules identifies
\[
 (\ModComp R)^{a_J}\cong
 \Mod_R^{p\text{-}\mathrm{tors}}\big/
 \{M:J_{\mathrm{perfd}}(R)\pi_iM=0\text{ for all }i\in\mathbf Z\}.
\]
The standard $t$-structure on $p$-torsion modules descends to this
quotient. Equip $\QC((\Spf R)^{a_J})$ with it.
For $N\in\ModComp R$, put
$N_{\mathrm{tors}}=E_{(p)}\otimes_R\Lambda_RN$. Then
\[
 \begin{aligned}
 N^{a_J}=0
 &\ \Longleftrightarrow\
 J_{\mathrm{perfd}}(R)\pi_iN_{\mathrm{tors}}=0
                         &&(i\in\mathbf Z),\\
 N^{a_J}\in\QC((\Spf R)^{a_J})_{\geq0}
 &\ \Longleftrightarrow\
 J_{\mathrm{perfd}}(R)\pi_iN_{\mathrm{tors}}=0
                         &&(i<0),\\
 N^{a_J}\in\QC((\Spf R)^{a_J})_{\leq0}
 &\ \Longleftrightarrow\
 J_{\mathrm{perfd}}(R)\pi_iN_{\mathrm{tors}}=0
                         &&(i>0).
 \end{aligned}
\]
Its connective part is generated under colimits and extensions
by $\cofib(p^n:\mathbf1\to\mathbf1)$ for $n\geq1$.
In particular this $t$-structure is determined by the symmetric
monoidal category $\QC((\Spf R)^{a_J})$.
\end{lemma}
\begin{proof}
The torsion incarnation carries restriction from
$(\widehat{R/J}_p)_{\pfd}$ to
restriction on $p$-torsion modules. This functor is fully faithful,
commutes with truncations, and has image on discrete modules
exactly those annihilated by $J_{\mathrm{perfd}}(R)$.
Its image on all modules is therefore the subcategory displayed
in the quotient. It is stable under truncations; its intersection
with the heart is a localizing Serre subcategory. The standard
quotient construction gives the stated $t$-structure and criteria.
Finally the connective $p$-torsion modules are generated under
colimits and extensions by $\cofib(p^n:R\to R)$, $n\geq1$:
these lift elements annihilated by $p^n$, and successive
attachments resolve every connective $p$-torsion module.
Pass this description through the quotient.
\end{proof}


\subsection{Integral excision}

\begin{definition}[$p$-adic integrality]\label[definition]{def:padicintegral}
A map $R\to B$ of perfectoid rings is \emph{$p$-adically integral}
if the map of ordinary rings $R/pR\to B/pB$ is integral.
\end{definition}

\begin{proposition}[Characterizations and locality of $p$-adic integrality]
\label[proposition]{prop:padicintegrallocality}
For a map $R\to B$ of perfectoid rings, the following conditions
are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $R\to B$ is $p$-adically integral.
\item $R/p^nR\to B/p^nB$ is integral for every $n\geq1$.
\item $R/\sqrt{pR}\to B/\sqrt{pB}$ is integral.
\item $\Spf(B/pB)\to\Spf(R/pR)$ is universally closed.
\end{enumerate}
These conditions are preserved by composition and by completed
base change to perfectoid rings. They descend along every
$p$-completely faithfully flat map of perfectoid bases.
\end{proposition}
\begin{proof}
If a monic polynomial $f\in R[t]$ satisfies $f(b)\in pB$, then
$f(t)^n$ gives a monic equation for $b$ modulo $p^nB$.
This proves \textup{(i)}$\Rightarrow$\textup{(ii)}; the converse
includes $n=1$. Integrality passes to quotients. Conversely,
a monic equation modulo a nil ideal has nilpotent value, so a
power of that polynomial is a monic equation in the original
ring. This proves the equivalence with \textup{(iii)}.
The equivalence with \textup{(iv)} is the ordinary affine
criterion for integrality \cite[Tag 01WM]{Stacks}.

For a perfectoid $R$-algebra $R'$, \cref{prop:tensor} gives
\[
 (B\ct_RR')/p(B\ct_RR')\cong
 (B/pB)\otimes^{\mathrm{ord}}_{R/pR}(R'/pR').
\]
These are ordinary rings: the formula is obtained by taking
the degree-zero homotopy group of the reduction modulo $p$
of the completed tensor product. Ordinary integrality is
preserved by composition and base change and descends along
faithfully flat maps \cite[Tag 02L9]{Stacks}. If $R\to R'$ is
$p$-completely faithfully flat, then $R/pR\to R'/pR'$ is
faithfully flat, proving the assertions.
\end{proof}

\begin{lemma}[The universal perfectoid algebra of an integral algebra
is $p$-adically integral]\label[lemma]{lem:integralmodelpadicintegral}
Let $R$ be perfectoid and let $F$ be an ordinary integral $R$-algebra.
Then $R\to(\widehat F_p)_{\pfd}$ is $p$-adically integral.
\end{lemma}
\begin{proof}
The reduced special fibre of a perfectoid ring is a perfect
$\F_p$-algebra. Testing the universal property of
$(\widehat F_p)_{\pfd}$ on
perfect $\F_p$-algebras identifies
\[
 (\widehat F_p)_{\pfd}\big/\sqrt{p(\widehat F_p)_{\pfd}}
       \cong(F/pF)^{\mathrm{perf}}.
\]
Every element of the right side has a $p$-power in the image
of $F/pF$, which is integral over $R/pR$. Thus
$R/\sqrt{pR}\to
(\widehat F_p)_{\pfd}/\sqrt{p(\widehat F_p)_{\pfd}}$
is integral. Apply
\cref{prop:padicintegrallocality}\textup{(iii)}.
\end{proof}

Perfectoid rings in this subsection are regarded as commutative ring
spectra concentrated in degree zero. For a perfectoid ring $R$ and an
ordinary ideal $J\subset R$, write
\[
 J_{\mathrm{perfd}}(R)=
 \fib\bigl(R\longrightarrow(\widehat{R/J}_p)_{\pfd}\bigr).
\]
This fibre is concentrated in degree zero and is the ordinary kernel,
because $R\to(\widehat{R/J}_p)_{\pfd}$ is surjective by
\cref{prop:quotients}.

\begin{proposition}[A valuation criterion for excision]
\label[proposition]{prop:valuativeperfectoidexcision}
Let $R\to B$ be a map of perfectoid rings and $J\subset R$ an
ordinary ideal. Assume that, for every $p$-complete perfectoid
valuation $R$-algebra $V$ of rank at most one with $JV\ne0$, the
space $\Map_{\CAlg_R}(B,V)$ is contractible. Then the square
\begin{equation}\label{eq:valuativeexcisionrings}
 \begin{matrix}
 R&\longrightarrow&B\\
 \big\downarrow&&\big\downarrow\\
 (\widehat{R/J}_p)_{\pfd}&\longrightarrow&(\widehat{B/JB}_p)_{\pfd}
 \end{matrix}
\end{equation}
is cartesian in commutative ring spectra, and
\[
 (\widehat{B/JB}_p)_{\pfd}\cong B\ct_R(\widehat{R/J}_p)_{\pfd}.
\]
Every element of $J$ acts by a null map
on either horizontal fiber. Extension of scalars induces
a symmetric monoidal isomorphism
\[
 (\ModComp{R})^{a_J}\cong(\ModComp{B})^{a_{JB}}
\]
and a symmetric monoidal isomorphism
\[
 \ModComp{R}\cong
 \ModComp{B}\mathop{\times}_{\ModComp{(\widehat{B/JB}_p)_{\pfd}}}\ModComp{(\widehat{R/J}_p)_{\pfd}}.
\]
In particular the associated almost perfectoid formal affines are isomorphic.
\end{proposition}
\begin{proof}
Work in sheaves of spaces on perfectoid rings with the $p$-complete
arc topology. For a perfectoid ring $A$, let
$h_A(P)=\Map_{\CAlg}(A,P)$. This is a sheaf by
\cref{prop:arcfunctions}. We first prove
\begin{equation}\label{eq:valuativeperfectoidpushout}
 h_B\amalg_{h_{(\widehat{B/JB}_p)_{\pfd}}}h_{(\widehat{R/J}_p)_{\pfd}}\cong h_R.
\end{equation}
Each representable takes values in discrete spaces. Since
$B\to (\widehat{B/JB}_p)_{\pfd}$ is surjective, $h_{(\widehat{B/JB}_p)_{\pfd}}\to h_B$ is a monomorphism;
the pushout is therefore also a sheaf of discrete spaces.

Given $R\to P$, choose a $p$-complete arc-cover
$P\to\prod_\alpha V_\alpha$ by rank-at-most-one perfectoid
valuation rings, as constructed in \cref{lem:valuationproductcover}.
Partition the product according to whether $JV_\alpha$ is zero.
On the factors where it is nonzero, the hypothesis supplies a
unique map from $B$. On the other factors, the map from $R$
factors through $(\widehat{R/J}_p)_{\pfd}$. These two subproducts are complementary
open and closed factors. Thus the left side of
\eqref{eq:valuativeperfectoidpushout} maps onto $h_R$ locally.

For injectivity, two maps $B\rightrightarrows P$ agreeing on $R$
become equal on every factor with $JV_\alpha\ne0$. On the
remaining factors they factor through $(\widehat{B/JB}_p)_{\pfd}$, and the pushout
identifies their images with the same map from $(\widehat{R/J}_p)_{\pfd}$.
A map from $B$ and a map from $(\widehat{R/J}_p)_{\pfd}$ agreeing on $R$ are identified
already over $P$: the first kills $JB$ and hence factors through
$(\widehat{B/JB}_p)_{\pfd}$. Two maps from $(\widehat{R/J}_p)_{\pfd}$ agreeing on $R$ are equal because
$R\to (\widehat{R/J}_p)_{\pfd}$ is surjective. Representatives of sections of the
pushout are locally of these forms, proving
\eqref{eq:valuativeperfectoidpushout}.

For any $M\in\mathrm{Sp}^{\wedge}_p$, the functor
$P\mapsto\Map_{\mathrm{Sp}^{\wedge}_p}(M,P)$ is an arc sheaf by
\cref{prop:arcfunctions}. Mapping
\eqref{eq:valuativeperfectoidpushout} into this sheaf and using
Yoneda proves that \eqref{eq:valuativeexcisionrings} is cartesian
on underlying spectra, hence in commutative ring spectra.
The tensor-product formula follows from \cref{prop:quotients}.
The lower horizontal fiber is a $(\widehat{R/J}_p)_{\pfd}$-module, so $J$ acts on it
by null maps; the cartesian square identifies the two horizontal
fibers.

The same square identifies its vertical fibers:
\[
 J_{\mathrm{perfd}}(R)\cong(JB)_{\mathrm{perfd}}(B)
 \cong J_{\mathrm{perfd}}(R)\ct_RB.
\]
The almost-unit criterion \eqref{eq:almostunitcriterion} gives
the assertion for almost modules. Finally,
\cref{thm:abstractnisnevich}, applied to the cartesian square
\eqref{eq:valuativeexcisionrings} with idempotent quotient algebra,
gives the isomorphism of module categories.
\end{proof}

\begin{lemma}[A bound from finite generation on a principal open]
\label[lemma]{lem:padicuniformbound}
Let $R\to B$ be a map of perfectoid rings, let $g\in R$, and
let $b_1,\ldots,b_d\in B$. If these elements generate $B[1/g]$
as an $R[1/g]$-module, there are integers $N,n\geq0$ such that
\[
 p^Ng^nB\subseteq\sum_{i=1}^d Rb_i.
\]
In particular, if $R[1/g]\to B[1/g]$ is surjective, take
$d=1$ and $b_1=1$.
\end{lemma}
\begin{proof}
Reducedness (\cref{lem:perfectoidreduced}) implies $R[p^\infty]=R[p]$ and
$B[p^\infty]=B[p]$: if $p^mx=0$, then $(px)^m=0$.
The quotients $\overline R=R/R[p]$ and
$\overline B=B/B[p]$ are $p$-complete and $p$-torsionfree.
Indeed multiplication by $p$ identifies each quotient with
the corresponding closed subgroup $pR$ or $pB$, and identifies
their $p$-adic filtrations up to a shift.
Consequently $R[1/p]$ and $B[1/p]$ are Banach
$\mathbf Q_p$-spaces with unit balls $\overline R$ and
$\overline B$. Let
$\alpha:R[1/p]^d\to B[1/p]$ be the continuous linear map
$(a_i)\mapsto\sum_i a_ib_i$.
For each $n\geq0$, the subspace
\[
 E_n=\{(a,b):\alpha(a)=g^n b\}
       \subset R[1/p]^d\times B[1/p]
\]
is closed, hence Banach. Localized surjectivity implies that
the images of its projections to $B[1/p]$, as $n$ varies,
cover $B[1/p]$.

We recall the required complete-metric argument, including
the bound. For a continuous linear map $u:E\to H$ of
nonarchimedean Banach $\mathbf Q_p$-spaces, if the closure of
the image of its unit ball $E^\circ$ contains a ball $H_r$
about zero, then $H_r\subset u(E^\circ)$. For $y\in H_r$,
successively choose $x_m\in E^\circ$ so that
\[
 \left\|y-u\left(\sum_{i=0}^m p^i x_i\right)\right\|
       \leq |p|^{m+1}r.
\]
The convergent sum $\sum_{m\geq0}p^mx_m$ supplies the lift.
The closure of the image of a ball is an additive subgroup,
so nonempty interior implies that it contains a ball about zero.
Thus, if $u$ is not surjective, each closed set
$\overline{u(p^{-m}E^\circ)}$ has empty interior.
A complete metric space cannot be covered by countably many
such closed sets: choose nested nonempty closed balls with
radii tending to zero, the $m$th avoiding the $m$th closed
set, and take the limit of their centers.
Applying this to the projections $E_n\to B[1/p]$ shows that
one is surjective. Applying it again to the images of the
scaled unit balls of that $E_n$ shows that this projection
has bounded lifts.

Its unit ball is $E_n\cap(\overline R^{\,d}\times\overline B)$.
Scaling the bound by a power of $p$ gives
$p^Ng^n\overline B\subseteq
\sum_i\overline R\,\overline b_i$ for some $N\geq0$,
where $\overline b_i$ is the image of $b_i$ in $\overline B$.
Lifting the coefficients to $R$ introduces an error in $B[p]$;
one further factor of $p$ kills it.
\end{proof}

\begin{theorem}[Excision for $p$-adically integral maps]
\label[theorem]{thm:padicintegralexcision}
Let $R\to B$ be a $p$-adically integral map of perfectoid rings
and let $J\subset R$ be an ordinary ideal. If
\[
 R[1/g]\longrightarrow B[1/g]
 \quad\text{is an isomorphism for every }g\in J,
\]
all conclusions of
\cref{prop:valuativeperfectoidexcision} hold for $R\to B$.
\end{theorem}
\begin{proof}
Fix a valuation test $R\to V$ with $JV\ne0$ and choose
$g\in J$ nonzero in $V$. The isomorphism $R[1/g]\cong B[1/g]$ forces
any extension to be the map
\[
 \phi:B\longrightarrow B[1/g]\cong R[1/g]
                    \longrightarrow\operatorname{Frac}(V),
\]
provided its image belongs to $V$. If $p=0$ in $V$, this map
factors through $B/pB$. Integrality modulo $p$ makes its
values integral over $V$, so they belong to $V$.

If $p\ne0$ in $V$, then $V$ has rank one: a nonzero
$p$-complete field cannot have $p$ invertible. By
\cref{lem:padicuniformbound}, some $N,n\geq0$ satisfy
$p^Ng^nB\subseteq\operatorname{im}(R\to B)$.
For $b\in B$ with $\phi(b)\ne0$ and every integer $m\geq1$,
apply this bound to $b^m$. For a real-valued additive valuation
$v$ defining $V$ it gives
\[
 Nv(p)+nv(g)+m\,v(\phi(b))\geq0.
\]
Hence $v(\phi(b))\geq0$, and again $\phi(b)\in V$.
In both cases the extension is unique because $g$ is nonzero
in the domain $V$. The valuation criterion applies.
\end{proof}

\begin{remark}
The integrality hypothesis is used only for valuation rings
of characteristic $p$. More generally the theorem holds if,
for every perfect valuation $R$-algebra $V$ of characteristic
$p$ and rank at most one with $JV\ne0$, the unique map
$B\to\operatorname{Frac}(V)$ prescribed by these localized isomorphisms
has image in $V$.
\end{remark}

\begin{corollary}[Excision for ideals contained in $\sqrt{pR}$]
\label[corollary]{cor:padicexcisionovergenericopen}
Let $R\to B$ be any map of perfectoid rings and let
$J\subseteq\sqrt{pR}$ be an ordinary ideal. If
$R[1/g]\to B[1/g]$ is an isomorphism for every $g\in J$,
all conclusions of
\cref{prop:valuativeperfectoidexcision} hold.
\end{corollary}
\begin{proof}
Every map from $R$ to a characteristic-$p$ valuation ring
kills $J$, because valuation rings are reduced.
Only the mixed-characteristic case in the preceding proof
can therefore occur, and that case uses no integrality
hypothesis.
\end{proof}

\begin{corollary}[Excision for a universal perfectoid algebra]
\label[corollary]{prop:integralmodelalmostiso}
\label{cor:integralchartfunctions}
Let $R$ be perfectoid, let $J\subset R$ be an ordinary ideal,
and let $D$ be an ordinary integral $R$-algebra such that
\[
 R[1/g]\longrightarrow D[1/g]
 \quad\text{is an isomorphism for every }g\in J.
\]
The universal perfectoid algebra $(\widehat D_p)_{\pfd}$ exists by
\cref{prop:integral}. All conclusions of
\cref{prop:valuativeperfectoidexcision} hold for
$R\to(\widehat D_p)_{\pfd}$. In particular,
\[
 (\ModComp R)^{a_J}\cong
 \left(\ModComp{(\widehat D_p)_{\pfd}}\right)
                         ^{a_{J(\widehat D_p)_{\pfd}}}.
\]
\end{corollary}
\begin{proof}
Let $R\to V$ be a valuation test in that proposition. Choose
$g\in J$ nonzero in $V$. Any extension $D\to V$ must be
the map
\[
 D\longrightarrow D[1/g]\cong R[1/g]
       \longrightarrow\operatorname{Frac}(V).
\]
Its values are integral over $V$ and hence belong to $V$,
because a valuation ring is integrally closed in its fraction
field. Thus $\Map_{\CAlg_R}(D,V)$ is contractible. The universal
property of $(\widehat D_p)_{\pfd}$ identifies this space with
$\Map_{\CAlg_R}((\widehat D_p)_{\pfd},V)$, so the proposition applies.
\end{proof}

\begin{corollary}[Excision for two universal perfectoid quotients]
\label[corollary]{cor:twoidealexcision}
Let $R$ be perfectoid and let $I,J\subset R$ be ordinary ideals.
The square
\[
 \begin{matrix}
 (\widehat{R/IJ}_p)_{\pfd}&\longrightarrow&
       (\widehat{R/I}_p)_{\pfd}\\
 \big\downarrow&&\big\downarrow\\
 (\widehat{R/J}_p)_{\pfd}&\longrightarrow&
       (\widehat{R/(I+J)}_p)_{\pfd}
 \end{matrix}
\]
is cartesian. Its lower-right ring is the completed tensor
product over the upper-left ring. Applying
$A\mapsto\QC(\Spf A)=\ModComp{A}$ gives a cartesian
square of symmetric monoidal categories. Moreover, in
$\ModComp{R}$ there are natural isomorphisms compatible with
the maps to $R$:
\begin{equation}\label{eq:perfectoididealopens}
 \begin{split}
 I_{\mathrm{perfd}}(R)\ct_RJ_{\mathrm{perfd}}(R)
   &\cong(IJ)_{\mathrm{perfd}}(R),\\
 I_{\mathrm{perfd}}(R)
   \amalg_{(IJ)_{\mathrm{perfd}}(R)}J_{\mathrm{perfd}}(R)
   &\cong(I+J)_{\mathrm{perfd}}(R).
 \end{split}
\end{equation}
\end{corollary}
\begin{proof}
Apply \cref{prop:valuativeperfectoidexcision} to
$(\widehat{R/IJ}_p)_{\pfd}\to(\widehat{R/I}_p)_{\pfd}$
and the image of $J$ in the source.
For a valuation test $(\widehat{R/IJ}_p)_{\pfd}\to V$
on which $J$ is nonzero,
the equality $IJ=0$ forces the image of $I$ to be zero.
The universal property of the perfectoid quotient gives the
unique map $(\widehat{R/I}_p)_{\pfd}\to V$.
The other two quotients in that proposition
are the displayed lower rings, by \cref{prop:quotients}.

Replace the upper-left ring of the displayed square by $R$.
Its total fiber is
$I_{\mathrm{perfd}}(R)\ct_RJ_{\mathrm{perfd}}(R)$, because
the lower-right ring is also the completed tensor product of
the upper-right and lower-left rings over $R$. The cartesian
square identifies this total fiber with $(IJ)_{\mathrm{perfd}}(R)$.
Taking fibers from $R$ throughout the cartesian square gives
the second formula, since finite cartesian and cocartesian
squares agree in a stable category.
\end{proof}

\begin{proposition}[Zariski descent for almost coefficients]
\label[proposition]{prop:almostzariskionopen}
Let $R$ be a perfectoid ring, let $n\geq0$, and let
$K,K_1,\ldots,K_n\subset R$ be finitely generated ordinary ideals
such that
\[
 \sqrt K=\sqrt{K_1+\cdots+K_n}.
\]
Almost localization induces a symmetric monoidal isomorphism
\[
 (\ModComp R)^{a_K}\xrightarrow{\ \sim\ }
 \lim_{\varnothing\ne L\subseteq\{1,\ldots,n\}}
       (\ModComp R)^{a_{\prod_{i\in L}K_i}}.
\]
The indexing category is ordered by inclusion. The restriction
functors are $t$-exact for the torsion $t$-structures and jointly
detect both bounds of these $t$-structures.
\end{proposition}
\begin{proof}
For $n=0$ both sides are the zero category. For $n=1$ the
assertion follows from dependence only on the radical of the ideal.
Suppose $n\geq2$.
By \cref{cor:twoidealexcision},
\[
 \begin{aligned}
 (K_1)_{\mathrm{perfd}}(R)\ct_R(K_2)_{\mathrm{perfd}}(R)
     &\cong(K_1K_2)_{\mathrm{perfd}}(R),\\
 (K_1)_{\mathrm{perfd}}(R)
   \amalg_{(K_1K_2)_{\mathrm{perfd}}(R)}
   (K_2)_{\mathrm{perfd}}(R)
     &\cong(K_1+K_2)_{\mathrm{perfd}}(R).
 \end{aligned}
\]
The gluing statement for the corresponding tensor ideals is
therefore the two-term case of abstract excision. Iteration,
together with dependence of almost localization only on the
radical of the ideal, gives the displayed limit for $n$ ideals.
Each restriction is a further almost localization, hence is
$t$-exact by \cref{lem:almostheart}. Joint conservativity and
truncation give the assertions about bounds.
\end{proof}

\subsection{Almost purity}

For a perfectoid ring $R$ and an ordinary integral $R$-algebra $F$,
the perfectoid ring $(\widehat F_p)_{\pfd}$ exists by
\cref{prop:integral}. We first record
the consequence of integral excision used below.

\begin{lemma}[Comparison of integral models]\label[lemma]{lem:integralmodelcomparison}
Let $R$ be perfectoid, let $J\subset R$ be an ideal, and let
$F\to G$ be a map of ordinary integral $R$-algebras.
If $F[1/f]\to G[1/f]$ is an isomorphism for every $f\in J$, then
\[
 \bigl((\widehat F_p)_{\pfd}\bigr)^{a_J}
 \longrightarrow
 \bigl((\widehat G_p)_{\pfd}\bigr)^{a_J}
\]
is an isomorphism in $\CAlg((\ModComp{R})^{a_J})$.
It also induces an isomorphism of almost perfectoid formal affines.
\end{lemma}
\begin{proof}
The ordinary base change of $F\to G$ gives an integral map
\[
 (\widehat F_p)_{\pfd}\longrightarrow
 G\otimes_F^{\mathrm{ord}}(\widehat F_p)_{\pfd}
\]
which becomes an isomorphism after inverting any $f\in J$.
The universal perfectoid algebra of the target is
$(\widehat G_p)_{\pfd}$, by the universal property of
perfectoidization. Apply \cref{prop:integralmodelalmostiso}
over $(\widehat F_p)_{\pfd}$ and use base change of perfectoid
ideals from \cref{prop:quotients}.
\end{proof}

\begin{construction}[The almost algebra of a finite \etale cover]
\label[construction]{def:finiteetalealmostextension}
Let $R$ be perfectoid, let $J\subset R$ be finitely generated,
and let $Y\to U=\Spec R\setminus V(J)$ be an ordinary finite
\etale morphism. Define the ordinary ring
\[
 D=\{b\in\Gamma(Y,\mathcal O_Y):
           b\text{ is integral over the image of }R\}.
\]
The canonical morphism
\[
 \left(\Spf\bigl((\widehat D_p)_{\pfd}\bigr)\right)
       ^{a_{J(\widehat D_p)_{\pfd}}}
 \longrightarrow(\Spf R)^{a_J}
\]
has associated commutative algebra
\[
 \bigl((\widehat D_p)_{\pfd}\bigr)^{a_J}
   =J_{\pfd}(R)\ct_R(\widehat D_p)_{\pfd}
       \quad\text{in }\CAlg\bigl(\QC((\Spf R)^{a_J})\bigr).
\]
For every $f\in J$, the scheme $Y\times_U D(f)$ is affine, finite
over $R[1/f]$, and has ring of functions
$\Gamma(Y,\mathcal O_Y)[1/f]$. Here sections commute with this
localization because $Y$ is quasi-compact and quasi-separated.
Clearing denominators in monic equations gives
\[
 D[1/f]=\Gamma(Y\times_U D(f),\mathcal O_Y).
\]
Consequently $\Spec D\times_{\Spec R}U\cong Y$.

More generally, if $F$ is an ordinary integral $R$-algebra equipped
with $\Spec F\times_{\Spec R}U\cong Y$, restriction of functions
gives an integral map $F\to D$ which is an isomorphism over $U$.
Lemma~\ref{lem:integralmodelcomparison} therefore gives the same
almost algebra and the same almost affine using
$(\widehat F_p)_{\pfd}$.
For a perfectoid $R$-algebra $R'$, the ordinary integral
$R'$-algebra $D\otimes_R^{\mathrm{ord}}R'$ is an integral model
of $Y\times_{\Spec R}\Spec R'$ over
$\Spec R'\setminus V(JR')$. Proposition~\ref{prop:integral} gives
the natural isomorphism
\[
 (\widehat D_p)_{\pfd}\ct_R R'
 \cong
 \left(\widehat{D\otimes_R^{\mathrm{ord}}R'}_p\right)_{\pfd}.
\]
Independence of the integral model therefore identifies the
completed base change of the displayed almost affine with the
almost affine constructed from $Y\times_{\Spec R}\Spec R'$.
\end{construction}

\begin{corollary}[The almost extension of the identity cover]
\label[corollary]{cor:almostextensionidentity}
Let $R$ be perfectoid, let $J\subset R$ be finitely generated,
put $U=\Spec R\setminus V(J)$, and define the ordinary ring
\[
 D=\{b\in\Gamma(U,\mathcal O_U):
       b\text{ is integral over the image of }R\}.
\]
The canonical morphism
\[
 \left(\Spf\bigl((\widehat D_p)_{\pfd}\bigr)\right)
       ^{a_{J(\widehat D_p)_{\pfd}}}
 \longrightarrow(\Spf R)^{a_J}
\]
is an isomorphism.
\end{corollary}
\begin{proof}
The ordinary integral $R$-algebra $R$ is an integral model of
$U\to U$. The restriction map $R\to D$ is integral and gives
isomorphisms $R[1/f]\cong D[1/f]$ for every $f\in J$.
Since $R$ is already perfectoid,
\cref{lem:integralmodelcomparison} gives
\[
 R^{a_J}\xrightarrow{\sim}
       \bigl((\widehat D_p)_{\pfd}\bigr)^{a_J},
\]
which is the asserted isomorphism of almost affines.
\end{proof}

\begin{lemma}[A finite integral model with prescribed localizations]
\label[lemma]{lem:finiteintegralsubalgebraonopen}
Let $R\to B$ be a map of ordinary rings, and let $J\subset R$ be
finitely generated. If $B[1/g]$ is finite as an $R[1/g]$-module
for every $g\in J$, there is an
ordinary $R$-subalgebra $F\subset B$, finite as an $R$-module,
such that $F[1/g]\to B[1/g]$ is an isomorphism for every $g\in J$.
\end{lemma}
\begin{proof}
Choose generators $g_1,\ldots,g_m$ of $J$. For each $i$, choose
finitely many elements $b_{ij}\in B$ whose images generate
$B[1/g_i]$ as an $R[1/g_i]$-module. Fix one such element $b=b_{ij}$
and write $g=g_i$. A monic equation for $b$ over $R[1/g]$, with
denominators cleared after replacing $b$ by $c=g^ab$ for a
sufficiently large integer $a\geq0$, gives
\[
 h(t)=t^d+\sum_{k<d}r_kt^k\in R[t],\qquad
 h(c)=0\quad\text{in }B[1/g].
\]
Choose $e\geq0$ such that $g^eh(c)=0$ in $B$. The element
$g^ec$ then satisfies the monic polynomial
\[
 t^d+\sum_{k<d}g^{e(d-k)}r_kt^k,
\]
whose value is $g^{ed}h(c)=0$. Thus some $g_i^{N_{ij}}b_{ij}$
is integral over $R$. Let $F\subset B$ be the $R$-subalgebra
generated by these finitely many elements. It is finite as an
$R$-module, and $F[1/g_i]=B[1/g_i]$ for every $i$.
For $g\in J$, the images of the $g_i$ generate the unit ideal in
$R[1/g]$. Localization at these elements jointly detects
isomorphisms of $R[1/g]$-modules, so $F[1/g]=B[1/g]$.
\end{proof}

\begin{theorem}[Comparison with a finite integral model]
\label[theorem]{thm:padicintegralfinitemodel}
Let $R\to B$ be a map of perfectoid rings, and let $J\subset R$ be
finitely generated. Assume that $B[1/g]$ is finite as an
$R[1/g]$-module for every $g\in J$ and that
either $R\to B$ is $p$-adically integral or $J\subseteq\sqrt{pR}$.
For any finite ordinary $R$-subalgebra $F\subset B$ as in
\cref{lem:finiteintegralsubalgebraonopen}, the canonical map
\[
 (\widehat F_p)_{\pfd}\longrightarrow B
\]
satisfies all the conclusions of
\cref{prop:valuativeperfectoidexcision}, with base ring
$(\widehat F_p)_{\pfd}$ and ideal $J(\widehat F_p)_{\pfd}$.
In particular, it induces an isomorphism
\[
 (\Spf B)^{a_{JB}}\xrightarrow{\ \sim\ }
 \left(\Spf\bigl((\widehat F_p)_{\pfd}\bigr)\right)
       ^{a_{J(\widehat F_p)_{\pfd}}}.
\]
Put $U=\Spec R\setminus V(J)$. If the ordinary scheme
$Y=\Spec B\times_{\Spec R}U$ is finite \etale over $U$, define
the ordinary ring
\[
 D=\{b\in\Gamma(Y,\mathcal O_Y):
       b\text{ is integral over the image of }R\}.
\]
Then restriction of functions induces a canonical isomorphism
\[
 \left(\Spf\bigl((\widehat D_p)_{\pfd}\bigr)\right)
       ^{a_{J(\widehat D_p)_{\pfd}}}
 \xrightarrow{\ \sim\ }
 \left(\Spf\bigl((\widehat F_p)_{\pfd}\bigr)\right)
       ^{a_{J(\widehat F_p)_{\pfd}}}.
\]
\end{theorem}
\begin{proof}
The universal property of perfectoidization extends $F\to B$
to $(\widehat F_p)_{\pfd}\to B$.
Let $(\widehat F_p)_{\pfd}\to V$ be a map to a $p$-complete perfectoid valuation
ring of rank at most one such that $JV\ne0$, and choose
$g\in J$ with nonzero image in $V$. Any extension to $B$ must
be the ordinary ring homomorphism
\[
 \phi:B\longrightarrow B[1/g]\cong F[1/g]
                   \longrightarrow\operatorname{Frac}(V),
\]
provided that its image belongs to $V$.

If $p=0$ in $V$, the alternative $J\subseteq\sqrt{pR}$ is
impossible. Thus $B/pB$ is integral over $R/pR$. The values
of $\phi$ are integral over $V$ and hence belong to $V$.

If $p\ne0$ in $V$, the ring $V$ has rank one. Choose finite
$R$-module generators $b_1,\ldots,b_d$ of $F$. The map
$R[1/g]^d\to B[1/g]$ defined by these elements is surjective.
By \cref{lem:padicuniformbound}, there are $N,n\geq0$ with
\[
 p^Ng^nB\subseteq\sum_{i=1}^d Rb_i=F.
\]
The prescribed map $F\to V$ sends the right side into $V$.
For $b\in B$ with $\phi(b)\ne0$, apply this inclusion to every
$b^m$, $m\geq1$. A real-valued additive valuation $v$ defining
$V$ gives
\[
 Nv(p)+nv(g)+m\,v(\phi(b))\geq0\qquad(m\geq1).
\]
It follows that $v(\phi(b))\geq0$. Thus $\phi(B)\subseteq V$.

In either case $\phi:B\to V$ extends the given map $F\to V$.
Its composite with $(\widehat F_p)_{\pfd}\to B$ is the prescribed
map $(\widehat F_p)_{\pfd}\to V$ by the universal property of
perfectoidization. Uniqueness follows from
$F[1/g]\cong B[1/g]$ and injectivity of
$V\to\operatorname{Frac}(V)$. Therefore
$\Map_{\CAlg_{(\widehat F_p)_{\pfd}}}(B,V)$ is contractible, and
\cref{prop:valuativeperfectoidexcision} applies.

If $Y\to U$ is finite \etale, $F$ is an ordinary integral
model of $Y$. Construction~\ref{def:finiteetalealmostextension}
gives the final displayed isomorphism from the integral map
$F\to D$. The identification is
independent of $F$: any two choices lie in the finite
$R$-subalgebra they generate, and all the comparison maps are
induced by the inclusions into $B$ and restriction to $Y$.
\end{proof}

\begin{lemma}[Splitting finite \etale covers after Andr\'e's extension]
\label[lemma]{lem:etalesplitonopen}
Let $R$ be perfectoid, let $J\subset R$ be finitely generated,
put $U=\Spec R\setminus V(J)$, and let $Y\to U$ be finite
\etale. Let $R\to R'$ be the $p$-completely
faithfully flat perfectoid extension of \cref{thm:andre}, in which
every monic polynomial splits. There are $f_1,\ldots,f_m\in JR'$
and integers $d_j\geq0$ such that
\[
 \Spec R'\times_{\Spec R}U=\bigcup_{j=1}^m D(f_j),\qquad
 Y\times_U D(f_j)\cong\coprod_{i=1}^{d_j}D(f_j).
\]
\end{lemma}
\begin{proof}
Clearing denominators shows that every monic polynomial splits
over each local ring $A$ of $R'$. Its residue field $k$ is therefore
algebraically closed. A finite \etale $A$-algebra $E$ of rank $d$
satisfies $E\otimes_A^{\mathrm{ord}}k\cong k^d$.
For $d>0$, choose $x\in E$ with pairwise distinct residue
coordinates. Its characteristic polynomial $\chi_x$ splits over
$A$, and the differences of distinct roots are units. Evaluation
at $x$ gives
\[
 A^d\cong A[t]/(\chi_x)\xrightarrow{\ \sim\ }E:
\]
the last map reduces to an isomorphism over $k$ and is a map between
free $A$-modules of rank $d$. If $d=0$, then $E=0$.
Finite presentation spreads each splitting to a principal
neighborhood inside $\Spec R'\times_{\Spec R}U$. Such a neighborhood
can be chosen as $D(f_j)$ with $f_j\in JR'$. Quasi-compactness gives
a finite cover.
\end{proof}

\begin{theorem}[Almost purity]\label[theorem]{thm:almostpurity}
Let $R$ be perfectoid, let $J\subset R$ be finitely generated, and
let $Y$ be finite \etale over $U=\Spec R\setminus V(J)$.
Define the ordinary ring
\[
 D=\{b\in\Gamma(Y,\mathcal O_Y):
       b\text{ is integral over the image of }R\}.
\]
The algebra
\[
 \bigl((\widehat D_p)_{\pfd}\bigr)^{a_J}
 \in\CAlg\bigl(\QC((\Spf R)^{a_J})\bigr)
\]
is dualizable with perfect trace pairing. Tensoring with this
algebra is $t$-exact, and its multiplication admits a section
linear over its tensor square. If $Y\to U$ is surjective,
tensoring with this algebra is conservative. The $t$-structure on
$\QC((\Spf R)^{a_J})$ is that of \cref{lem:almostheart}.
\end{theorem}
\begin{proof}
Choose $R'$ and the finite cover $D(f_j)$ from
\cref{lem:etalesplitonopen}. Then
\[
 \begin{aligned}
 (\widehat D_p)_{\pfd}\ct_R R'
   &\cong\left(\widehat{D\otimes_R^{\mathrm{ord}}R'}_p\right)_{\pfd},\\
 (D\otimes_R^{\mathrm{ord}}R')[1/f_j]
   &\cong R'[1/f_j]^{d_j}.
 \end{aligned}
\]
Inside $R'[1/f_j]^{d_j}$, let $T_j$ be the subalgebra generated by
the image of $D\otimes_R^{\mathrm{ord}}R'$ and the coordinate
idempotents. There are integral
maps
\[
 D\otimes_R^{\mathrm{ord}}R'
       \longrightarrow T_j\longleftarrow(R')^{d_j}
\]
which become isomorphisms after inverting $f_j$.
Indeed, adjoining these idempotents is integral, and $T_j$ is
integral over $R'$. Lemma~\ref{lem:integralmodelcomparison} gives
\[
 \bigl((\widehat D_p)_{\pfd}\ct_RR'\bigr)^{a_{(f_j)}}
       \cong\bigl((R')^{a_{(f_j)}}\bigr)^{\times d_j}.
\]

Complete almost modules satisfy faithfully flat descent along
$R\to R'$: use \cref{lem:completecechdescent}, the realization as
the kernel of extension to the perfectoid quotient, and base change
of that quotient in \cref{prop:quotients}. They satisfy descent
for the finite principal cover by \cref{prop:almostzariskionopen}.
Both sets of restriction functors are $t$-exact and jointly
conservative for the torsion $t$-structure of \cref{lem:almostheart}.

On each of these charts the algebra is a finite product of the
tensor unit. Its trace is the sum of the coordinate projections,
and its trace pairing gives a self-duality. Multiplication is the
projection from the product indexed by ordered pairs to the
diagonal factors; inclusion of those factors is a section linear
over the tensor square. Duality and the perfect trace pairing
descend. The space of tensor-square-linear sections of
multiplication, if nonempty, is contractible: such a section
identifies the target with its idempotent direct factor in the
source. The sections therefore descend as well.

Tensoring on each chart is a finite direct sum of the identity
functor, so it is $t$-exact. The jointly conservative $t$-exact
restriction functors detect both bounds of the $t$-structure.
If $Y\to U$ is surjective, every nonempty $D(f_j)$ has $d_j>0$,
so the same restrictions detect conservativity. This proves all
assertions.
\end{proof}

\begin{corollary}[Almost purity for $p$-adically integral maps]
\label[corollary]{cor:padicintegralalmostpurity}
Let $R\to B$ be a map of perfectoid rings, let $J\subset R$ be
finitely generated, and assume that $B[1/g]$ is a finite \etale
$R[1/g]$-algebra for every $g\in J$.
If $R\to B$ is $p$-adically integral, or $J\subseteq\sqrt{pR}$,
the algebra of
\[
 (\Spf B)^{a_{JB}}\longrightarrow(\Spf R)^{a_J}
\]
has all the properties in \cref{thm:almostpurity}: it is dualizable
with perfect trace pairing, tensoring with it is $t$-exact, and its
multiplication admits a section linear over its tensor square.
Tensoring is conservative if $R[1/g]\to B[1/g]$ is faithfully
flat for every $g\in J$. These assertions are in
$\QC((\Spf R)^{a_J})$.
\end{corollary}
\begin{proof}
Apply \cref{thm:padicintegralfinitemodel} to identify the displayed
map with the almost extension of its finite \etale restriction,
then apply \cref{thm:almostpurity}.
\end{proof}

\section{Realizations of perfectoid stacks}
\label{sec:generalperfectoidization}
\subsection{Restriction to perfectoids}

Let $\mathscr A_p$ be the opposite of the category of connective
$p$-complete $E_\infty$-$\mathbb Z_p$-algebras.  Give it the
topology whose covers are induced by $p$-completely faithfully
flat maps.  Let $\mathscr P_p\subset\mathscr A_p$ be the full
subcategory on perfectoid rings, with the same covering
condition.  These are auxiliary sites of ring tests.
A \emph{perfectoid stack} is a sheaf of $\Spaces$ on
$\mathscr P_p$ with this topology.

Write $\Spf{A}$ for the representable sheaf on
$\mathscr A_p$ associated with a connective $p$-complete
algebra $A$.  Let
\[
 i:\mathscr P_p\hookrightarrow\mathscr A_p.
\]
Restriction along $i$ gives
\[
 i^*:\operatorname{Shv}(\mathscr A_p;\Spaces)
       \longrightarrow\operatorname{Shv}(\mathscr P_p;\Spaces).
\]
For a connective $p$-complete algebra $A$, put
$h_A=i^*(\Spf{A})$.
Thus, for a perfectoid ring $T$,
\[
 h_A(T)=\Map_{\CAlg}(A,T)\in\Spaces.
\]
If $A$ is perfectoid, $h_A$ is representable on $\mathscr P_p$.
For an ordinary ring $D$, use
\[
 h_D(T)=\Map_{\CAlg}(D,T).
\]
It equals $h_{\widehat D_p}$, where
$\widehat D_p=\lim_n^{\mathrm{ord}}D/p^nD$.

The inclusion of sites has the adjunction
\[
 i_!:\operatorname{Shv}(\mathscr P_p;\Spaces)
 \rightleftarrows
 \operatorname{Shv}(\mathscr A_p;\Spaces):i^*.
\]
Here $i_!$ is left Kan extension followed by sheafification
on the auxiliary site $\mathscr A_p$.  This functor is used
only for complete-coefficient calculations on ring tests;
it is not the realization defined below.

For $F\in\operatorname{Shv}(\mathscr A_p;\Spaces)$, set
\[
 \begin{aligned}
 \QC(F)&=
   \lim_{(\Spf{B}\to F)\in(\mathscr A_p/F)^{\mathrm{op}}}
             \ModComp B,\\
 \Gamma(F,\mathcal O)&=
   \lim_{(\Spf{B}\to F)\in(\mathscr A_p/F)^{\mathrm{op}}} B.
 \end{aligned}
\]
For $F\in\operatorname{Shv}(\mathscr P_p;\Spaces)$, define
\[
 \begin{aligned}
 \QC(F)&=\lim_{(h_B\to F)\in(\mathscr P_p/F)^{\mathrm{op}}}\ModComp B,\\
 \Gamma(F,\mathcal O)&=\lim_{(h_B\to F)\in(\mathscr P_p/F)^{\mathrm{op}}}B.
 \end{aligned}
\]
The limits defining $\QC$ are formed in presentable stable
symmetric monoidal categories; those defining $\Gamma$ are
formed in $p$-complete commutative algebras. Each definition
uses the indicated auxiliary site.

In particular,
\[
 \QC(h_A)\cong
       \lim_{T\in\mathrm{PerfAlg}_A}\ModComp T,
\]
and
\begin{equation}\label{eq:perfectoidfunctions}
 \Gamma(h_A,\mathcal O)
      \cong\lim_{T\in\mathrm{PerfAlg}_A}T.
\end{equation}
For $F\in\operatorname{Shv}(\mathscr P_p;\Spaces)$ one has
\[
 i_!F\cong
   \operatorname*{colim}_{(h_T\to F)\in\mathscr P_p/F}
                  \Spf{T}
 \quad\text{in }\operatorname{Shv}(\mathscr A_p;\Spaces).
\]
Descent for complete module coefficients on the auxiliary
sites gives
\begin{equation}\label{eq:extensionfunctions}
 \QC(i_!F)\cong\QC(F),\qquad
 \Gamma(i_!F,\mathcal O)\cong\Gamma(F,\mathcal O).
\end{equation}
These equalities concern $i_!$, not realization.

A map $h_P\to F$ on $\mathscr P_p$ is an \emph{affine atlas}
if for every $h_T\to F$ its pullback is $h_C$ for a perfectoid
$T$-algebra $C$, and $T\to C$ is $p$-completely faithfully
flat.  On $\mathscr A_p$ the same definition uses
$\Spf{P}$, $\Spf{T}$, $\Spf{C}$ and connective
$p$-complete algebras.  This is a definition about auxiliary
test sheaves.

A universal perfectoid $A$-algebra is an initial object
$A_{\mathrm{pfd}}$ of $\mathrm{PerfAlg}_A$.  When it exists,
\[
 h_A\cong h_{A_{\mathrm{pfd}}},\qquad
 \Gamma(h_A,\mathcal O)\cong A_{\mathrm{pfd}}.
\]
Conversely, if the ring in \eqref{eq:perfectoidfunctions} is
perfectoid, it is an initial perfectoid $A$-algebra.  Indeed,
it is then the limit of the identity diagram inside
$\mathrm{PerfAlg}_A$; the universal cone makes it initial.

\subsection{Realization of a perfectoid stack}
Use the affine site $\mathscr A_{\mathrm{perf}}$ of
\cref{def:perfectoidaffinesite} and its category
$\mathscr T$ of sheaves of $\Spaces$.
There is a functor
\[
 \nu:\mathscr P_p\longrightarrow\mathscr A_{\mathrm{perf}},
 \qquad P\longmapsto\Spf P.
\]
It is fully faithful: for perfectoid rings $P$ and $T$, the
universal property of complete module categories gives
\[
 \Map(\Spf T,\Spf P)
 \cong\operatorname{Fun}^{L,\otimes}_{\mathrm{Sp}^{\wedge}_p}
            (\ModComp P,\ModComp T)^{\simeq}
 \cong\Map_{\CAlg(\mathrm{Sp}^{\wedge}_p)}(P,T).
\]
The last mapping space is discrete because $P$ and $T$ have
only their degree-zero homotopy groups.

For a perfectoid stack $F$, let $\underline F$ denote
its underlying presheaf.  Define its realization by
\begin{equation}\label{eq:perfectoidrealizationdefinition}
 \operatorname{Real}_{\mathrm{perf}}(F)
   :=a_{\mathrm{Zar}}\operatorname{Lan}_{\nu^{\mathrm{op}}}
                   (\underline F)
   \quad\text{in }\mathscr T.
\end{equation}
Equivalently,
\[
 \operatorname{Real}_{\mathrm{perf}}(F)
    \cong\operatorname*{colim}_{(h_P\to F)\in\mathscr P_p/F}
                         \Spf P,
\]
where the colimit is in $\mathscr T$.  Define the perfectoidization of an input stack $X$ by
\[
 X^{\mathrm{pfd}}:=\operatorname{Real}_{\mathrm{perf}}(i^*X).
\]
For an affine input, the notation is
$(\Spf{A})^{\mathrm{pfd}}
 =\operatorname{Real}_{\mathrm{perf}}(h_A)$.
It is a sheaf of $\Spaces$ on the affine site; a representability theorem
is required before calling it a perfectoid formal scheme.

\begin{lemma}[Realization of a representable sheaf]
\label[lemma]{lem:perfectoidrealizationrepresentable}
For a perfectoid ring $P$ there is a canonical isomorphism
\[
 \operatorname{Real}_{\mathrm{perf}}(h_P)
      \cong\Spf P.
\]
Consequently, if a sheaf $F$ on $\mathscr P_p$ is
represented by $P$, its realization is the perfectoid formal
scheme $\Spf P$.  In particular, if a universal
perfectoid $A$-algebra $A_{\mathrm{pfd}}$ exists, then
\[
 (\Spf{A})^{\mathrm{pfd}}
      \cong\Spf (A_{\mathrm{pfd}}).
\]
\end{lemma}
\begin{proof}
Left Kan extension of the representable presheaf $h_P$
along $\nu^{\mathrm{op}}$ is the representable presheaf of
$\Spf P$.  This follows directly from Yoneda:
mapping that extension to a presheaf $G$ is evaluation
$G(\Spf P)$.  The Zariski topology is subcanonical by
\cref{lem:affinesitesubcanonical}, so its sheafification is the same
representable.  Apply this to an isomorphism $F\cong h_P$
and then to $h_A\cong h_{A_{\mathrm{pfd}}}$.
\end{proof}

\begin{lemma}[Restriction depends on the ordinary completed ring]
\label[lemma]{lem:perfectoidization-reduction}
Let $A$ be a connective $p$-complete ring.  For every
perfectoid ring $T$,
\[
 h_A(T)\cong
 \Map_{\CAlg}\bigl(\lim_n^{\mathrm{ord}}(\pi_0A)/p^n,T\bigr).
\]
\end{lemma}
\begin{proof}
The target $T$ has only its degree-zero homotopy group, so
maps from the connective ring $A$ to $T$ are exactly maps
from $\pi_0A$.  Ordinary $p$-adic completeness of $T$ gives
the displayed completion formula.
\end{proof}

\begin{lemma}[Restriction preserves limits]
\label[lemma]{lem:leftincarnation}
The restriction functor $i^*$ on the auxiliary test sheaves
preserves limits.  In particular,
\[
 i^*(X\times_ZY)\cong i^*X\times_{i^*Z}i^*Y.
\]
\end{lemma}
\begin{proof}
It is restriction along $i$.
\end{proof}

\begin{lemma}[Extension of an atlas to all complete algebra tests]
\label[lemma]{lem:extendperfectoidatlas}
Let $F\in\operatorname{Shv}(\mathscr P_p;\Spaces)$ and let
$h_T\to F$ be an affine atlas.  Then
$\Spf{T}\to i_!F$ is an affine atlas on $\mathscr A_p$
with the same coordinate rings in its \v Cech nerve.
\end{lemma}
\begin{proof}
The nerve of $h_T\to F$ is a groupoid of perfectoid-ring
representables with $p$-completely faithfully flat source
and target maps.  Its pullbacks over $h_T$ are also the
pullbacks on $\mathscr A_p$ by \cref{prop:tensor}.
The functor $i_!$ preserves colimits and takes $h_P$ to
$\Spf{P}$ for perfectoid $P$.  Therefore $i_!F$ is
the quotient of this same groupoid on $\mathscr A_p$.
Faithfully flat descent of affine complete algebras gives
the stated atlas and nerve.  This assertion does not
concern $\operatorname{Real}_{\mathrm{perf}}$.
\end{proof}

\begin{definition}[An atlas by perfectoid rings]
\label[definition]{def:perfectoidstackatlas}
A stack $X$ on $\mathscr A_p$ has a \emph{perfectoid atlas}
if it has an affine atlas $\Spf{B}\to X$ with $B$
perfectoid such that, for every perfectoid $T$ and every
$\Spf{T}\to X$, the pullback is $\Spf{C}$ for a
perfectoid ring $C$.
\end{definition}

Every term of the atlas nerve is then represented by a
perfectoid ring.  The same nerve presents $X$ on
$\mathscr A_p$ and $i^*X$ on $\mathscr P_p$.  Consequently
$i_!i^*X\to X$ is an isomorphism, and
\eqref{eq:extensionfunctions} compares their complete
coefficients.  No assertion about an atlas on the affine site is used here.

\begin{lemma}\label[lemma]{lem:connectiveperfectoidlimit}
Let $(T_i)_{i\in\mathcal I}$ be a small diagram of perfectoid
algebras over a perfectoid ring $P$. If its limit in
$\CAlg(\mathrm{Sp}^{\wedge}_p)$ is connective, the limit is a
discrete perfectoid ring.
\end{lemma}
\begin{proof}
Write $A=\ilim_iT_i$. Since each $T_i$ is discrete, $\pi_j A=0$
for $j>0$. Hence $A$ is discrete and is the ordinary limit of
the rings $T_i$. Choose a generator $\xi=[a]+pu$ of $\ker\theta_P$.
By \cref{lem:fontaine-basechange}, multiplication by $\xi$ on
each $W(T_i^\flat)$ is injective with cokernel $T_i$.

Put $H=\ilim_iW(T_i^\flat)$, with the limit taken in ring spectra.
It is $\xi$-complete because each $W(T_i^\flat)$ is
$\xi$-complete. Taking cofibers of multiplication by $\xi$ gives
$\operatorname{cofib}(\xi:H\to H)\cong A$ in modules.
The cofibers of $\xi^n$ are successive extensions of copies of
$A$; they are discrete and their transition maps are surjective.
Their limit $H$ is therefore discrete. Witt vectors preserve
ordinary limits, and the multiplicative description of the tilt
in \cref{prop:tiltingadjunction} gives
\[
 H\cong W\!\left(\lim\nolimits_i^{\mathrm{ord}}T_i^\flat\right)
   \cong W(A^\flat).
\]
The map $H\to A$ is $\theta_A$. The ring $A^\flat$ is perfect
and $a$-adically complete: it is perfect as an ordinary limit of
perfect rings, and $A^\flat=\lim_F A/p$ with
$A/p\cong A^\flat/(a)$. Inverse Frobenius identifies the latter
limit with $\lim_n A^\flat/(a^{p^n})$.
Thus $W(A^\flat)/(\xi)\cong A$ is perfectoid by \cref{lem:witt}.
\end{proof}

In particular, let $F$ be a sheaf on $\mathscr P_p$ with a
map to $h_P$, where $P$ is perfectoid.  If
$\Gamma(F,\mathcal O)$ is connective, the preceding lemma
applied to its diagram of perfectoid $P$-algebra tests makes
it a discrete perfectoid ring.

\subsection{Prismatic computation of functions on the perfectoid site}

\begin{lemma}[Perfectoidization of semiperfect algebras over a perfectoid ring]\label[lemma]{lem:semiperfectquotient}
Let $B$ be a connective $p$-complete derived commutative algebra
over a perfectoid ring $R$. Suppose Frobenius on $(\pi_0B)/p$
is surjective. Then $B$ receives a map from a perfectoid ring
surjective on $\pi_0$ and has a universal perfectoid algebra
$B_{\pfd}$.
\end{lemma}
\begin{proof}
Put $C=\lim_F((\pi_0B)/p)$, a perfect discrete $\F_p$-algebra.
The projection $C\to(\pi_0B)/p$ is surjective.
The vanishing of the completed cotangent module of $W(C)$,
proved in \cref{lem:perfectcoefficients}, lifts this map
uniquely through the Postnikov truncations of $B/p$ and then
through $B/p^n$ for every $n$. It gives a map $W(C)\to B$.
The resulting map
\[
 R\ct_{\Z_p}W(C)\longrightarrow B
\]
is surjective on $\pi_0$ modulo $p$. Its source is discrete
and perfectoid: its Witt lift is the $(p,d)$-completion of
$W(R^\flat)\otimes_{\Z_p}W(C)$, a perfect $\delta$-ring,
and \cref{lem:witt} applies. The cofiber of the displayed
map is connective and $p$-complete; its reduction modulo
$p$ belongs to $(\Mod_{\Z_p})_{\geq1}$. The same bound
holds modulo every $p^n$ and in their inverse limit.
The displayed map is therefore surjective on $\pi_0$.
By \cref{lem:perfectoidization-reduction,prop:quotients}, the
perfectoid quotient associated with the kernel on $\pi_0$
supplies $B_{\pfd}$.
\end{proof}

\begin{corollary}[Universal perfectoid algebras for tensor products]\label[corollary]{cor:perfectoidcoproduct}
Let $A$ be a connective $p$-complete ring, and let $T_1,T_2$ be perfectoid
$A$-algebras. The completed tensor product $T_1\ct_A T_2$ admits a universal map
\[
 T_1\ct_A T_2\longrightarrow (T_1\ct_A T_2)_{\pfd}
\]
to a perfectoid ring.
\end{corollary}
\begin{proof}
Maps to perfectoid rings depend only on the discrete base
$\pi_0A$. Form
\[
 B=\widehat{T_1\otimes_{\pi_0A}T_2}_p
\]
in derived commutative $T_1$-algebras. This ring is connective, and
\[
 (\pi_0B)/p\cong
 (T_1/p)\otimes^{\mathrm{ord}}_{(\pi_0A)/p}(T_2/p)
\]
has surjective Frobenius. Apply \cref{lem:semiperfectquotient}.
The universal mapping problem is unchanged by the replacement
of the base and by completion.
\end{proof}

\begin{proposition}[An affine atlas on the perfectoid site]\label[proposition]{prop:perfectoidflatatlas}
For every connective $p$-complete ring $A$, the sheaf
$h_A$ on $\mathscr P_p$ admits an affine atlas $h_T$ with $T$
perfectoid. Its diagonal is affine.
\end{proposition}
\begin{proof}
Replace $A$ by $\widehat{\pi_0A}_p$ using
\cref{lem:perfectoidization-reduction}. Put
$P=\Z_p[p^{1/p^\infty}]^\wedge_p$ and choose $a_i\in A$ whose
images generate $A/p$ as an $\F_p$-algebra. Form the $p$-complete
derived commutative algebra
\[
 A'= (A\ct_{\Z_p}P)
       \ct_{P\langle x_i\mid i\in I\rangle}
       P\langle x_i^{1/p^\infty}\mid i\in I\rangle,
 \qquad x_i\longmapsto a_i.
\]
Frobenius on $(\pi_0A')/p$ is surjective, so
\cref{lem:semiperfectquotient} gives $T=A'_{\pfd}$.
On perfectoid tests, the map $h_T\to h_A$ adjoins compatible
$p$-power roots of $p$ and the $a_i$.
Lemma~\ref{lem:deltaperfect}, followed by completed filtered
colimits, makes each of its pullbacks $p$-completely faithfully
flat. Corollary~\ref{cor:perfectoidcoproduct} represents these
pullbacks by perfectoid rings.

Thus $h_T\to h_A$ is an affine atlas. Since
$h_T\times_{h_A}h_T$ is affine, faithfully flat descent
makes the diagonal of $h_A$ affine.
\end{proof}

\begin{lemma}[Prismatic construction of the universal perfectoid algebra for semiperfect reduction]\label[lemma]{lem:semiperfectprismatic}
Let $P$ be perfectoid, let $d$ generate $\ker\theta_P$, and
let $R$ be a connective $p$-complete derived commutative
$P$-algebra with surjective Frobenius on $(\pi_0R)/p$.
There are natural isomorphisms
\[
 \widehat{\colim_\varphi\Delta_{R/W(P^\flat)}}_{(p,d)}
       \otimes_{W(P^\flat)}P
 \cong R_{\pfd}
 \cong\Gamma(h_{R},\mathcal O).
\]
The ring $R_{\pfd}$ is discrete and perfectoid.
\end{lemma}
\begin{proof}
By \cref{lem:semiperfectquotient}, choose a perfectoid
$P$-algebra $C$ mapping to $R$ surjectively on $\pi_0$. We prove that
$\Delta_{R/W(P^\flat)}$ is connective. Starting from $C$, a
connective derived commutative $P$-algebra with this surjectivity
property can be obtained by adjoining generators in degrees
$n\geq1$, adjoining nullhomotopies of elements in degrees
$n\geq0$, and taking colimits and $p$-completion. To construct
such a presentation, kill the kernel on $\pi_0$, then successively
make the maps on $\pi_n$ surjective and kill their kernels.
The resulting map is an isomorphism on every homotopy group.

Write $\operatorname{Sym}^{\delta}_{W(P^\flat)}(N)$ for the free
derived $\delta$-$W(P^\flat)$-algebra on a module
$N\in\Mod_{W(P^\flat)}$. Duality for
$P=W(P^\flat)/(d)$ and \cref{prop:transmutation} give
\[
 \Delta_{\operatorname{Sym}_P(P[n])/W(P^\flat)}
 \cong
 \widehat{\operatorname{Sym}^{\delta}_{W(P^\flat)}(P[n-1])}_{(p,d)}.
\]
For $n\geq1$ the module $P[n-1]$ is connective. The free
$\delta$-algebra functor preserves connective objects, as follows
from its polynomial Kan extension. Pushouts of connective
derived $\delta$-algebras and adic completions are connective.
Consequently adjoining a positive-degree generator or killing
a positive-degree element preserves connectivity of prismatic
cohomology.

For a degree-zero relation, let $D$ be the connective complete
derived $\delta$-algebra obtained at the preceding stage. Its
image in $D\otimes_{W(P^\flat)}P$ is an element
$\bar f\in\pi_0(D\otimes_{W(P^\flat)}P)$. Connectivity gives
$\pi_0(D\otimes_{W(P^\flat)}P)=(\pi_0D)/(d)$, so choose a lift
$\widetilde f\in\pi_0D$. The complete derived $\delta$-algebra
representing a nullhomotopy of $\bar f$ is
\[
 \widehat{D\{y\}_{\delta}
       \otimes_{D\{z\}_{\delta}}D}_{(p,d)},
 \qquad z\longmapsto dy-\widetilde f,\quad z\longmapsto0.
\]
Here $D\{y\}_{\delta}$ and $D\{z\}_{\delta}$ are free derived
$\delta$-$D$-algebras on degree-zero generators. This is the
nullhomotopy calculation in \cref{lem:deltaequation}; the
displayed pushout is connective.
The initial stage is connective by
$\Delta_{C/W(P^\flat)}=W(C^\flat)$ from
\cref{lem:perfectcoefficients}. The presentation therefore proves
connectivity of $\Delta_{R/W(P^\flat)}$.

Completed Frobenius perfection preserves connectivity here.
Its reduction modulo $d$ is therefore connective, so
\cref{lem:connectiveperfectdelta} identifies it with
$R_{\pfd}\cong\Gamma(h_{R},\mathcal O)$.
\end{proof}

\begin{theorem}[Prismatic computation of functions]\label[theorem]{thm:prismaticcomparison}
Let $P$ be perfectoid, let $d$ generate
$\ker(\theta_P:W(P^\flat)\to P)$, and let $R$ be
a connective $p$-complete derived commutative $P$-algebra. There is
a natural isomorphism
\[
 \Gamma(h_{R},\mathcal O)\cong
 \widehat{\colim_{\varphi}\Delta_{R/W(P^\flat)}}_{(p,d)}
       \otimes_{W(P^\flat)} P.
\]
The Frobenius transition maps are semilinear with respect to
$\varphi_{W(P^\flat)}$; the $W(P^\flat)$-algebra structures in the colimit are twisted
accordingly.
\end{theorem}
\begin{proof}
For each perfectoid $P$-algebra $T$ equipped with $R\to T$,
the adjunction and invertibility of Frobenius on $W(T^\flat)$ give
\[
 \widehat{\colim_\varphi\Delta_{R/W(P^\flat)}}_{(p,d)}
       \longrightarrow W(T^\flat).
\]
Reduction modulo $d$ gives a map to $T$. These maps form a cone
over the perfectoid $R$-algebras, hence give the comparison with
$\Gamma(h_{R},\mathcal O)=\ilim_{T\in\mathrm{PerfAlg}_R}T$.

Choose elements $a_i\in\pi_0 R$ whose images generate
$(\pi_0R)/p$ over $P/p$, together with lifts to a map
$P\langle x_i\mid i\in I\rangle\to R$. Form
\[
 R'=R\ct_{P\langle x_i\mid i\in I\rangle}
               P\langle x_i^{1/p^\infty}\mid i\in I\rangle .
\]
The map $h_{R'}\to h_R$ of sheaves on
$\mathscr P_p$ is an effective
epimorphism. Indeed, \cref{thm:andre} gives each perfectoid
$R$-algebra a $p$-completely faithfully flat perfectoid extension
in which one can choose compatible $p$-power roots of all the $a_i$.
For each $q\geq0$, Frobenius on
$\pi_0((R')^{\ct_R(q+1)})/p$ is surjective. This ring is generated
over $P/p$ by the root sequences from the $q+1$ factors.
By \cref{lem:semiperfectprismatic}, each term has a universal
discrete perfectoid algebra. Descent of functions on this nerve gives
\begin{equation}\label{eq:rootatlasfunctions}
 \Gamma(h_{R},\mathcal O)
 \ \cong\ \Tot_{[q]\in\Delta}\bigl((R')^{\ct_R(q+1)}\bigr)_{\pfd}.
\end{equation}
When $I$ is finite, \cref{thm:prismaticroots} computes perfected
prismatic cohomology by the same nerve. The module $P\cong W(P^\flat)/(d)$ is perfect over $W(P^\flat)$,
so tensoring with $P$ preserves this totalization. The termwise comparison
of \cref{lem:semiperfectprismatic} proves the theorem in this case.

For general $R$, choose the $a_i$ to generate $\pi_0R$ as a
$P$-algebra. For each finite subset $E\subset I$, form
\[
 R_E=\widehat{R\times_{\pi_0R}P[a_i\mid i\in E]}_p,
 \qquad P[a_i\mid i\in E]\subseteq\pi_0R .
\]
Before completion this pullback has degree-zero ring
$P[a_i\mid i\in E]$ and maps isomorphically to $R$ on $\pi_j$
for $j>0$. Hence $R\cong\widehat{\colim_E R_E}_p$.
Reduction modulo $p$ gives
$(\pi_0R_E)/p\cong P[a_i\mid i\in E]/p$. The chosen lifts of the
$a_i$ give compatible polynomial maps for these finite sets.
Use them in \eqref{eq:rootatlasfunctions} for $R_E$.

In each \v Cech degree the root extensions for $R_E$ have completed
filtered colimit the corresponding term for $R$. Their universal
perfectoid algebras have the same property by the universal
property and \cref{lem:perfectoidfilteredcolimits}. Tensoring any
of these discrete rings over $\Z_p$ with $\Z/p^n$ gives homotopy
groups only in degrees $0$ and $1$. Thus \cref{lem:boundedtotalization}
interchanges filtered colimit and totalization modulo $p^n$, and
tensoring with the perfect $\Z_p$-module $\Z/p^n$ preserves
totalizations. Taking the inverse limit over $n$ gives
\[
 \widehat{\colim_E\Gamma(h_{R_E},\mathcal O)}_p
 \ \cong\ \Gamma(h_{R},\mathcal O).
\]
By \cref{prop:prismaticcolimits}, perfected prismatic cohomology
followed by tensoring with $P$ preserves completed filtered
colimits. The finite-set comparisons now give the assertion for $R$.
\end{proof}
\noindent Compare \cite[Proposition 8.5]{BS} and
\cite[Corollary 4.4.4]{Bhatt2025}. The polynomial de Rham comparison is proved in
\cref{thm:polynomialderham}.

\begin{corollary}[Completed filtered colimits over a perfectoid ring]\label[corollary]{cor:perfectoidfunctionsfiltered}
For a perfectoid ring $P$ and a filtered diagram of connective
$p$-complete derived commutative $P$-algebras $R_i$, there is a
natural isomorphism
\[
 \widehat{\colim_i\Gamma(h_{R_i},\mathcal O)}_p
 \ \cong\
 \Gamma\bigl(h_{\widehat{\colim_i R_i}_p},\mathcal O\bigr).
\]
\end{corollary}
\begin{proof}
Apply \cref{thm:prismaticcomparison,prop:prismaticcolimits}.
\end{proof}

\begin{proposition}[Completed tensor products over a perfectoid ring]\label[proposition]{prop:relativetensor}
Let $P$ be perfectoid and let $R_1\leftarrow R_0\to R_2$ be
a diagram of connective $p$-complete $P$-algebras. Then
\[
 \Gamma(h_{R_1},\mathcal O)
 \ct_{\Gamma(h_{R_0},\mathcal O)}
 \Gamma(h_{R_2},\mathcal O)
 \cong\Gamma(h_{R_1\ct_{R_0}R_2},\mathcal O).
\]
\end{proposition}
\begin{proof}
For derived commutative $P$-algebras, this follows from
\cref{prop:prismaticcolimits,thm:prismaticcomparison}:
Frobenius perfection, completion, and extension of scalars to $P$
preserve pushouts.
For connective $E_\infty$-$P$-algebras,
\cref{lem:perfectoidization-reduction} reduces the assertion to
the discrete rings $\pi_0R_i$. Their tensor products have the same
$\pi_0$ in $E_\infty$-rings and in derived commutative rings.
\end{proof}

\section{\texorpdfstring{$0$}{0}-affineness of perfectoidizations}
In this section all sheaves and stacks are on the auxiliary
sites $\mathscr A_p$ or $\mathscr P_p$, as specified in each
statement.  The notation $\QC(F)$ denotes their compatible
families of complete module coefficients, and
$\Gamma(F,\mathcal O)$ denotes their complete ring of functions.
For a representable on $\mathscr A_p$,
$\QC(\Spf{A})=\ModComp A$.
The recognition theorems at the end apply
\cref{lem:perfectoidrealizationrepresentable} to obtain perfectoid formal
schemes on the affine test site.

\begin{definition}[$p$-adic $0$-affineness]\label[definition]{def:zeroaffine}
Let $F$ be a stack on $\mathscr A_p$
with quasi-affine diagonal and a $p$-completely faithfully flat
cover $u:\Spf{B}\to F$. Assume that $\QC(F)$ is compactly
generated and rigid over $\ModComp{\Z_p}$, and that
$u_*\mathcal O_{\Spf{B}}\in\CAlg(\QC(F))$ is descendable.
We say that $F$ is \emph{$p$-adically $0$-affine} if the canonical functor
\[
 \ModComp{\Gamma(F,\mathcal O)}\longrightarrow\QC(F)
\]
is an isomorphism of symmetric monoidal
$\ModComp{\Z_p}$-linear categories.
\end{definition}

The definition of $0$-affineness in greater generality lies
outside the scope of these notes.

\begin{proposition}[A descendable affine atlas proves $p$-adic $0$-affineness]\label[proposition]{prop:zeroaffineatlas}
Let $F\in\Sh(\mathscr A_p;\Spaces)$.
Suppose $\Spf{B}\to F$ is an affine atlas whose \v Cech nerve
has coordinate rings
$B^{\ct_{\Gamma(F,\mathcal O)}(q+1)}$. If
$\Gamma(F,\mathcal O)\to B$ is descendable, then $F$ is
$p$-adically $0$-affine.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:completecechdescent} and \eqref{eq:internaldescendablecech} give
\[
 \QC(F)\cong
 \ilim_{[q]\in\Delta}
 \ModComp{B^{\ct_{\Gamma(F,\mathcal O)}(q+1)}}
 \cong\ModComp{\Gamma(F,\mathcal O)}.
\]
Under this isomorphism, the atlas algebra is $B$, so it is descendable.
The affine atlas gives $F$ affine diagonal. The category
$\ModComp{\Gamma(F,\mathcal O)}$ is compactly generated by
\[
 \operatorname{cofib}\bigl(p:\Gamma(F,\mathcal O)
          \longrightarrow\Gamma(F,\mathcal O)\bigr)
\]
and is rigid over $\ModComp{\Z_p}$.
\end{proof}

\subsection{Perfectoidization over complete discrete valuation rings}
Let $\underline{\Z_p}=\ilim_n\underline{\Z/p^n}$ be the inverse
limit of constant finite group sheaves on
$\mathscr P_p$.
Over the representable $h_S$ on $\mathscr P_p$, it is represented by
$h_{\Cont(\Z_p,S)}$, where $S$ has its $p$-adic topology.
For a continuous action on $h_S$, the quotient is taken in
sheaves on this site, and
\[
 S^{h\underline{\Z_p}}:=\Gamma((h_S)/\underline{\Z_p},\mathcal O)
   =\Tot\bigl(\Cont(\Z_p^{\bullet},\Z_p)\ct_{\Z_p}S\bigr),
\]
with the maps of the continuous action nerve.

\begin{lemma}[Continuous $\Z_p$-invariants are the fiber of $\gamma-1$]\label[lemma]{lem:procyclic}
For a $\underline{\Z_p}$-equivariant object $M\in\ModComp{\Z_p}$, including an
unbounded object, let $\gamma$ be the action of $1\in\Z_p$. Then
\[
 M^{h\underline{\Z_p}}\cong\fib(\gamma-1:M\to M).
\]
For $N\in\ModComp{\Z_p}$ with trivial action,
\[
 (M\ct_{\Z_p}N)^{h\underline{\Z_p}}
    \cong M^{h\underline{\Z_p}}\ct_{\Z_p}N.
\]
\end{lemma}
\begin{proof}
There is an equivariant fiber sequence
\[
 M\longrightarrow\Cont(\Z_p,\Z_p)\ct_{\Z_p}M
       \xrightarrow{\mathrm{translation}-1}\Cont(\Z_p,\Z_p)\ct_{\Z_p}M,
\]
where the middle terms have the diagonal action. Apply
$\Lambda_{\Z_p}$ and tensor with $\F_p$. The resulting assertion
is checked on each homotopy group using locally constant
functions. Their translation-invariant functions are constant.
A function on $\Z/p^n$ is a difference on a sufficiently larger
cyclic quotient: its sum over a cycle becomes zero after repeating
that cycle $p$ times, and successive partial sums solve the
difference equation. This proves surjectivity. The assertion before
reduction follows from completeness.

Each middle term is coinduced; the diagonal action is identified
with the coinduced action by the original action on $M$. Its
invariants are $M$ by adjunction. The difference operator on these
invariants is $\gamma-1$, with the corresponding choice of
translation. Taking invariants, which preserves fibers, proves the
first isomorphism. Tensoring the displayed fiber sequence with $N$
proves the second isomorphism.
\end{proof}

\begin{proposition}[{$p$-complete faithful flatness of $R\to(R[x]/(f))_{\pfd}$ for monic $f$}]\label[proposition]{prop:monicflat}
For perfectoid $R$ and monic $f\in R[x]$ of positive degree,
$R\to(R[x]/f)_{\pfd}$ is $p$-completely faithfully flat.
The same holds for a filtered tower obtained by adjoining roots of
monic polynomials and then applying perfectoidization.
\end{proposition}
\begin{proof}
The perfectoid algebra $(R[x]/f)_{\pfd}$ exists by
\cref{prop:integral}. Let $b\in(R[x]/f)_{\pfd}$ be the image of
$x$. The universal properties give
\[
 C=\left(\widehat{R[x^{1/p^\infty}]/(f(x))}_p\right)_{\pfd}
 \cong\left(\widehat{(R[x]/f)_{\pfd}[y^{1/p^\infty}]/(y-b)}_p\right)_{\pfd}.
\]
Indeed, a map from either ring to a perfectoid $R$-algebra specifies
a root of $f$ and compatible $p$-power roots of that root.
By \cref{lem:deltaperfect}, both $R\to C$ and
$(R[x]/f)_{\pfd}\to C$ are
$p$-completely faithfully flat. On modules with $p$-power torsion,
extension of scalars from $(R[x]/f)_{\pfd}$ to $C$ detects both halves of the
torsion $t$-structure and detects zero objects. Its composite with
extension from $R$ to $(R[x]/f)_{\pfd}$ is $t$-exact and conservative. Thus
$R\to(R[x]/f)_{\pfd}$ is $p$-completely faithfully flat.
The assertion for towers follows by composition and
\cref{prop:integral,lem:adicfaithfulcolimit}.
\end{proof}

Let $\mathcal O_K$ be a complete discrete valuation ring of mixed
characteristic $(0,p)$ with perfect residue field $k$. Suppose
$K_\infty/K$ is a totally ramified Galois extension whose completion
$L$ is a perfectoid field. Write $\mathfrak m_{\mathcal O_L}\subset\mathcal O_L$
for its maximal ideal, so $\mathcal O_L/\mathfrak m_{\mathcal O_L}\cong k$.
The restriction $h_{\mathcal O_K}=i^*(\Spf{\mathcal O_K})$ is a sheaf on
$\mathscr P_p$. Continuous functions into $\mathcal O_L$ use its
$p$-adic topology; continuous functions into $k$ use the discrete
topology.

\begin{proposition}[A perfectoid atlas for $h_{\mathcal O_K}$]\label[proposition]{prop:dvrquotient}
The map $g:h_{\mathcal O_L}\to h_{\mathcal O_K}$ is an affine atlas. Its
\v Cech nerve has coordinate rings
\[
 \Cont(\operatorname{Gal}(K_\infty/K)^q,\mathcal O_L)\times_{\Cont(\operatorname{Gal}(K_\infty/K)^q,k)}k\qquad(q\geq0).
\]
For $q=1$, the two structure maps from $\mathcal O_L$ are
$a\mapsto(\sigma\mapsto a)$ and $a\mapsto(\sigma\mapsto\sigma(a))$.
Furthermore,
\begin{equation}\label{eq:dvrqcpullback}
 \QC(h_{\mathcal O_K})=\QC([h_{\mathcal O_L}/\operatorname{Gal}(K_\infty/K)])
             \times_{\QC([h_k/\operatorname{Gal}(K_\infty/K)])}\Mod_k.
\end{equation}
The functor $\Mod_k\to\QC([h_k/\operatorname{Gal}(K_\infty/K)])$ gives a module its trivial
continuous $\operatorname{Gal}(K_\infty/K)$-action.
\end{proposition}
\noindent See Bhatt \cite[Proposition~4.5.1 and Example~4.5.2]{Bhatt2025}.

\begin{proof}
Every finite layer of $K_\infty/K$ is generated over
$\mathcal O_K$ by a uniformizer. Over $\mathcal O_L$, its Eisenstein polynomial
splits into its conjugate linear factors. A difference of two distinct
conjugates has positive rational valuation; a power of the difference
is a power of $p$ times a unit. Formula \eqref{eq:factor} therefore
identifies the perfectoidization of the split algebra with copies of
$\mathcal O_L$ glued along $(\mathcal O_L/p)_{\pfd}=k$. Passing to the finite layers and
completing gives the displayed ring for $q=1$. Repeating these factorizations for $q$ chosen
embeddings gives the displayed ring for every $q$. Evaluation on the embeddings identifies
all maps of the nerve.

For a perfectoid $\mathcal O_K$-algebra $T$, the pullback of
$g$ is represented by $(T\ct_{\mathcal O_K}\mathcal O_L)_{\pfd}$.
Write $\mathcal O_L$ as the $p$-completed filtered colimit of the integer
rings in the finite layers of $K_\infty/K$.
Each layer is finite free over $\mathcal O_K$.
Proposition~\ref{prop:monicflat}, followed by
\cref{lem:perfectoidfilteredcolimits,lem:adicfaithfulcolimit}, shows that
\[
 T\longrightarrow(T\ct_{\mathcal O_K}\mathcal O_L)_{\pfd}
\]
is $p$-completely faithfully flat. Thus $g$ is an affine atlas.

For each $q$, all four coordinate rings in the displayed pullback
are perfectoid. The projection to $k$ is surjective, so $k$ is
idempotent over the pullback ring by \cref{prop:tensor,prop:quotients}.
The completed tensor product of $k$ with
$\Cont(\operatorname{Gal}(K_\infty/K)^q,\mathcal O_L)$ over the
pullback ring is $\Cont(\operatorname{Gal}(K_\infty/K)^q,k)$:
the ordinary pushout is this quotient, which is already perfect,
and \cref{prop:tensor} computes its universal perfectoid algebra.
Thus the implication \textup{(iii)} $\Rightarrow$ \textup{(v)} in
\cref{thm:abstractnisnevich} gives
\eqref{eq:abstractcoefficients} in every degree. Taking
the limit gives
\eqref{eq:dvrqcpullback}.
\end{proof}

Assume now $\operatorname{Gal}(K_\infty/K)\cong\Z_p$, choose a topological generator $\gamma$,
and normalize the valuation by $v(\pi_K)=1$. The category
\[
 \Mod_{\mathcal O_K/p}(\QC(h_{\mathcal O_K}))
 \cong\ilim_{[q]\in\Delta}\Mod_{\left(\Cont(\operatorname{Gal}(K_\infty/K)^q,\mathcal O_L)\times_{\Cont(\operatorname{Gal}(K_\infty/K)^q,k)}k\right)/p}
\]
has the $t$-structure detected by pullback to $\Mod_{\mathcal O_L/p}$.
Here $\mathcal O_K/p$ denotes the commutative algebra object
induced by $\mathcal O_K\to\mathcal O_K/p$, and global sections
on this module category take values in $\Mod_{\mathcal O_K/p}$.
We write $\pi_jF$ for its homotopy objects.

\begin{lemma}[Global sections on $h_{\mathcal O_K}$ as a fiber]\label[lemma]{lem:dvrsections}
An object of $\QC(h_{\mathcal O_K})$ is a triple $(\mathcal E,N,\alpha)$, where
$\mathcal E\in\ModComp{\mathcal O_L}$ has continuous semilinear $\underline{\Z_p}$-action
and $N\in\Mod_k$. Put $E=\Lambda_{\mathcal O_L}\mathcal E$. The map
$\alpha:E\ct_{\mathcal O_L}k\cong N$ is an equivariant isomorphism for the
trivial action on $N$. For the corresponding object $F$,
\begin{equation}\label{eq:dvrsections}
 \Gamma(h_{\mathcal O_K},F)=\fib(d_F:E\longrightarrow\mathfrak m_{\mathcal O_L} \otimes_{\mathcal O_L}E).
\end{equation}
The map $d_F$ is $\mathcal O_K$-linear and is determined by
$\gamma-1$ together with $\alpha$.
If $E=M$ is discrete, the target is discrete and
\begin{equation}\label{eq:dvrleibniz}
 \iota d_F(x)=\gamma(x)-x,\qquad
 d_F(ax)=\gamma(a)d_F(x)+(\gamma(a)-a)\otimes x.
\end{equation}
Here $a\in \mathcal O_L$, $x\in M$, and
$\iota:\mathfrak m_{\mathcal O_L} \otimes_{\mathcal O_L}M\to M$ is multiplication.
The same formulas hold for objects of $\Mod_{\mathcal O_K/p}(\QC(h_{\mathcal O_K}))$.
\end{lemma}
\begin{proof}
Equation \eqref{eq:dvrqcpullback} gives the triples and
\[
 \Gamma(h_{\mathcal O_K},F)=E^{h\underline{\Z_p}}\times_{N^{h\underline{\Z_p}}}N.
\]
Tensoring $\mathfrak m_{\mathcal O_L} \to \mathcal O_L\to k$ with $E$ identifies
$\fib(E\to N)$ with $\mathfrak m_{\mathcal O_L} \otimes_{\mathcal O_L}E$.
Both $E$ and $E\otimes_{\mathcal O_L}k$ are $p$-complete, hence so is
$\mathfrak m_{\mathcal O_L} \otimes_{\mathcal O_L}E$.
The trivialization of the action on $N$ supplied by $\alpha$
gives a nullhomotopy of $E\xrightarrow{\gamma-1}E\to N$,
hence a lift $d_F:E\to\mathfrak m_{\mathcal O_L} \otimes_{\mathcal O_L}E$ of $\gamma-1$.
Applying \cref{lem:procyclic} to $E$ and $N$ identifies the
displayed pullback with $\fib(d_F)$.
Flatness of $\mathfrak m_{\mathcal O_L}$ gives discreteness for $E=M$. The identity
\[
 (\gamma-1)(ax)=\gamma(a)(\gamma-1)x+(\gamma(a)-a)x
\]
and the $k$-linear nullhomotopy specified by $\alpha$ give
\eqref{eq:dvrleibniz}. Forming $\mathcal O_K/p$-module objects
preserves the categorical pullback, proving the formulas with $\mathcal O_K/p$ coefficients.
\end{proof}

\begin{lemma}[Existence of $a$ with $0<v(a)<c<v(\gamma(a)-a)$]\label[lemma]{lem:smallvaluation}
For every real $c>0$, there exists $a\in\mathfrak m_{\mathcal O_L}$ such that
\[
 0<v(a)<c<v(\gamma(a)-a).
\]
\end{lemma}
\begin{proof}
In the layer $K_r/K$ of degree $p^r$, choose a uniformizer $\pi$.
Write $\delta=v(\pi)=p^{-r}$ and choose $r$ large enough that
$N=\lfloor c/\delta\rfloor\ge p+2$.
The Galois $p$-group acts on $(\pi)/(\pi^2)$ through a character
with values in $k^\times$, which has no $p$-torsion. Thus
$\gamma(\pi)\equiv\pi\bmod\pi^2$. Modulo $\pi^2$ each element of
$\mathcal O_{K_r}$ is $u_0+u_1\pi$ with $u_0,u_1\in\mathcal O_K$,
so $\gamma$ acts trivially on $\mathcal O_{K_r}/\pi^2$.
The binomial formula gives $\gamma(\pi)^p\equiv\pi^p\bmod\pi^{p+2}$.
Consequently $(\gamma-1)(\pi^pu)\in(\pi^{p+2})$ for all
$u\in\mathcal O_{K_r}$.

On the $\mathcal O_K$-module $(\pi^p)/(\pi^{N+1})$, the image of
$\gamma-1$ lies in $(\pi^{p+2})/(\pi^{N+1})$.
Each successive quotient $(\pi^i)/(\pi^{i+1})$ has
$\mathcal O_K$-length one. The kernel therefore has length at
least two. Choose a class in the kernel outside
$(\pi^N)/(\pi^{N+1})$ and lift it to $a\in(\pi^p)$. Then
\[
 0<v(a)<N\delta\le c<(N+1)\delta\le v(\gamma(a)-a).
\]
\end{proof}

\begin{proposition}[Global sections detect nonzero discrete $\mathcal O_K/p$-modules on $h_{\mathcal O_K}$]\label[proposition]{prop:dvrheart}
For $0\ne F\in\Mod_{\mathcal O_K/p}(\QC(h_{\mathcal O_K}))^\heartsuit$, one has
$\pi_0\Gamma(h_{\mathcal O_K},F)\ne0$.
\end{proposition}
\begin{proof}
Let $M$ be the pullback of $F$ to $\mathcal O_L/p$, and let
$d:M\to\mathfrak m_{\mathcal O_L} \otimes_{\mathcal O_L}M$ be the map of
\cref{lem:dvrsections}. Define
\[
 M[\mathfrak m_{\mathcal O_L}]=\{x\in M:\mathfrak m_{\mathcal O_L} x=0\},\qquad
 K_M=\ker(\mathfrak m_{\mathcal O_L} \otimes_{\mathcal O_L}M\to M).
\]
The fiber sequence $\mathfrak m_{\mathcal O_L} \to \mathcal O_L\to k$ gives
$K_M=\pi_1(k\otimes_{\mathcal O_L}M)$ and $\mathfrak m_{\mathcal O_L} K_M=0$.
If $M=M[\mathfrak m_{\mathcal O_L}]$, then
$\mathfrak m_{\mathcal O_L} \otimes_{\mathcal O_L}M=(\mathfrak m_{\mathcal O_L} /\mathfrak m_{\mathcal O_L}^2)\otimes_kM=0$,
so $\ker d=M\ne0$.

Otherwise the smooth $\underline{\Z_p}$-action on $M/M[\mathfrak m_{\mathcal O_L}]$ makes
$\gamma-1$ locally nilpotent. Indeed an element fixed by
$\gamma^{p^r}$ is killed by $(\gamma-1)^{p^r}$.
Choose $x\notin M[\mathfrak m_{\mathcal O_L}]$ with
$(\gamma-1)x\in M[\mathfrak m_{\mathcal O_L}]$. Equation \eqref{eq:dvrleibniz}
gives $\mathfrak m_{\mathcal O_L} d(x)\subset K_M$; since
$\mathfrak m_{\mathcal O_L}^2=\mathfrak m_{\mathcal O_L}$ and $\mathfrak m_{\mathcal O_L} K_M=0$, it follows
that $\mathfrak m_{\mathcal O_L} d(x)=0$.

The ideal $J=\operatorname{Ann}_{\mathcal O_L}(x)$ contains $p$, is proper,
and is strictly smaller than $\mathfrak m_{\mathcal O_L}$. Set
$c=\inf\{v(b):0\ne b\in J\}>0$. Then
$\mathfrak m_{\mathcal O_L} J=\{b\in \mathcal O_L:v(b)>c\}$.
Choose $a$ as in \cref{lem:smallvaluation}. The inequality
$v(a)<c$ gives $ax\ne0$. In
\[
 d(ax)=\gamma(a)d(x)+(\gamma(a)-a)\otimes x
\]
the first term is zero because $\mathfrak m_{\mathcal O_L} d(x)=0$; the second
is zero because $\gamma(a)-a\in\mathfrak m_{\mathcal O_L} J$ and $Jx=0$.
Thus $0\ne ax\in\ker d=\pi_0\Gamma(h_{\mathcal O_K},F)$.
\end{proof}

\begin{theorem}[$p$-adic $0$-affineness of $i_!h_{\mathcal O_K}$ from a totally ramified perfectoid tower]\label[theorem]{thm:dvrzero}
Suppose $K_\infty/K$ is totally ramified with group $\Z_p$ and
perfectoid completion. Then $i_!h_{\mathcal O_K}$ is $p$-adically $0$-affine.
The map $\Gamma(h_{\mathcal O_K},\mathcal O)\to \mathcal O_L$ is descendable, and the
tensor square of its fiber map in
$\ModComp{\Gamma(h_{\mathcal O_K},\mathcal O)}$ is null.
For every $F\in\Mod_{\mathcal O_K/p}(\QC(h_{\mathcal O_K}))$ and $j\in\Z$,
\begin{equation}\label{eq:dvrhomotopydetection}
 \pi_j\Gamma(h_{\mathcal O_K},F)=0\quad\Longrightarrow\quad\pi_jF=0.
\end{equation}
\end{theorem}
\begin{proof}
On $\Mod_{\mathcal O_K/p}(\QC(h_{\mathcal O_K}))$, the two functors $F\mapsto E$ and
$F\mapsto\mathfrak m_{\mathcal O_L} \otimes_{\mathcal O_L}E$ in \eqref{eq:dvrsections}
are $t$-exact. Their fiber gives, for every $j\in\Z$, an exact sequence
\[
 0\to\pi_{-1}\Gamma(h_{\mathcal O_K},\pi_{j+1}F)
   \to\pi_j\Gamma(h_{\mathcal O_K},F)
   \to\pi_0\Gamma(h_{\mathcal O_K},\pi_jF)\to0.
\]
By \cref{prop:dvrheart}, the rightmost term detects whether
$\pi_jF$ vanishes. This proves \eqref{eq:dvrhomotopydetection}
and conservativity on $\Mod_{\mathcal O_K/p}(\QC(h_{\mathcal O_K}))$.

For $F\in\QC(h_{\mathcal O_K})$, write $F/p=F\otimes_{\Z_p}\F_p$,
regarded as an object of $\Mod_{\mathcal O_K/p}(\QC(h_{\mathcal O_K}))$. Formula \eqref{eq:dvrsections}
commutes with reduction modulo $p$, so
\[
 \Gamma(h_{\mathcal O_K},F/p)\cong\Gamma(h_{\mathcal O_K},F)\otimes_{\Z_p}\F_p.
\]
Consequently $\Gamma(h_{\mathcal O_K},F)=0$ implies $F/p=0$, and then $F=0$
by $p$-completeness, which can be checked after pullback to $\mathcal O_L$.
Equation \eqref{eq:dvrsections} also shows that
$\Gamma(h_{\mathcal O_K},-):\QC(h_{\mathcal O_K})\to\ModComp{\Z_p}$ preserves colimits
and gives the projection formula
\[
 \Gamma(h_{\mathcal O_K},F\ct_{\Z_p}M)
   \cong\Gamma(h_{\mathcal O_K},F)\ct_{\Z_p}M
 \qquad(M\in\ModComp{\Z_p}).
\]
Monadicity applied to pullback and global sections gives a symmetric
monoidal isomorphism
\[
 \QC(h_{\mathcal O_K})
 \cong \ModComp{\Gamma(h_{\mathcal O_K},\mathcal O)}.
\]

Put $X=h_{\mathcal O_K}$ and
$A=\Gamma(X,\mathcal O)=\Hom_{\QC(X)}(\mathcal O_X,\mathcal O_X)$.
Evaluating the natural fiber sequence of exact functors in
\cref{lem:dvrsections} at $\mathcal O_X$ gives a fiber sequence of
$A$-modules
\[
 \mathfrak m_{\mathcal O_L}[-1]\longrightarrow A\longrightarrow\mathcal O_L.
\]
Indeed, evaluation gives each term the action of the endomorphism
spectrum of $\mathcal O_X$. On the functors $F\mapsto E$ and
$F\mapsto\mathfrak m_{\mathcal O_L}\otimes_{\mathcal O_L}E$ this
action factors through $A\to\mathcal O_L$ by pullback to the atlas.
Tensoring the fiber map over $A$ with either outer term therefore
gives a null map. The assertion on tensor powers in fiber sequences in
\cref{prop:abstracttensorpowers} gives a null tensor square
over $\Gamma(h_{\mathcal O_K},\mathcal O)$ and proves descendability.
The symmetric monoidal identification just proved identifies
the atlas algebra $g_*\mathcal O_{h_{\mathcal O_L}}$ with $\mathcal O_L$, and
its nerve with $\mathcal O_L^{\ct_{\Gamma(h_{\mathcal O_K},\mathcal O)}(q+1)}$.
By \cref{lem:extendperfectoidatlas}, $\Spf{\mathcal O_L}\to i_!h_{\mathcal O_K}$ is an
affine atlas with this nerve. Equation~\eqref{eq:extensionfunctions}
and \cref{prop:zeroaffineatlas} prove that $i_!h_{\mathcal O_K}$ is
$p$-adically $0$-affine.
\end{proof}

\begin{corollary}[Cyclotomic formula for global sections of $h_{\Z_p}$]\label[corollary]{cor:zpzero}
The stack $i_!h_{\Z_p}$ is $p$-adically $0$-affine.
Let $L$ be the completion of the cyclotomic $\Z_p$-extension of $\Q_p$.
Then
\[
 \Gamma(h_{\Z_p},\mathcal O)
      =\mathcal O_L^{h\underline{\Z_p}}\times_{\F_p^{h\underline{\Z_p}}}\F_p.
\]
\end{corollary}
\begin{proof}
Let $\Delta\subset\Z_p^\times$ be the finite torsion subgroup
and take $K_\infty=\Q_p(\mu_{p^\infty})^\Delta$.
This is totally ramified with Galois group $\Z_p$.
For compatible primitive roots $\zeta_{p^m}$, the elements
$\tau_m=\prod_{\delta\in\Delta}(\zeta_{p^m}^{\delta}-1)$
are uniformizers of its sufficiently large finite layers,
whose integer rings are $\Z_p[\tau_m]$.
The congruences $\tau_{m+1}^p\equiv\tau_m\pmod p$ make
Frobenius on $\mathcal O_L/p$ surjective. Normalize the valuation by
$v(p)=1$. In a layer of degree $p^r$, with $r\geq1$, its
uniformizer $\tau_m$ has valuation $p^{-r}$, so
$\varpi=\tau_m^{p^{r-1}}$ satisfies $(\varpi^p)=(p)$ in $\mathcal O_L$.
Corollary~\ref{lem:valuationfrobeniuscriterion} makes $\mathcal O_L$ perfectoid. Apply
\cref{thm:dvrzero,lem:dvrsections} to the structure sheaf.
\end{proof}

\subsection{Completed tensor products}

\begin{theorem}[Completed tensor products]\label[theorem]{thm:generaltensor}
For connective $p$-complete rings in a diagram
$R_1\leftarrow R_0\to R_2$, the canonical map
\[
 \Gamma(h_{R_1},\mathcal O)\ct_{\Gamma(h_{R_0},\mathcal O)}\Gamma(h_{R_2},\mathcal O)
       \longrightarrow \Gamma(h_{R_1\ct_{R_0}R_2},\mathcal O)
\]
is an isomorphism.
\end{theorem}
\noindent Over a perfectoid base, this is Bhatt--Scholze \cite[Proposition~8.13]{BS}; see also Bhatt \cite[Theorem~4.4.5]{Bhatt2025}.

\begin{proof}
By \cref{lem:perfectoidization-reduction}, it suffices to treat discrete
$\Z_p$-algebras $R_i$. The case over a perfectoid base is
\cref{prop:relativetensor}.
Put
$Y=h_{\Z_p}$. For each such algebra $R$, the assignments
\[
 h_T\longmapsto
 \Gamma(h_{R\ct_{\Z_p}T},\mathcal O),
 \qquad T\in\mathrm{PerfAlg}_{\Z_p},
\]
form a commutative algebra in $\QC(Y)$ by the case over a perfectoid
base. That case also computes their pushouts on every perfectoid
test. By \cref{cor:zpzero} and \eqref{eq:extensionfunctions},
global sections identify $\QC(Y)$
symmetric monoidally with $\ModComp{\Gamma(Y,\mathcal O)}$
and preserve these pushouts. This proves the general formula.
\end{proof}

\begin{corollary}[Surjections on $\pi_0$ induce idempotent algebras of functions on perfectoidization]\label[corollary]{cor:idempotentfunctions}
Let $R\to S$ be a map of connective $p$-complete rings inducing
a surjection on $\pi_0$. Then
\begin{equation}\label{eq:idempotentfunctions}
 \Gamma(h_{S},\mathcal O)
       \ct_{\Gamma(h_{R},\mathcal O)}
       \Gamma(h_{S},\mathcal O)
 \cong\Gamma(h_{S},\mathcal O).
\end{equation}
Restriction of scalars along
$\Gamma(h_{R},\mathcal O)\to
\Gamma(h_{S},\mathcal O)$ is fully faithful.
\end{corollary}
\begin{proof}
A surjection on $\pi_0$ makes maps from $S$ to a discrete
perfectoid ring a subspace of the maps from $R$. Hence
$h_{S\ct_RS}\cong h_{S}$.
Applying \cref{thm:generaltensor} to
$S\leftarrow R\to S$ gives \eqref{eq:idempotentfunctions}, and the
extension--restriction counit is an isomorphism.
\end{proof}

\subsection{Proof of \texorpdfstring{$p$}{p}-adic \texorpdfstring{$0$}{0}-affineness by adjoining compatible \texorpdfstring{$p$}{p}-power roots}
\begin{theorem}[$p$-adic $0$-affineness of $i_!h_{R}$ when Frobenius is finite]\label[theorem]{thm:ffinite}\label[theorem]{thm:strong}
Let $R$ be a connective $p$-complete $E_\infty$-$\Z_p$-algebra and
let $D=(\pi_0R)_{\mathrm{red}}$. If $D/p$ is finite as a module over
$(D/p)^p$, then $i_!h_{R}$ is $p$-adically $0$-affine.
In particular, finiteness of $(\pi_0R)/p$ over its Frobenius image suffices.
\end{theorem}
\noindent For algebras topologically of finite type over a perfectoid ring, see Bhatt \cite[Proposition~4.6.2 and Theorem~4.6.3]{Bhatt2025}.

\begin{proof}
Put $X=h_{R}$ and $Y=h_{\Z_p}$. Every
perfectoid ring is discrete, reduced and $p$-adically complete, so
$X=h_D$. Choose $a_1,\ldots,a_r\in D$ whose reductions generate
$D/p$ as an algebra over $(D/p)^p$.

Let $h_P\to Y$ be the cyclotomic atlas of \cref{cor:zpzero}, and
put $E=D\otimes_{\Z_p}^{\mathrm{ord}}P$. On perfectoid tests,
$X\times_Y h_P=h_E$. To construct an affine atlas of $h_E$, put
\[
 Q=P\langle x_1,\ldots,x_r\rangle,\qquad
 Q_\infty=P\langle x_1^{1/p^\infty},\ldots,x_r^{1/p^\infty}\rangle,
\]
with $x_i\mapsto a_i$ in $\widehat E_p$. Write $E_\infty$ for the
ordinary $E$-algebra adjoining compatible $p$-power roots of every $a_i$.
Frobenius is surjective on $E_\infty/p$: its image contains $P/p$,
the image of $(D/p)^p$, and every adjoined root as well as each $a_i$.
Since $D$ is reduced, $D[p^\infty]=D[p]$.
The algebra $E_\infty$ is flat over $D$: $P$ is flat over
$\Z_p$, and each successive adjunction is defined by a monic
polynomial. Hence $E_\infty[p^\infty]=E_\infty[p]$.
This boundedness of $p$-power torsion gives
$\widehat{E_\infty}_p/p=E_\infty/p$.
Thus \cref{lem:semiperfectquotient} gives a perfectoid ring $T$
representing
\[
 h_{E_\infty}=h_E\times_{h_Q}h_{Q_\infty}.
\]
Over a perfectoid test of $h_E$, this map adjoins compatible roots
of the images of $a_1,\ldots,a_r$ and applies perfectoidization.
Successive applications of \cref{lem:deltaperfect} to the corresponding
linear polynomials show that $h_T\to h_E$ is an affine atlas.
Its composite with the pullback $h_E\to X$ of the cyclotomic atlas
is an affine atlas of $X$.

Write $A=\Gamma(X,\mathcal O)$ and $C=\Gamma(Y,\mathcal O)$.
By \cref{thm:generaltensor}, the ring map of the composite atlas
factors as
\[
 A\longrightarrow A\ct_C P=\Gamma(h_E,\mathcal O)
   \longrightarrow
   \Gamma(h_E,\mathcal O)\ct_{\Gamma(h_Q,\mathcal O)}Q_\infty=T.
\]
The first arrow is a base change of the descendable map $C\to P$
of \cref{thm:dvrzero}. The second is a base change of the
descendable map $\Gamma(h_Q,\mathcal O)\to Q_\infty$: by
\cref{thm:prismaticcomparison}, this is the perfected prismatic
map of \cref{thm:prismaticroots} extended along $W(P^\flat)\to P$.
Thus $A\to T$ is descendable. For each $q\ge0$, the \v Cech term
of $h_T\to X$ is represented by a perfectoid ring, and
\cref{thm:generaltensor} identifies its coordinate ring with
$T^{\ct_A(q+1)}$. Now \cref{lem:extendperfectoidatlas,prop:zeroaffineatlas}
and \eqref{eq:extensionfunctions} give the assertion. The final
sufficient condition follows because $D/p$ is a quotient of $(\pi_0R)/p$.
\end{proof}

\begin{corollary}[$p$-adic $0$-affineness of $i_!h_{R}$ for algebras topologically of finite type over complete discrete valuation rings]\label[corollary]{cor:alldvr}
Let $\mathcal O_K$ be a complete discrete valuation ring of mixed
characteristic $(0,p)$ with perfect residue field. Let $R$ be a
$p$-adically complete $\mathcal O_K$-algebra topologically of
finite type. Then $i_!h_{R}$ is $p$-adically $0$-affine.
\end{corollary}
\noindent This case is stated in Bhatt \cite[Remark~4.6.6]{Bhatt2025}.

\begin{proof}
Choose a uniformizer $\pi$ of $\mathcal O_K$.
The maximal ideal $(\bar\pi)$ of $\mathcal O_K/p$ has nilpotence exponent
$e=v_K(p)$. For $p^n\geq e$, reduction identifies the subring
$(\mathcal O_K/p)^{p^n}$ with $k$: Frobenius kills the maximal ideal, and its
map on $k$ is an isomorphism. Successive division by $\bar\pi$
shows that $1,\bar\pi,\ldots,\bar\pi^{e-1}$ generate $\mathcal O_K/p$ over
$(\mathcal O_K/p)^{p^n}$. Hence $\mathcal O_K/p$ is finite over $(\mathcal O_K/p)^p$. Finitely generated algebras and their quotients preserve
this property: if a ring is generated over its Frobenius subring
by finitely many elements, the monomials with exponents less than
$p$ generate it as a module. Thus $R/p$ is finite over $(R/p)^p$,
and \cref{thm:ffinite} applies.
\end{proof}

\subsection{Recognition of perfectoid formal affines}

\begin{proposition}[Perfectoidness of complete functions on a stack with a perfectoid atlas]\label[proposition]{prop:perfectoidstackfunctions}
Let $X$ be a stack on $\mathscr A_p$ with a perfectoid atlas,
and suppose that
$\Gamma(X,-):\QC(X)\to\ModComp{\mathbb Z_p}$ preserves colimits.
If $\Gamma(X,\mathcal O)$ is connective, it is a discrete perfectoid ring.

More generally, let $F$ be a sheaf of spaces on
$\mathscr P_p$ with connective
$\Gamma(F,\mathcal O)$. Let $h_P\to h_{\Z_p}$
be the cyclotomic atlas of \cref{cor:zpzero}.
For $h_T$ equal to $h_P$ or to
$h_P\times_{h_{\Z_p}}h_P$, consider the canonical map
\begin{equation}\label{eq:cyclotomicstackbasechange}
 \Gamma(F,\mathcal O)\ct_{\Gamma(h_{\Z_p},\mathcal O)}T
 \longrightarrow
 \Gamma\!\left(F\times_{h_{\Z_p}}h_T,\mathcal O\right).
\end{equation}
If both maps are isomorphisms, then $\Gamma(F,\mathcal O)$ is a
discrete perfectoid ring and
\[
 \Gamma(F,\mathcal O)\longrightarrow
 \Gamma(F,\mathcal O)\ct_{\Gamma(h_{\Z_p},\mathcal O)}P
\]
is $p$-completely faithfully flat. Both maps in
\eqref{eq:cyclotomicstackbasechange} are isomorphisms whenever
$\Gamma(F,-):\QC(F)\to\ModComp{\Z_p}$ preserves colimits.
\end{proposition}
\begin{proof}
Put $F=i^*X$.  The perfectoid atlas and
\eqref{eq:extensionfunctions} identify the complete coefficient
categories and global sections of $F$ and $X$.  It suffices to
prove the general assertions for $F$; their last assertion
then supplies the two required base-change isomorphisms.

In the proof write $A=\Gamma(F,\mathcal O)$,
$Y=h_{\Z_p}$ and $C=\Gamma(Y,\mathcal O)$.
The description of $A$ as a limit over all perfectoid ring tests
mapping to $F$ gives $\pi_i A=0$ for $i>0$. Thus $A$ is discrete,
and $A[p^\infty]=A[p]$ by \cref{lem:witt} applied to the terms
of the ordinary limit.

We prove that $A\to A\ct_C P$ is $p$-completely faithfully flat.
For a discrete $A/p$-module $M$, regard $M$ as a $C$-module and
use $\QC(Y)\cong\ModComp{C}$ to obtain
$\mathcal M\in\Mod_{\F_p}(\QC(Y))$ with $\Gamma(Y,\mathcal M)\cong M$.
Equation~\eqref{eq:dvrhomotopydetection} gives
$\pi_i\mathcal M=0$ for $i\ne0$. On the flat atlas of $Y$ the
pullback of $\mathcal M$ is therefore discrete. Its module of
sections is $M\ct_C P\cong M\ct_A(A\ct_C P)$.
Apply \cref{lem:adicflatness}. Scalar extension is conservative
by base change of the descendable map $C\to P$ of \cref{thm:dvrzero}.

Consequently $A\ct_C P$ and its tensor square over $A$ are
$p$-completely flat over $A$ and discrete by \cref{lem:flatdiscrete}.
For each of the two representables $h_T$ on $\mathscr P_p$ in
\eqref{eq:cyclotomicstackbasechange}, $T$ is perfectoid by
\cref{thm:dvrzero}. The right side of that comparison is a
limit of perfectoid $T$-algebras. Its left side is respectively
$A\ct_C P$ or $(A\ct_C P)\ct_A(A\ct_C P)$.
Lemma~\ref{lem:connectiveperfectoidlimit} therefore makes both rings perfectoid. Theorem~\ref{lem:perfectoidcechdescent}
now applies to $A\to A\ct_C P$.

For the last assertion write $f:F\to Y$. For each of the two affine maps
$h_T\to Y$, the right side of \eqref{eq:cyclotomicstackbasechange}
is $\Gamma(F,f^*T)$, where $T$ corresponds under
$\QC(Y)\cong\ModComp{C}$ to the direct image of $\mathcal O_{h_T}$. For $N\in\ModComp{C}$
the natural map
\[
 A\ct_C N\longrightarrow\Gamma(F,f^*N)
\]
is an isomorphism for $N=C$. If $\Gamma(F,-)$ preserves colimits,
both sides preserve colimits in $N$. Since $C$ generates
$\ModComp{C}$ under colimits and shifts, the map is an
isomorphism for all $N$.
\end{proof}

\begin{corollary}[A connective ring of complete functions gives a perfectoid formal affine]
\label[corollary]{input:connectivereconstruction}
Let $R$ be a connective $p$-complete ring and suppose that
\[
 A=\Gamma(h_R,\mathcal O)
\]
is connective.  Then $A$ is a discrete perfectoid ring,
$h_R\cong h_A$ on $\mathscr P_p$, and
\[
 (\Spf{R})^{\mathrm{pfd}}\cong\Spf A.
\]
This last object is a perfectoid formal scheme on the affine test site.  For every perfectoid ring $T$,
\[
 \Map_{\CAlg}(A,T)\cong\Map_{\CAlg}(R,T).
\]
On the auxiliary site of all complete algebras one also
has $i_!h_R\cong\Spf{A}$.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:generaltensor} gives the two cyclotomic
base-change isomorphisms
\eqref{eq:cyclotomicstackbasechange} for $F=h_R$.
Proposition~\ref{prop:perfectoidstackfunctions} makes $A$
perfectoid.  Formula~\eqref{eq:perfectoidfunctions} then
makes $A$ the initial perfectoid $R$-algebra, giving
$h_R\cong h_A$ and the displayed mapping property.
Lemma~\ref{lem:perfectoidrealizationrepresentable} gives the
perfectoid formal scheme, and the definition of $i_!$
gives the auxiliary assertion.
\end{proof}
\noindent The assertion for $h_{R}$ is also
\cite[Corollary 4.2]{SuppliedCyclotomic}.

\begin{theorem}[A criterion giving a perfectoid formal affine]
\label[theorem]{thm:perfectoidstackrepresentation}
Let $\Spf{B}\to X$ be a perfectoid atlas on
$\mathscr A_p$, and suppose $A=\Gamma(X,\mathcal O)$ is
connective.  The auxiliary sheaf $X$ is represented by
$\Spf{A}$ with $A$ perfectoid if and only if
\begin{enumerate}
\item $A\to B$ is $p$-completely faithfully flat;
\item the canonical map
\[
 B\ct_A B\longrightarrow
 \Gamma(\Spf{B}\times_X\Spf{B},\mathcal O)
\]
is an isomorphism.
\end{enumerate}
Whenever these conditions hold, the realization is
the perfectoid formal scheme
\[
 X^{\mathrm{pfd}}\cong\Spf A.
\]
If $X$ is $p$-adically $0$-affine for the complete coefficient
category on $\mathscr A_p$, condition \textup{(2)} holds and
extension of scalars along $A\to B$ is conservative.  In
that case the two conditions are equivalent to $t$-exactness
of $\ModComp A\to\QC(X)$.
The $t$-structures here are the torsion $t$-structures; the one
on $\QC(X)$ is detected by pullback to the perfectoid atlas.
\end{theorem}
\begin{proof}
The rings of the atlas nerve are discrete, so their limit
$A$ has no homotopy groups in degrees greater than zero.
Connectivity makes it discrete.  Under \textup{(2)}, the
two nerves of $\Spf{B}$ over $X$ and over
$\Spf{A}$ agree: every higher term is an iterated
pullback of their common first intersection over
$\Spf{B}$.  Under \textup{(1)} the second nerve
presents $\Spf{A}$ on $\mathscr A_p$, and the first
presents $X$.  Perfectoid descent
\cref{lem:perfectoidcechdescent} makes $A$ perfectoid.
Conversely, an isomorphism $X\cong\Spf{A}$ identifies
the atlas and its first intersection with the indicated
faithfully flat map and tensor square.  This proves the
criterion on auxiliary test sheaves.  Applying
\cref{lem:perfectoidrealizationrepresentable} proves the
asserted representability.

If $X$ is $p$-adically $0$-affine, its atlas algebra
corresponds to $B\in\CAlg(\ModComp A)$.  Affine base change
identifies its pullback to the atlas with $B\ct_A B$,
proving \textup{(2)}.  Extension to $B$ is the composite of
the coefficient isomorphism $\ModComp A\cong\QC(X)$
and the conservative pullback to the atlas.  This pullback
detects both halves of the $t$-structure by flat descent.
Consequently $t$-exactness of the coefficient isomorphism is
equivalent to $p$-complete flatness of $A\to B$; its
conservativity supplies faithfulness.
\end{proof}

\begin{corollary}[A cyclotomic test for a perfectoid formal affine]
\label[corollary]{cor:cyclotomicstackrecognition}
Let $h_P\to h_{\mathbb Z_p}$ be the cyclotomic atlas of
\cref{cor:zpzero}.  Let $F$ be a sheaf on $\mathscr P_p$
with connective $\Gamma(F,\mathcal O)$.  Then $F$ is
represented by a perfectoid ring if and only if
$F\times_{h_{\mathbb Z_p}}h_P$ is represented by a
perfectoid ring.  In that case, with
$A=\Gamma(F,\mathcal O)$,
\[
 F\cong h_A,\qquad
 \operatorname{Real}_{\mathrm{perf}}(F)\cong\Spf A.
\]
\end{corollary}
\begin{proof}
Write $Y=h_{\Z_p}$ and $A=\Gamma(F,\mathcal O)$.
If $F$ is represented by a perfectoid ring, the assertion about its pullback
is part of the definition of the atlas $h_P\to Y$.
Conversely, write $F\times_Y h_P=h_B$ with $B$ perfectoid,
and put $C=\Gamma(Y,\mathcal O)$. The \v Cech terms of $h_P\to Y$
have rings $P^q=P^{\ct_C(q+1)}$ by \cref{thm:dvrzero}.
The pullback of $F$ to each term is affine with ring
$B\ct_P P^q$, using any vertex $h_{P^q}\to h_P$.
These rings with their pullback maps define an algebra
$\mathcal B\in\CAlg(\QC(Y))$ by faithfully flat descent.
Taking the limit over the nerve gives
$\Gamma(Y,\mathcal B)\cong\Gamma(F,\mathcal O)=A$.
Under $\QC(Y)\cong\ModComp{C}$, pullback of $\mathcal B$ to
$h_{P^q}$ is therefore represented by $A\ct_C P^q$.
This proves the two comparisons in \eqref{eq:cyclotomicstackbasechange}.

By \cref{prop:perfectoidstackfunctions}, $A$ is perfectoid and
$A\to B\cong A\ct_C P$ is $p$-completely faithfully flat. Moreover,
$h_B\times_F h_B$ has coordinate ring
$A\ct_C P^1\cong B\ct_A B$. The \v Cech nerve of $h_B\to F$
therefore also presents $h_A$.
Lemma~\ref{lem:perfectoidrealizationrepresentable} gives the stated realization.
\end{proof}

\begin{corollary}\label[corollary]{cor:finiteperfectoidstackatlas}
Let $X$ be a $p$-adically $0$-affine sheaf on $\mathscr A_p$
and suppose $A=\Gamma(X,\mathcal O)$ is connective.  Suppose
it has a perfectoid atlas $u:\Spf{B}\to X$ for which
$u_*\mathcal O_{\Spf{B}}$ is a filtered colimit of finite
locally free $\mathcal O_X$-modules in $\QC(X)$.
Then $A$ is perfectoid, $X\cong\Spf{A}$, and
\[
 X^{\mathrm{pfd}}\cong\Spf A.
\]
This applies in particular when the atlas is finite locally
free.
\end{corollary}
\begin{proof}
Put $A=\Gamma(X,\mathcal O)$. By \cref{thm:perfectoidstackrepresentation}
it suffices to prove
that $B$ is $p$-completely flat over $A$. Global sections identify
$B$ with the indicated filtered colimit in $\ModComp{A}$. We prove
that for each finite locally free $\mathcal E$ on $X$, the
$A$-module $\Gamma(X,\mathcal E)$ is $p$-completely flat.
It is dualizable, so its reduction along $A\to A/p$ is perfect.

Let $k$ be a residue field of $A/p$. Conservativity of extension
to $B$ makes $B\otimes_A k$ nonzero. This algebra is connective,
so $\pi_0(B\otimes_A k)$ has a residue field $k'$. Pulling
$\mathcal E$ back along $\Spf{k'}\to\Spf{B}\to X$ gives the
discrete vector space $\Gamma(X,\mathcal E)\otimes_A k'$.
Faithful flatness of $k\to k'$ gives discreteness of
$\Gamma(X,\mathcal E)\otimes_A k$.

For the residue-field criterion, localize the perfect module over
$A/p$ at any prime. A nonzero perfect module over a local ring is
bounded below and its lowest nonzero homotopy group is finitely
presented: mapping to discrete modules shifted to that degree
commutes with filtered colimits by compactness. Nakayama's lemma
shows that this lowest group survives in the residue fiber.
A discrete residue fiber therefore makes the localized module
connective. Lift a basis of the fiber to degree zero. The induced
map from a finite free module has perfect cofiber with zero
residue fiber, hence is an isomorphism. Thus the reduction of
$\Gamma(X,\mathcal E)$ over $A/p$ is finite projective.
Reduction preserves filtered colimits, so $B\otimes_A(A/p)$ is
flat and discrete. Apply \cref{lem:adicflatness}.
Lemma~\ref{lem:perfectoidrealizationrepresentable} gives the stated realization.
\end{proof}

\begin{remark}
On the auxiliary site $\mathscr A_p$, let $k=\F_p$ and let $G$ be a cyclic group of prime order $\ell\ne p$.
The stack $B\underline G$ over $\Spf{k}$ has the finite \etale
perfectoid atlas $\Spf{k}\to B\underline G$; its first intersection
is $\Spf{k^G}$. Its derived $p$-complete coefficients are $k$-modules with
$G$-action. The regular representation is a compact generator
and is dualizable. The constants in the atlas algebra $k^G$ split
off by averaging, so the atlas algebra is descendable.
Averaging over $G$ splits the invariants
functor off the forgetful functor, so global sections preserve
colimits and $\Gamma(B\underline G,\mathcal O)\cong k$.
The trivial torsor over $k$ has automorphism group $G$, whereas
$\Spf{k}$ has a single $k$-point with trivial automorphism group.
Here condition \textup{(2)} of \cref{thm:perfectoidstackrepresentation}
would require the diagonal map $k\to k^G$ to be an isomorphism.
\end{remark}

\subsection{Functions on the restriction of an infinite torus}
\begin{proposition}[The cyclotomic \v Cech nerve of adjoining compatible $p$-power roots]\label[proposition]{prop:cycloroot}
Let $T$ be a perfectoid algebra over $\Z_p[\mu_{p^\infty}]^\wedge_p$
with its chosen compatible primitive roots of unity. For $a\in T$,
let $T_a=\bigl(\widehat{T[b^{1/p^\infty}]/(b-a)}_p\bigr)_{\pfd}$.
The map $T\to T_a$ is $p$-completely faithfully flat. Its completed
\v Cech nerve has terms
\begin{equation}\label{eq:rootnerve}
 T_a^{\ct_T(q+1)}\cong
 \Cont(\Z_p^q,T_a)
 \times_{\Cont(\Z_p^q,(\widehat{T_a/(pa)}_p)_{\pfd})}
       (\widehat{T_a/(pa)}_p)_{\pfd}.
\end{equation}
Continuous functions use the $p$-adic topology on the targets.
The nerve maps use the action multiplying the chosen roots by roots
of unity. This action is trivial on $(\widehat{T_a/(pa)}_p)_{\pfd}$.
\end{proposition}
\begin{proof}
Apply \cref{lem:deltaperfect} to the monic polynomial $b-a$ for
existence of $T_a$ and $p$-complete faithful flatness.
After choosing compatible roots $b_n$ of $a$, the
other root at level $n$ satisfies
\[
 y^{p^n}-a=\prod_{\lambda\in\mu_{p^n}}(y-\lambda b_n).
\]
For distinct $\lambda,\lambda'$, a positive integral power of
$\lambda-\lambda'$ is $p^k$ times a unit in $\Z_p[\mu_{p^\infty}]^\wedge_p$,
for some $k>0$. Since $b_n^{p^n}=a$, the ordinary ideals generated
by $(\lambda-\lambda')b_n$ and by $pa$ have the same radical.
Their perfectoid quotients are consequently the same.
Repeated use of \eqref{eq:factor} glues all these branches along
$(\widehat{T_a/(pa)}_p)_{\pfd}$. Passing to the limit over $n$ gives the continuous
functions in \eqref{eq:rootnerve}. Repeating these factorizations
for $q$ additional compatible sequences of roots proves
\eqref{eq:rootnerve} in degree $q$. Evaluations at roots respect
composition, so these identifications also identify the nerve maps.
The differences of the roots vanish in $(\widehat{T_a/(pa)}_p)_{\pfd}$, proving triviality of
the action there.
\end{proof}

\begin{proposition}[Global sections fail to preserve countable coproducts for the torus with countably many coordinates]\label[proposition]{prop:infinitetorus}
Let
\[
 X=h_{(\Z_p[\mu_{p^\infty}]^\wedge_p)
       \langle t_i^{\pm1}\mid i\geq1\rangle}.
\]
Global sections on $\QC(X)$ fail to preserve countable coproducts.
Consequently the canonical functor
$\ModComp{\Gamma(X,\mathcal O)}\to\QC(X)$ is not an isomorphism.
\end{proposition}
\begin{proof}
Put $P=\Z_p[\mu_{p^\infty}]^\wedge_p$.
Write $\mathfrak m\subset P$ for the maximal ideal and $k=P/\mathfrak m$.
Choose compatible primitive roots of unity and put
\[
 S=P\langle t_i^{\pm1/p^\infty}\mid i\geq1\rangle,
 \qquad G=\prod_{i\geq1}\Z_p,
 \qquad \overline S=k[t_i^{\pm1/p^\infty}\mid i\geq1].
\]
Apply \cref{prop:cycloroot} to finitely many variables and take
completed filtered colimits. The nerve on perfectoid tests has rings
\[
 C_q=\Cont(G^q,S)\times_{\Cont(G^q,\overline S)}\overline S.
\]
The map $h_S\to X$ is $p$-completely faithfully flat by
\cref{lem:deltaperfect,lem:adicfaithfulcolimit}. Faithfully flat descent gives
\[
 \QC(X)\cong\ilim_{[q]\in\Delta}\ModComp{C_q}.
\]

Let $M=\mathfrak m/p\mathfrak m$, a nonzero discrete $P/p$-module,
and let $F\in\QC(X)$ be its pullback. Flatness and idempotence of
$\mathfrak m$ give $M\otimes_Pk=0$. Tensoring the nerve with $M$
therefore gives
\[
 \Gamma(X,F)=(M\otimes_PS)^{hG}.
\]
The module $M\otimes_PS$ is the direct sum of its Laurent
monomials. The constant monomial is a $G$-equivariant direct
summand equal to $M$ with trivial action.
Projection $G\to\Z_p^n$ has a section. Inflation consequently
makes $M^{h\Z_p^n}$ a retract of $M^{hG}$. Iterating
\cref{lem:procyclic} gives
\[
 M^{h\Z_p^n}=\bigoplus_{j=0}^nM[-j]^{\oplus\binom nj},
 \qquad \pi_{-n}\Gamma(X,F)\ne0\quad(n\geq1).
\]
For every perfectoid test $T$, the module $F(T)=M\otimes_PT$
is connective and killed by $p$. Hence
\[
 \bigoplus_{n\geq1}F(T)[n]=\prod_{n\geq1}F(T)[n].
\]
These products commute with pullback because they agree with the
coproducts. They therefore compute the product in $\QC(X)$, giving
$\bigoplus_{n\geq1}F[n]=\prod_{n\geq1}F[n]$.
Global sections preserve products. If they preserved this coproduct,
the canonical inclusion
\[
 \bigoplus_{n\geq1}\pi_{-n}\Gamma(X,F)
       \longrightarrow\prod_{n\geq1}\pi_{-n}\Gamma(X,F)
\]
would be surjective. Each factor is nonzero, so the inclusion is
proper. This proves the assertion about coproducts. Restriction of scalars
$\ModComp{B}\to\ModComp{A}$ along a map of $p$-complete rings
$A\to B$ preserves coproducts,
which proves that the displayed canonical functor is not an isomorphism.
\end{proof}

\section{Integralization}\label{sec:integralization}

\subsection{Integralization of maps of almost perfectoid formal schemes}

Let $\mathscr T=\operatorname{Shv}_{\mathrm{Zar}}
(\mathscr A_{\mathrm{perf}},\Spaces)$ be the category of sheaves
on the affine site of \cref{def:perfectoidaffinesite}. Perfectoid
formal schemes and almost perfectoid formal schemes have the meanings fixed in
\cref{def:perfectoidformalschemes}.

\begin{definition}[$p$-adically integral morphisms]
\label[definition]{def:intrinsicpadicintegral}
A morphism $H\to X$ of almost perfectoid formal schemes is
\emph{$p$-adically integral} if there is a Zariski open cover
$\{W_i\to X\}_{i\in L}$ with the following presentations.
For every $i$, there are a perfectoid ring $R_i$, an ideal
$J_i\subset R_i$, a Zariski open immersion
\[
 W_i\longrightarrow (\Spf R_i)^{a_{J_i}},
\]
and a $p$-adically integral map $R_i\to B_i$ of perfectoid
rings such that
\[
 H\times_XW_i\cong
 W_i\times_{(\Spf R_i)^{a_{J_i}}}
                 (\Spf B_i)^{a_{J_iB_i}}
 \quad\text{over }W_i.
\]
Here $p$-adic integrality means that the ordinary map
$R_i/pR_i\to B_i/pB_i$ is integral, as in
\cref{def:padicintegral}. Existence of these presentations
is the condition; no presentation is part of the data of
the morphism. Write $\operatorname{Integral}_p(X)$ for the
full subcategory of $\mathscr T_{/X}$ consisting of these
morphisms.
\end{definition}

\begin{proposition}[Zariski descent of integral morphisms]
\label[proposition]{prop:intrinsiclocalintegraldescent}
For a Zariski open cover $\{X_i\to X\}_{i\in L}$ of an
almost perfectoid formal scheme, write
$X_{i_0\ldots i_n}=X_{i_0}\times_X\cdots\times_X X_{i_n}$.
Restriction induces an isomorphism of categories
\[
 \operatorname{Integral}_p(X)\xrightarrow{\sim}
 \lim_{[n]\in\Delta}\prod_{(i_0,\ldots,i_n)\in L^{n+1}}
       \operatorname{Integral}_p(X_{i_0\ldots i_n}).
\]
\end{proposition}
\begin{proof}
The cover is an effective epimorphism in $\mathscr T$, so
the slice categories of sheaves satisfy the displayed descent
statement without the integrality condition. The condition in
\cref{def:intrinsicpadicintegral} is preserved by restriction
to an open: restrict each displayed presentation to its
intersection with that open. Conversely, presentations on
the members of a cover form presentations on their composite
refinement. An object obtained by descent from almost
perfectoid formal schemes is again an almost perfectoid formal scheme,
since their open atlases combine to an open atlas of the
descended sheaf. Slice descent therefore restricts to the
stated full subcategories, including their mapping Spaces.
\end{proof}

\begin{definition}[$p$-adic integralization]
\label[definition]{def:perfectoidintegralization}
Let $X$ be an almost perfectoid formal scheme and let $Y\to X$ be
a morphism in $\mathscr T$. A \emph{$p$-adic integralization}
is a factorization
\[
 Y\xrightarrow{\eta}\operatorname{Int}_X(Y)\longrightarrow X
\]
with $\operatorname{Int}_X(Y)\in\operatorname{Integral}_p(X)$
such that composition with $\eta$ induces an isomorphism in
$\Spaces$
\[
 \Map_{\mathscr T_{/X}}(\operatorname{Int}_X(Y),T)
 \xrightarrow{\sim}\Map_{\mathscr T_{/X}}(Y,T)
 \qquad(T\in\operatorname{Integral}_p(X)).
\]
Equivalently, this is an initial object of the category of
such factorizations, whose morphisms commute with both arrows.
\end{definition}

For fixed $X$, let $\mathscr T_{/X}^{\mathrm{int}}$ be the
full subcategory of objects for which this integralization
exists. The definition gives an adjunction
\[
 \operatorname{Int}_X:
 \mathscr T_{/X}^{\mathrm{int}}
 \rightleftarrows\operatorname{Integral}_p(X),
\]
with right adjoint the inclusion. In particular,
integralization is functorial, and
\[
 \operatorname{Int}_X(T)\cong T
 \quad(T\in\operatorname{Integral}_p(X)),\qquad
 \operatorname{Int}_X(\operatorname{Int}_X(Y))
       \cong\operatorname{Int}_X(Y).
\]

\begin{remark}[Ordinary complements and formal integralization]
\label[remark]{rem:formalopenintegralization}
For every almost perfectoid formal scheme $X$, the morphism
$\varnothing\to X$ is $p$-adically integral: locally it has
the presentation $R\to0$. Thus
\[
 \operatorname{Int}_X(\varnothing)\cong\varnothing.
\]
For a perfectoid ring $R$, the formal principal open obtained
by inverting $p$ is
\[
 (\Spf R)[1/p]\cong
 \Spf\bigl(\widehat{R[1/p]}_p\bigr)\cong\Spf0
 \cong\varnothing.
\]
The ordinary open $\Spec R[1/p]$ has the same restriction to
the perfectoid site: $h_{R[1/p]}\cong h_0$, since a unital
map from $R[1/p]$ to a $p$-complete perfectoid ring $T$
forces $T=0$. Its realization is therefore also
$\varnothing$ by \cref{lem:perfectoidrealizationrepresentable}.
For $R=\mathcal O_{\mathbf C_p}$, however,
$X=(\Spf R)^{a_{(p)}}$ is nonempty: its category of
quasicoherent modules has nonzero unit $\sqrt{pR}$ by
\cref{rem:completealmostsqrtp}. Hence
\[
 \operatorname{Int}_X\bigl(
      \operatorname{Real}_{\mathrm{perf}}(h_{R[1/p]})\bigr)
 \cong\varnothing\not\cong X.
\]
For an arbitrary perfectoid ring $R$ and a finitely generated
ideal $J\subset R$, define the ordinary ring
\[
 D=\{b\in\Gamma(\Spec R\setminus V(J),\mathcal O_{\Spec R}):
       b\text{ is integral over the image of }R\}.
\]
Corollary~\ref{cor:almostextensionidentity} gives
\[
 \left(\Spf\bigl((\widehat D_p)_{\pfd}\bigr)\right)
       ^{a_{J(\widehat D_p)_{\pfd}}}
 \xrightarrow{\sim}(\Spf R)^{a_J}.
\]
This uses the ordinary integral model before completion, as
in \cref{def:finiteetalealmostextension}.
\end{remark}

\subsection{The factorization on full perfectoid formal affines}

\begin{theorem}[Integral factorization on full affines]
\label[theorem]{thm:padicintegralizationformula}
Let $R\to B$ be a map of perfectoid rings. Define the
ordinary subring
\[
 D=\left\{b\in B/\sqrt{pB}:
    b\text{ is integral over the image of }R/\sqrt{pR}\right\}
\]
and the ordinary pullback
\[
 A=B\times_{B/\sqrt{pB}}D.
\]
Then $A$ is perfectoid, $R\to A$ is $p$-adically integral,
and $A\to B$ is injective. For every perfectoid $R$-algebra
$C$ such that $C/pC$ is integral over $R/pR$, composition
induces an isomorphism in $\Spaces$
\[
 \Map_{\CAlg_R}(C,A)\xrightarrow{\sim}
 \Map_{\CAlg_R}(C,B).
\]
Thus
\[
 \Spf B\longrightarrow\Spf A\longrightarrow\Spf R
\]
is initial among factorizations whose intermediate objects
are full perfectoid formal affines with $p$-adically integral
coordinate maps from $R$.
\end{theorem}
\begin{proof}
The ordinary rings $R/\sqrt{pR}$ and $B/\sqrt{pB}$ are
perfect $\F_p$-algebras: Frobenius on the special fibre of
a perfectoid ring is surjective, and its reduction has
injective Frobenius. The subring $D$ is perfect. Indeed,
if $d\in D$ and $e\in B/\sqrt{pB}$ is its unique $p$-th
root, then $e^p=d$ makes $e$ integral over $D$; transitivity
of integrality gives $e\in D$.

The three rings defining $A$ are therefore perfectoid
$R$-algebras. The map $B\to B/\sqrt{pB}$ is surjective,
so \cref{cor:perfectoidbasepullback} makes $A$ perfectoid.
Since $D\subset B/\sqrt{pB}$, projection identifies $A$
with a subring of $B$ containing $\sqrt{pB}$. Moreover,
$A\to D$ is surjective with kernel $\sqrt{pB}$. We claim
that
\[
 \sqrt{pA}=\sqrt{pB}\quad\text{as subsets of }A.
\]
One inclusion follows from $A\subset B$. For the other,
if $a\in\sqrt{pB}$ and $a^n=pb$ with $b\in B$, then
$ba\in\sqrt{pB}\subset A$, so $a^{n+1}=p(ba)\in pA$.
Consequently
\[
 A/\sqrt{pA}\cong D.
\]
The right side is integral over $R/\sqrt{pR}$. The reduced
special-fibre criterion in \cref{prop:padicintegrallocality}
therefore proves that $R\to A$ is $p$-adically integral.

For a perfectoid $R$-algebra $C$ as in the statement, every
$R$-algebra map $C\to B$ induces a map
$C/\sqrt{pC}\to B/\sqrt{pB}$ with image in $D$, since its
source is integral over $R/\sqrt{pR}$. The pullback property
gives a factorization through $A$. The injection $A\subset B$
makes it unique. All these mapping spaces are discrete,
because the target rings have only their degree-zero homotopy
groups. This proves the isomorphism in $\Spaces$ and hence
the asserted initiality against the displayed affine targets.
\end{proof}

\begin{corollary}[Characteristic $p$ and almost coefficients]
\label[corollary]{cor:affineintegralizationalmostp}
Use the notation of \cref{thm:padicintegralizationformula}.
If $R$ has characteristic $p$, then $A=D\subset B$ is the
ordinary integral closure of the image of $R$ in $B$.
For arbitrary $R$, the maps
\[
 A[1/p]\longrightarrow B[1/p],\qquad
 (\Spf B)^{a_{(p)}}\longrightarrow
                (\Spf A)^{a_{(p)}}
\]
are isomorphisms, the first in ordinary rings and the second
in $\mathscr T$.
\end{corollary}
\begin{proof}
In characteristic $p$, perfectoid rings are perfect and
reduced, so the formula for $A$ reduces to $A=D$.
In general $pB\subset\sqrt{pB}\subset A\subset B$,
which proves the assertion after inverting $p$. Apply
\cref{cor:padicexcisionovergenericopen} to $A\to B$ with
the ideal $(p)\subset A$ to obtain the almost isomorphism.
\end{proof}


\begin{thebibliography}{99}
\setlength{\itemsep}{0pt}
\bibitem{BS}
B.~Bhatt and P.~Scholze,
\emph{Prisms and prismatic cohomology},
Annals of Mathematics \textbf{196} (2022), 1135--1275.
\url{https://people.mpim-bonn.mpg.de/scholze/prisms.pdf}.
Integral excision is Corollary 8.12; the comparison
statements for the results proved here are Theorem 7.14,
Lemma 8.6, and Theorems 10.9 and 10.11.
\bibitem{BLPrismatization}
B.~Bhatt and J.~Lurie, \emph{The prismatization of $p$-adic formal schemes},
arXiv:2201.06124.
\url{https://arxiv.org/abs/2201.06124}.
\bibitem{BhattLectureIV}
B.~Bhatt, \emph{Lecture IV: Perfect prisms and perfectoid rings},
Proposition~3.2 and Corollary~3.3.
\url{https://www.math.ias.edu/~bhatt/teaching/prismatic-columbia/lecture4-perfect-prisms-and-perfectoids.pdf}.
\bibitem{Bhatt2025}
B.~Bhatt, \emph{Aspects of $p$-adic Hodge theory}, course notes,
Fall 2025, especially \S\S3--4.
\url{https://www.math.ias.edu/~bhatt/teaching/mat517f25/pHT-notes.pdf}.
\bibitem{AG}
B.~Antieau and D.~Gepner,
\emph{Brauer groups and \'etale cohomology in derived algebraic geometry},
Geometry \& Topology \textbf{18} (2014), 1149--1244.
\url{https://doi.org/10.2140/gt.2014.18.1149}.
\bibitem{BMArc}
B.~Bhatt and A.~Mathew, \emph{The arc-topology},
Duke Mathematical Journal \textbf{170} (2021), 1899--1988.
\url{https://arxiv.org/abs/1807.04725}.
\bibitem{CS}
K.~\v Cesnavi\v cius and P.~Scholze,
\emph{Purity for flat cohomology}, especially \S\S2.1--2.2.
\url{https://people.mpim-bonn.mpg.de/scholze/flat-purity.pdf}.
\bibitem{BMS18}
B.~Bhatt, M.~Morrow, and P.~Scholze,
\emph{Integral $p$-adic Hodge theory},
Publications Math\'ematiques de l'IH\'ES \textbf{128} (2018), 219--397.
\url{https://arxiv.org/abs/1602.03148}.
\bibitem{BMS19}
B.~Bhatt, M.~Morrow, and P.~Scholze,
\emph{Topological Hochschild homology and integral $p$-adic Hodge theory},
Publications Math\'ematiques de l'IH\'ES \textbf{129} (2019), 199--310.
\url{https://arxiv.org/abs/1802.03261}.
\bibitem{Holeman}
A.~Holeman, \emph{Derived $\delta$-rings and relative prismatic cohomology},
arXiv:2303.17447, especially \S3.3.
\url{https://arxiv.org/abs/2303.17447}.
\bibitem{Raksit}
A.~Raksit, \emph{Hochschild homology and the derived de Rham complex revisited},
arXiv:2007.02576.
\url{https://arxiv.org/abs/2007.02576}.
\bibitem{Stacks}
The Stacks Project Authors, \emph{The Stacks Project},
Tags 00YQ, 02O6, 091U, 09Z9, 09ZA, 09ZC, 09ZD,
0GY0, and 09ZI.
\url{https://stacks.math.columbia.edu}.
\bibitem{BSWitt}
B.~Bhatt and P.~Scholze,
\emph{Projectivity of the Witt vector affine Grassmannian},
Inventiones Mathematicae \textbf{209} (2017), 329--423, \S11.2.
\url{https://people.mpim-bonn.mpg.de/scholze/Witt.pdf}.
\bibitem{Mathew}
A.~Mathew, \emph{The Galois group of a stable homotopy theory},
Advances in Mathematics \textbf{291} (2016), 403--541.
\url{https://arxiv.org/abs/1404.2156}.
\bibitem{Faltings}
G.~Faltings, \emph{Almost \etale extensions},
Ast\'erisque \textbf{279} (2002), 185--270, Appendix 2.
\url{https://numdam.org/item/AST_2002__279__185_0/}.
\bibitem{SuppliedCyclotomic}
Supplied note, \emph{Perfectoidization over complete discrete valuation
rings}, thirteen pages, file \texttt{perfectoidization-cyclotomic-23.pdf}.
\bibitem{Bhatt2022}
B. Bhatt,
\emph{Prismatic $F$-gauges}, course notes, Princeton University, 2022.
\url{https://www.math.ias.edu/~bhatt/teaching/mat549f22/lectures.pdf}.
\bibitem{HoveySmith}
M.~Hovey, \emph{Smith ideals of structured ring spectra}, 2014.
\url{https://arxiv.org/abs/1401.2850}.
\bibitem{GabberRamero}
O.~Gabber and L.~Ramero,
\emph{Almost ring theory},
Lecture Notes in Mathematics \textbf{1800}, Springer, 2003.
\url{https://doi.org/10.1007/b10047}.
\bibitem{KedlayaLiu}
K.~S.~Kedlaya and R.~Liu,
\emph{Relative $p$-adic Hodge theory: Foundations},
Ast\'erisque \textbf{371} (2015).
\url{https://arxiv.org/abs/1301.0792}.
\bibitem{ScholzePerfectoid}
P.~Scholze,
\emph{Perfectoid spaces},
Publications Math\'ematiques de l'IH\'ES \textbf{116} (2012), 245--313.
\url{https://doi.org/10.1007/s10240-012-0042-x}.
\end{thebibliography}
\end{document}